\documentclass[11pt]{article}
\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]

\hypersetup{
  pdftitle={Stable Diffusion-Induced Oscillations in Dual Phosphorylation with Global Well-Mixed Convergence},
  pdfauthor={Kerem Kat},
  pdfsubject={Reaction-diffusion, dual phosphorylation, finite-wavelength wave instability, computer-assisted proof}
}

\newtheorem{overview}{Theorem}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\cS}{\mathcal S}
\newcommand{\cM}{\mathcal M}
\newcommand{\cL}{\mathcal L}
\newcommand{\Diff}{\mathsf D}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\title{Stable Diffusion-Induced Oscillations in Dual Phosphorylation with Global Well-Mixed Convergence}
\author{Kerem Kat\\[2pt]\small Independent Researcher\\\small\texttt{keremkat@gmail.com}\\
  \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID iD 0009-0005-5871-5185}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove that diffusion can sustain stable oscillations in the full
nine-species distributive dual-phosphorylation network even when all
well-mixed trajectories with the prescribed masses converge to one
equilibrium. On a no-flux interval this coexistence holds on an open set
of positive rates and diagonal diffusivities. We prescribe an oscillatory
eigenpair and control all competing spatial modes as we restore the fast
reactions. A separate computer-assisted proof gives explicit parameters
with equal substrate diffusivities and complexes less mobile than either
free partner. Two restrictions explain the role of the oscillatory
instability. A stationary cutoff forces growth at every longer
wavelength, and oscillatory onset from a stable homogeneous equilibrium
requires breaking kinase--phosphatase symmetry. For a third choice of
parameters we prove by validated continuation and Floquet estimates
that the standing waves remain locally exponentially orbitally stable
at fixed masses from onset through a diffusion parameter displacement
of $0.01$. This last result holds on the original no-flux interval
and on rectangles of the same length and aspect ratio at least $32:1$.
\end{abstract}

\noindent\textbf{Keywords.} dual phosphorylation, reaction--diffusion,
standing waves, Hopf bifurcation, singular perturbation,
computer-assisted proof

\section{Introduction}

When all well-mixed trajectories approach the same equilibrium, what
could sustain a periodic signal? Diffusion gives the system a freedom
that stirring removes. In a closed vessel the total amounts of kinase,
phosphatase and substrate are fixed, but a spatial perturbation can
redistribute all three locally. In the sequential distributive
dual-phosphorylation cycle this freedom suffices to sustain oscillations.

\begin{overview}[Diffusion creates stable oscillations]\label{overview:wave}
There are fixed positive conserved masses and a nonempty open set of
positive mass-action rates and positive diagonal diffusivities for
which both statements hold.
\begin{enumerate}[label=(\roman*),nosep,leftmargin=2em]
\item Every well-mixed trajectory on the closed physical mass leaf
converges to its unique equilibrium.
\item On $(0,\pi)$ with no-flux boundaries and the same mean masses,
there is a positive, spatially nonconstant, time-periodic standing wave.
It is locally orbitally asymptotically stable under perturbations
preserving the three masses.
\end{enumerate}
\end{overview}

Near onset the leading spatial harmonic has fixed nodes and an oscillating
amplitude. We call such a wave a \emph{standing stripe}.
Theorem~\ref{thm:global-relaxation-and-waves} proves
Theorem~\ref{overview:wave}. Proposition~\ref{prop:finite-member}
gives explicit rates and masses for which both conclusions hold.

The distinction between finding a periodic orbit and proving its
stability matters in this network. In the full mass-action equations,
Conradi et~al.~\cite[Section~4.2.3, Fig.~5, Appendix~C, Figs.~10--11, and
pp.~33--34]{ConradiMinchevaUecker2026}
numerically continue standing waves and breathers on an interval and
study standing and travelling waves on a circle. Their periodic-domain
example indicates unstable, subcritical branches. On a disk they
also find stable rotating waves numerically. We construct
parameters that give attracting standing waves, prove that all
competing modes decay at onset and establish global convergence of
the well-mixed system at the same parameters. We also settle the
question of detached stationary bands raised in that work.

\paragraph{Which instability can produce a stripe?}

The classical stationary Turing mechanism \cite{Turing1952} and a
finite-wavelength wave instability involve different spectral crossings.
A real eigenvalue crosses zero in the former. A complex pair crosses
at nonzero wave number in the latter. Our wave onset is
Cross--Hohenberg type $I_o$
\cite{CrossHohenberg1993,VillarSepulvedaChampneys2023}.
General criteria and reviews place this distinction in the broader theory
\cite{KrauseEtAl2021,SatnoianuMenzingerMaini2000}.
Its biochemical interest is that localization, mobility, and kinetics
jointly determine spatial signaling
\cite{HalatekFrey2018,KrishnanEtAl2020,MenonKrishnan2021}.

Dual phosphorylation is a model of MAPK activation with well-studied
ultrasensitive and multistationary responses
\cite{ConradiFlockerziRaisch2008,ConradiMincheva2014,FeliuKaihnsaDeWolffYuruk2020,HuangFerrell1996,ThomsonGunawardena2009,WangSontag2008}.
A mixed mechanism, with one processive and one distributive modification,
can oscillate even in a well-mixed vessel
\cite{ConradiMinchevaShiu2019,SuwanmajoKrishnan2015}.
For the fully distributive mechanism considered here, successive
no-Hopf results cover four simplified models
\cite{ConradiFeliuMincheva2020}, all reductions retaining three of
the four intermediates \cite{FeliuKaihnsa2024}, and finally the full
mass-action system \cite[Theorem~5.8]{Vassena2026}. The last result
excludes nonzero imaginary eigenvalues at positive equilibria.
We cite it for context. The convergence and spatial instability
proofs below do not use that exclusion.
The question here is whether the same rates and masses can give
global chemical convergence and an oscillatory spatial instability.

For the spatial system,
Conradi et~al.~\cite[Theorem~3.5 and Corollary~3.7]{ConradiMinchevaUecker2026}
give sufficient determinant conditions for a long-wave instability.
Whenever such an unstable mode fits the domain, the longest admissible
wavelength is already unstable. Could a different choice of rates
and diffusivities produce a stationary band bounded away from zero
wave number? The next result rules this out for diagonal diffusion.
A conjugate pair, on the other hand, can cross the imaginary axis
without changing the sign of the determinant.

\begin{overview}[Stationary obstruction]\label{overview:stationary}
At any positive equilibrium with positive diagonal diffusion, a
stationary cutoff at a positive wave number forces a real growing
mode at every smaller positive wave number.
\end{overview}

Thus stationary onset cannot select a band separated from long waves.
Theorem~\ref{thm:nogo} proves this by absorbing inverse diffusivities
into the steady-state Jacobian. An oscillatory crossing avoids the
determinant obstruction, but it too has a structural restriction.

\begin{overview}[Symmetry obstruction]\label{overview:symmetry}
Suppose the equilibrium, reaction fluxes and diffusivities are
invariant under reversing the chain and exchanging kinase and
phosphatase. If the well-mixed equilibrium is linearly asymptotically
stable at fixed masses, no positive wave number admits a nonzero
purely imaginary eigenvalue.
\end{overview}

Theorem~\ref{thm:nowave} proves this statement and gives the exact
threshold for stationary instability under the same symmetry.

\paragraph{How to construct the oscillation.}
Prescribing an oscillatory eigenpair on a reduced system makes the
equations for the diffusivities linear. Two difficulties remain.
A shorter wave could already be growing at the crossing, and the
emerging periodic orbit could be unstable. A phase estimate controls
even modes whose wave numbers diverge in the reduction. One scalar
equation for the fast equilibria retains the curvature needed to
compute the nonlinear stability coefficients.

The final step is to prove global chemical relaxation \emph{at the same
parameters}. Convergence is known for the single futile cycle
\cite{AngeliSontag2008} and in small-enzyme regimes for dual
phosphorylation, including an every-trajectory planar case
\cite{WangSontagMonotone2008}. Section~\ref{sec:global-chemical-convergence}
uses two ordered singular limits to control the full physical mass leaf,
including its boundary. The thresholds are existential. At
$(b,\delta,\eps)=(0.03,0.001,10^{-5})$ we can bypass the limits
by bounding the coordinate extrema of every limiting orbit.

A separate construction answers whether this coexistence requires
fast complexes. In Theorem~\ref{thm:passive-global-sink} we use a
rational equilibrium with equal substrate mobilities. On its mass
class, the exact difference between the reaction field and its
equilibrium value depends linearly on the displacement through a
matrix affine in the two free enzyme concentrations. Four matrix
inequalities suffice for global convergence. At the same parameters
each complex diffuses more slowly than both free partners.

\paragraph{How far does a wave persist?}
The local construction gives no lower bound for the length of the
branch. We address that question for a separate, rational example.
Here $\sigma$ interpolates between equal and unequal diffusion, and
$\sigma_H$ is the first Neumann Hopf crossing.

\begin{overview}[Continuation at fixed masses]\label{overview:finite}
For the data of Theorem~\ref{thm:hopf} on $(0,4\pi)$, a continuous
family of positive standing stripes emerges in mode four and extends
through $0<\sigma-\sigma_H\le 0.01$. The stripes are locally exponentially orbitally
stable throughout this interval under fixed-mass Neumann perturbations.
The same conclusion holds on $(0,4\pi)\times(0,\ell)$ for $0<\ell\le\pi/8$.
\end{overview}

Stability at both ends alone would allow an unstable segment in
between. To exclude it we move the spectral circle away from the
neutral multiplier caused by time translation. Half-period symmetry
then separates the two multipliers near onset.
Theorems~\ref{thm:stripe-arc-stability}
and~\ref{thm:stripe-transverse-transfer} give the interval and
rectangle results.

Theorems~\ref{thm:constrained} and~\ref{thm:equalsub} treat comparable
catalytic currents and passive complex mobilities.
Appendix~\ref{sec:cross-diffusion} shows how cross-diffusion can defeat
the stationary obstruction. Appendices~\ref{sec:regular-chart}--\ref{sec:three-ray}
quantify persistence as reaction currents vary. All examples are
nondimensional.

\paragraph{How the proofs fit together.}
The continued branch has different rates and masses from the
global convergence examples. Sections~\ref{sec:common-model}
and~\ref{sec:pde-return} specify the common conventions.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}p{.28\linewidth}X@{}}
\toprule
Conclusion & Ingredients and where they enter \\
\midrule
Theorem~\ref{overview:wave}, open set &
The prescribed eigenpair and four nonlinear responses in
Section~\ref{sec:rational-stripe-design} give a stable branch.
Section~\ref{sec:global-chemical-convergence} restricts the same
parameters to give global convergence.\\[3pt]
Coexistence under passive mobility &
Theorem~\ref{thm:equalsub} gives the wave. The four vertex
inequalities of Theorem~\ref{thm:passive-global-sink} give convergence
on the entire mass leaf.\\[3pt]
Theorems~\ref{overview:stationary} and~\ref{overview:symmetry} &
The polynomial argument in Section~\ref{sec:nogo} and the symmetry
decomposition in Section~\ref{sec:involution} are independent
of both constructions.\\[3pt]
Theorem~\ref{overview:finite}, continued branch &
Sections~\ref{sec:linearproof} and~\ref{sec:normalform} give onset.
Section~\ref{term:section} constructs the far endpoint.
Section~\ref{bridge:section} connects them by following the four
binding rates, and
Section~\ref{sec:stripe-arc-multipliers} proves stability
between them.\\
\bottomrule
\end{tabularx}
\end{center}

\makeatletter
{\small\renewcommand*\l@section{\@dottedtocline{1}{0em}{1.7em}}\tableofcontents}
\makeatother

\section{The biochemical network and reaction--diffusion model}

\subsection{Sequential distributive dual phosphorylation}

The reaction mechanism is
\begin{align}
S_0+K &\xrightleftharpoons[k_2]{k_1} S_0K
       \xrightarrow{k_3} S_1+K, \label{eq:scheme1}\\
S_1+K &\xrightleftharpoons[k_5]{k_4} S_1K
       \xrightarrow{k_6} S_2+K, \label{eq:scheme2}\\
S_2+F &\xrightleftharpoons[k_8]{k_7} S_2F
       \xrightarrow{k_9} S_1+F, \label{eq:scheme3}\\
S_1+F &\xrightleftharpoons[k_{11}]{k_{10}} S_1F
       \xrightarrow{k_{12}} S_0+F. \label{eq:scheme4}
\end{align}
Here $S_0,S_1,S_2$ denote unphosphorylated, singly phosphorylated, and doubly phosphorylated substrate; $K$ is kinase and $F$ is phosphatase.  The species vector is ordered as
\begin{equation}\label{eq:speciesorder}
 c=(S_0,K,S_0K,S_1,S_1K,S_2,F,S_2F,S_1F)^T\in\R^9_{>0}.
\end{equation}
Let $N\in\R^{9\times12}$ be the stoichiometric matrix and $Y\in\mathbb N^{9\times12}$ the reactant-complex matrix.  With mass-action rates
\[
 r_j(c)=k_j c^{Y_{\cdot j}},\qquad j=1,\ldots,12,
\]
the reaction field is
\begin{equation}\label{eq:reactionfield}
 f(c)=N r(c).
\end{equation}
The rank of $N$ is six.  The three conserved totals in the well-mixed system are
\begin{align}
M_K&=K+S_0K+S_1K,\label{eq:MK}\\
M_F&=F+S_2F+S_1F,\label{eq:MF}\\
M_S&=S_0+S_0K+S_1+S_1K+S_2+S_2F+S_1F.\label{eq:MS}
\end{align}

Figure~\ref{fig:network} emphasizes the architectural feature that matters below: phosphorylation and dephosphorylation are both sequential and distributive.  Each catalytic conversion releases its enzyme, so traversing $S_0\leftrightarrow S_2$ requires two distinct binding--catalysis events in either direction.

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/network_schematic.png}
\caption{\textbf{Reaction architecture of the full dual-phosphorylation cycle.}
The upper arm performs two sequential kinase-mediated phosphorylation steps; the lower arm performs the reverse phosphatase-mediated steps.  Double-headed arrows denote reversible association and dissociation, while single-headed arrows denote catalytic conversion with enzyme release.  The seven boxed substrate states and enzyme--substrate complexes, together with free $K$ and $F$, give the nine-species model in \eqref{eq:speciesorder}.}
\label{fig:network}
\end{figure}

\subsection{PDE, diffusion path, and mass manifold}

For the wide-interval example we take the interval
\begin{equation}\label{eq:domain}
 I=(0,4\pi),
\end{equation}
and consider
\begin{equation}\label{eq:pde}
 \partial_t c
 =\gamma\left[f(c)+\mu_0\Diff(\sigma)\partial_{xx}c\right],
 \qquad \partial_xc|_{\partial I}=0,
\end{equation}
where $\gamma=30000$ is a common time rescaling and
\begin{equation}\label{eq:diffpath}
 \Diff(\sigma)=\diag(d_1(\sigma),\ldots,d_9(\sigma)),\qquad
 d_i(\sigma)=1+\sigma(d_i^{(1)}-1).
\end{equation}
The diffusion endpoint $d^{(1)}$ and the exact factor $\mu_0$ are given in Appendix~\ref{sec:data}.  Multiplication by $\gamma$ changes only the time unit; it does not change stability, the critical parameter, or the sign of the Hopf coefficient.

No-flux boundary conditions preserve the spatial integrals of \eqref{eq:MK}--\eqref{eq:MS}.  We therefore work on the affine invariant mass manifold
\begin{equation}\label{eq:massmanifold}
 \cM=\left\{c:\int_I (M_K(c),M_F(c),M_S(c))\,dx
 =|I|(M_K^*,M_F^*,M_S^*)\right\}.
\end{equation}
Restricting to $\cM$ removes the three neutral homogeneous directions created by conservation laws.

\subsection{Convex steady-state coordinates}

At a positive steady state $c^*$, put $h_i=1/c_i^*$.  If $v=r(c^*)$ is the positive steady-state reaction-flux vector, then $Nv=0$ and the reaction Jacobian has the convex-coordinate representation
\begin{equation}\label{eq:convexJ}
 J=Df(c^*)=N\diag(v)Y^T\diag(h).
\end{equation}
Every positive steady-state flux is of the form
\begin{equation}\label{eq:fluxparam}
 v=(p+\alpha,p,\alpha,q+\beta,q,\beta,r+\beta,r,\beta,s+\alpha,s,\alpha)^T,
\end{equation}
with $p,q,r,s,\alpha,\beta>0$.  The six coordinate rays are the extreme rays of the nonnegative steady-flux cone.  The parameters $p,q,r,s$ carry the four reversible association--dissociation pairs, whereas
\begin{equation}\label{eq:cyclecurrents}
 \alpha:\ (1,3,10,12),
 \qquad
 \beta:\ (4,6,7,9)
\end{equation}
are exactly the catalytic cycle currents around $S_0\to S_1\to S_0$ and $S_1\to S_2\to S_1$, respectively.  Conversely, positive $h$ and a flux vector of the form \eqref{eq:fluxparam} determine positive rate constants by
\begin{equation}\label{eq:kfromflux}
 k_j=\frac{v_j}{(c^*)^{Y_{\cdot j}}}.
\end{equation}
This decomposition into extreme currents is Clarke's stoichiometric
network analysis \cite{Clarke1980,Feinberg2019}. It lets us search over
positive steady-state Jacobians while retaining an exact mass-action
realization \cite{ConradiFeliuMincheva2020,ConradiIosifKahle2019}.
The integer vector $u_1=(-1,1,0,-1,0,-1,1,0,0)^T$ lies in the kernel
of $N\diag(v)Y^T$ since $Y^Tu_1=0$. Thus every reactant monomial is
stationary to first order under the perturbation $\diag(c^*)u_1$.

\subsection{Conventions for the parameter families}
\label{sec:common-model}

The analytical and quantitative families below use the same
species order~\eqref{eq:speciesorder}. We abbreviate the four
complexes by $C_0=S_0K$, $C_1=S_1K$, $Q_2=S_2F$, $Q_1=S_1F$.
We write $p_{\!f},q_{\!f}$ for the first two flux coordinates
$p,q$ in \eqref{eq:fluxparam} when distinguishing them from
eigenvectors. Unless otherwise specified, we work in reaction time
($\gamma=1$), on $(0,\pi)$ with Neumann conditions or on the
circle of length $2\pi$. Mode $n$ has squared wave number $n^2$.
The prescribed spatial averages of the three conserved densities
are their equilibrium values. We specify the additional mass at
the zero-current endpoint separately.

The spatial Fourier or Neumann mode with effective Laplacian parameter $\mu$
is governed by
\begin{equation}\label{eq:dispersion-follow}
 A(\mu)=J-\mu D,
\end{equation}
where $D$ is positive diagonal.
Here $\mu$ includes the diffusion amplitude. On the regular chart
of Appendix~\ref{sec:regular-chart}, $D=\Diff(\sigma)$ and
$\mu=\mu_0\zeta$ with $\zeta=k^2$ (called \texttt{rho} in the
certificate files). In the analytical family and in the singular
chart of Appendix~\ref{sec:singular-chart}, the diffusion amplitude
on slow time is $\rho$, giving $\mu=\eps\rho n^2$.
For a wave we write $a$ for its signed amplitude in
\eqref{eq:stripeexpansion}. The distinction matters at a Hopf edge,
where the amplitude vanishes but the diffusion strength is positive.
We give the Hurwitz criteria
for~\eqref{eq:dispersion-follow} in Section~\ref{sec:linearproof}.

\subsection{Nonlinear convention and return to the PDE}
\label{sec:pde-return}

Write $f(c^*+u)=Ju+\tfrac12B(u,u)$, where $B=D^2f(c^*)$ is fixed by the
reaction triples above.  For each fixed positive parameter, the positive
diagonal Neumann diffusion operator plus $J$ is sectorial with compact
resolvent on $L^2$.  Restricting the homogeneous component to the prescribed
mass leaf removes precisely the conservation zeros.  In one dimension
$H^1\hookrightarrow L^\infty$, so $B$ is smooth from $H^1$ to $L^2$.
At each stated Hopf point the spectral analysis leaves only the critical imaginary pair
(two counterpropagating copies on the circle); hence there is no zero or
higher-harmonic resonance on this leaf.  The parabolic Hopf and center-manifold
theorems apply for each fixed parameter
\cite{Henry1981,Kielhofer2012}, including the separately restricted
four-mass endpoint.

For comparison with wave normal forms through order five, see
Villar-Sep{\'u}lveda and Champneys~\cite[Theorem~1]{VillarSepulvedaChampneys2024}. A special feature
here is the zero spatial harmonic. Conservation forces us to solve
its static response on the fixed-mass tangent. The other three
responses have either positive wave number or nonzero temporal
frequency, so their systems can be solved in the full species space.

Here the subscript of $A_j$ counts multiples of the critical wave
number, which may itself be a higher Neumann mode. With $\kappa$
the critical value of $\mu$, put $A_j=J-j^2\kappa D$. Choose
$A_1q=i\omega q$, $p^TA_1=i\omega p^T$, $p^Tq=1$, with a bilinear left
eigenvector. With amplitudes in the unnormalized
periodic functions $qe^{\pm ix}$, define four complex contributions
\begin{align*}
 M_{\C}&=-p^TB\bigl(q,J_{\rm leaf}^{-1}B(q,\bar q)\bigr),\\
 H_{\C}&=-p^TB\bigl(q,A_2^{-1}B(q,\bar q)\bigr),\\
 T_{0,\C}&=p^TB\bigl(\bar q,(2i\omega I-J)^{-1}B(q,q)\bigr),\\
 T_{2,\C}&=\tfrac12p^TB\bigl(\bar q,(2i\omega I-A_2)^{-1}B(q,q)\bigr).
\end{align*}
Then $c_s=M_{\C}+T_{2,\C}$ and $c_c=M_{\C}+H_{\C}+T_{0,\C}$.
In Section~\ref{sec:rational-cubic-inequality} we drop the subscript
$\C$ to denote the corresponding real parts.
Spatial or eigenvector rescaling
multiplies both coefficients by the same positive factor.  The inequalities
$\Rea(c_s+c_c)<0$ and $\Rea(c_s-c_c)<0$ give supercritical stable standing
waves and unstable travelling waves.  Restriction to the even functions
gives the Neumann standing branch; the stable complementary spectrum transfers
local orbital stability to the PDE.  Positivity follows by $H^1$ closeness to
$c^*>0$.  The size of this nonlinear neighbourhood may depend on the
parameter, particularly as a spectral gap collapses at zero current.

The periodic coefficients for the three exact points in \eqref{eq:O2self} and \eqref{eq:O2cross} use the additional spatial normalization factor $1/L$ derived in Section~\ref{sec:normalform}.

\section{Main results}\label{sec:main}

A structural obstruction, an analytical construction and explicit
rational examples address different aspects of onset. We first
classify the possible stationary crossings, then establish a family
with stable oscillations and globally attracting homogeneous
chemistry. We turn to the explicit data to quantify the range of
unstable wave numbers and the continuation of one periodic branch.

\subsection{Why a stationary cutoff leaves longer waves unstable}

\begin{theorem}[No stationary finite-wave onset]\label{thm:nogo}
For every positive homogeneous steady state of the full sequential distributive dual-phosphorylation network and every positive diagonal diffusion matrix $\Diff$, the stationary dispersion equation
\[
 \det(J-\mu\Diff)=0,\qquad \mu>0,
\]
has either no positive solution or exactly one positive solution $\mu_*$.  In the latter case, $J-\mu\Diff$ has a positive real eigenvalue for every $0<\mu<\mu_*$.  Consequently, a stationary zero eigenvalue cannot first appear at an isolated finite wave number after a stable long-wave interval.
\end{theorem}

\begin{remark}[Scope of the stationary classification]\label{rem:nogoscope}
Theorem~\ref{thm:nogo} classifies positive roots of the stationary equation and proves a real unstable eigenvalue on $0<\mu<\mu_*$.  It does not assert that $J-\mu\Diff$ is Hurwitz for every $\mu>\mu_*$: a complex pair may cross the imaginary axis, and a right-half-plane pair may later collide onto the positive real axis without producing another zero of the determinant.  The complete spectral assertions at the certified point are supplied separately by the modewise Hurwitz and Hopf certificates.
\end{remark}

The key observation is that $J\Diff^{-1}$ remains in the positive
steady-state Jacobian family. Section~\ref{sec:nogo} uses the signs
of its characteristic coefficients to count positive roots.

\subsection{A family with stable waves and a unique chemical attractor}
\label{sec:main-results}

The following construction gives an isolated Hopf mode and an
attracting standing wave. After restricting the positive thresholds
further, Theorem~\ref{thm:global-relaxation-and-waves} gives global
well-mixed convergence at the same parameters. Table~\ref{tab:chart-scope}
compares the parameter families.

\begin{theorem}[Construction of stable standing waves]
\label{thm:analytical-stripe-family}
In the order~\eqref{eq:speciesorder} take
\[
 \begin{aligned}
 c_*&=(12,1/25,8,4,3/2,1,27,\delta,1/2),\\
 (p_{\!f},q_{\!f},r,s,\alpha,\beta)&=(1,\eps v,\eps,1,1,\eps b),\quad v=85/744.
 \end{aligned}
\]
Insert the seven positive entries of $D_a$ in
\eqref{eq:rational-designed-diffusion} in their active-species positions,
and set $d_{S_2}=37$, $d_{Q_2}=15$.
For $c_t=f(c)+\eps\rho D c_{xx}$ on $(0,\pi)$ with Neumann boundary
conditions, or on the circle of length $2\pi$, there are thresholds
\[
 \exists b_0>0\ \forall b\in(0,b_0)\
 \exists\delta_0(b)>0\ \forall\delta\in(0,\delta_0(b))\
 \exists\eps_0(b,\delta)>0\ \forall\eps\in(0,\eps_0(b,\delta))
\]
with the following properties.  All concentrations, diffusivities, and
mass-action rate constants are positive.  A transverse mode-$1$
Hopf edge with a simple pair in the modal matrix exists. Its location
and reaction-time frequency satisfy
\[
 \lim_{b\downarrow0}\lim_{\delta\downarrow0}\lim_{\eps\downarrow0}
    \bigl(\rho_H,\omega_H/\eps\bigr)=(1,1).
\]
On the fixed three-mass leaf every competing mode is stable at that edge.
On the unstable-equilibrium side, $\rho$ below the edge and sufficiently
close to it, a supercritical standing-wave branch is locally orbitally
asymptotically stable.  On the circle the travelling branches are unstable;
standing-wave stability is modulo time and spatial translations.
No numerical parameter rectangle or amplitude radius is asserted.
\end{theorem}

Two features of this family matter for interpretation. Its complexes
$Q_1,Q_2$ diffuse faster than free phosphatase. Also, the slowest
well-mixed relaxation rate becomes small compared with the Hopf
frequency. We quantify both effects in Section~\ref{sec:bio}.
The passive examples below use different kinetic data.

The order of the three small parameters matters. Section~\ref{sec:rational-stripe-design}
first fixes the limiting cubic signs and then shows they persist as
we restore each positive parameter. To exclude competing modes, we
must also treat wave numbers that grow as these parameters shrink.

\begin{table}[htbp]
\centering
\caption{Parameter families with local Hopf conclusions. An explicit
kinetic range does not imply a uniform wave-amplitude radius.
The finite-amplitude theorem concerns the wide-interval point of
Table~\ref{tab:witness-roles}.}
\label{tab:chart-scope}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.19\linewidth}
>{\raggedright\arraybackslash}p{0.25\linewidth}
>{\raggedright\arraybackslash}p{0.49\linewidth}@{}}
\toprule
Family & Parameters and proof & Conclusion \\
\midrule
Analytical construction &
Nested small $b,\delta,\eps>0$; analytical proof &
Mode-$1$ Hopf onset, stable standing waves and unstable travelling waves;
global well-mixed convergence on a nested subfamily; thresholds existential
(Theorems~\ref{thm:analytical-stripe-family}
and~\ref{thm:global-relaxation-and-waves}) \\
Regular chart &
$\eta\in[0,1]$; exact and interval certificates &
First continuum onset from equal diffusion and local
mode-$1$ standing-wave selection. Zero current has a separate four-mass
leaf (Theorem~\ref{thm:regular-family},
Corollary~\ref{cor:regular-discrete}) \\
Singular center ray &
$0<\eps\le10^{-10}$; exact and interval certificates &
Full-system two-edge spectrum, all-mode isolation and local nonlinear
classification (Theorem~\ref{thm:center-slab}) \\
Singular composition box &
$\theta\in[1-10^{-6},1+10^{-6}]^3$; exact and interval certificates &
Two simple continuum Hopf edges, all-mode isolation and local
standing-wave stability for $0<\eps\le10^{-17}$
(Theorem~\ref{thm:theta-family}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{First instability at the wide-interval point}

We now return to the data on $(0,4\pi)$ and the time scale of \eqref{eq:pde}.
The exact reaction and diffusion coordinates, isolating interval
$\Sigma_H$, and separate transport robustness interval $\Sigma_{\rm rob}$
are specified in Appendix~\ref{sec:data}.  The theorem distinguishes a
discrete Neumann mode from the intrinsic continuum onset.

\begin{theorem}[Stable finite-wavelength Hopf stripes under no-flux conditions]\label{thm:hopf}
For the mass-action system \eqref{eq:scheme1}--\eqref{eq:scheme4}, the exact data \eqref{eq:hdata}--\eqref{eq:mu0}, and the PDE \eqref{eq:pde} on $I=(0,4\pi)$, there is a unique $\sigma_H\in\Sigma_H$ with the following properties.
\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=2.4em]
\item The homogeneous equilibrium $c^*$ is asymptotically stable for the well-mixed ODE on its six-dimensional stoichiometric compatibility class.
\item At $\sigma=\sigma_H$, the linearization of \eqref{eq:pde} restricted to the fixed-mass manifold $\cM$ has exactly one pair of eigenvalues on the imaginary axis.  The pair is simple, equals $\pm i\Omega_H$, and belongs to Neumann mode $n=4$, that is, wave number $k=1$ and eigenfunction
\[
 \cos x=\cos\!\left(\frac{4\pi x}{|I|}\right).
\]
Every other spectral value of the fixed-mass Neumann problem has negative real part.
\item The critical eigenvalue $\lambda(\sigma)$ of the unscaled matrix
crosses transversally into instability, with $\Rea\lambda'(\sigma_H)>0$.
The PDE crossing speed is $\gamma\Rea\lambda'(\sigma_H)$.
\item The first Lyapunov coefficient is negative.  The supercritical branch
consists of positive time-periodic solutions with angular frequency
$\Omega(a)=\Omega_H+O(a^2)$ and expansion
\begin{equation}\label{eq:stripeexpansion}
 c_a(x,t)=c^*+2a\,\Rea\!\left(qe^{i\Omega(a)t}\right)\cos x+O(a^2),
 \qquad a\to0,
\end{equation}
uniformly in phase in $H^1(I;\R^9)$.  For a fixed critical eigenvector
$q$ and signed amplitude $a$ the branch satisfies
\begin{equation}\label{eq:sigmabranch}
 \sigma(a)=\sigma_H+\kappa a^2+O(a^4),\qquad \kappa>0.
\end{equation}
For small $a\ne0$ the orbit is locally asymptotically stable modulo
time translation on the fixed-mass Neumann manifold in $H^1$.
\end{enumerate}
The onset period in the time of \eqref{eq:pde} is
\begin{equation}\label{eq:period}
 T_H=\frac{2\pi}{\Omega_H}\approx6.0938.
\end{equation}
Appendix~\ref{app:normalform} gives the frequency and speed enclosures.
\end{theorem}

The leading oscillation in \eqref{eq:stripeexpansion} has fixed spatial
nodes.  Its wavelength $2\pi$ gives two full periods and four alternating
bands on $(0,4\pi)$.

\begin{corollary}[Periodic $O(2)$ wave selection]\label{cor:O2}
Place the same PDE on the periodic circle $\R/(4\pi\Z)$ and restrict it to
the fixed-mass manifold.  In reaction time $s=\gamma t$, the amplitudes
$A,B$ of the two critical modes have the equivariant cubic normal form
\begin{align}
 \dot A&=(a\tau+i\omega_H)A+c_sA|A|^2+c_cA|B|^2+\text{higher order terms},\notag\\
 \dot B&=(a\tau+i\omega_H)B+c_sB|B|^2+c_cB|A|^2+\text{higher order terms},
 \label{eq:O2normalform}
\end{align}
where $\tau=\sigma-\sigma_H$, $\omega_H=\Omega_H/\gamma$ and
$a=\lambda'(\sigma_H)$ with $\Rea a>0$.  Outward-rounded intervals give
\begin{equation}\label{eq:O2ordering}
 \Rea c_s<\Rea c_c<0.
\end{equation}
Consequently, the supercritical standing-wave branch $|A|=|B|$ is
locally orbitally asymptotically stable modulo temporal and spatial
translations. The two supercritical travelling-wave branches, with
$A=0$ or $B=0$ to leading order, are transversely unstable.
\end{corollary}

The subcritical Purwins-model study of Knobloch et~al.~\cite{KnoblochModaiUeckerYochelis2026} provides a complementary example in which periodic standing- and travelling-wave branches organize localized and extended states.  Here the coefficient ordering is certified only locally at onset; it does not constitute a global continuation result for the periodic branches.

\begin{proposition}[Explicit continuum long-wave stability]\label{prop:longwave}
For every $\sigma\in\Sigma_{\rm rob}$, the full dispersion matrix
\[
 J-\mu_0k^2\Diff(\sigma)
\]
is Hurwitz for every
\begin{equation}\label{eq:explicitlongwave}
 0<k\le\frac{1}{\sqrt2}.
\end{equation}
Thus the continuum long-wave stability assertion is effective and uniform on the full visible robustness interval.
\end{proposition}

The exact calculation factors the powers of $\nu=k^2$ from all nine characteristic coefficients and the first eight Hurwitz determinants, then applies nested rational Horner bounds on $0\le\nu\le1/2$ and $\sigma\in\Sigma_{\rm rob}$.  After factoring, every lower endpoint is strictly positive.  In particular, $a_7,a_8,a_9$ have valuations $1,2,3$, while $\Delta_7$ and $\Delta_8$ have valuations $1$ and $3$.  The full list of rational bounds is generated by \path{explicit_long_wave_certificate.py}.

For the continuum dispersion relation, put $\nu=k^2$ and
\begin{equation}\label{eq:Acontinuum}
 A(\nu,\sigma)=J-\mu_0\nu\Diff(\sigma).
\end{equation}

\begin{theorem}[Certified global continuum Hopf minimum]\label{thm:continuum}
Along \eqref{eq:diffpath} from equal diffusion at $\sigma=0$, the first
continuum instability occurs at $\sigma_c\approx0.6948621292$ and a unique
positive wave number $k_c=\sqrt{\nu_c}\approx0.9998387030$.
Write $s_A(\nu,\sigma)=\max_{\lambda\in\spec A(\nu,\sigma)}\Rea\lambda$.
For every $\nu>0$ and $0\le\sigma<\sigma_c$,
\begin{equation}\label{eq:continuum-decay}
 s_A(\nu,\sigma)\le -\mu_0\nu\left(1-\frac{\sigma}{\sigma_c}\right)<0.
\end{equation}
At $\sigma_c$ the only neutral spectrum for $\nu>0$ is a simple Hopf pair
at $\nu_c$, with $\omega_c^2\approx1.18067\times10^{-9}$.  The neutral
curve is locally a smooth graph $\sigma=\Sigma(\nu)$ with a strict
minimum and $\Sigma''(\nu_c)\approx0.11558>0$.  The maximum growth rate
per unit squared wave number on the full path satisfies
\begin{equation}\label{eq:continuum-rate}
 \max_{\nu>0}\frac{s_A(\nu,\sigma)}{\nu}
 =\mu_0\left(\frac{\sigma}{\sigma_c}-1\right),\qquad 0\le\sigma\le1.
\end{equation}
For $\sigma>0$ the unique maximizer is $\nu_c\sigma_c/\sigma$, where a
nonreal pair is unstable for every $\sigma_c<\sigma\le1$.  The quantized Neumann
mode $k=1$ crosses later, with
\begin{equation}\label{eq:separation}
 \sigma_H-\sigma_c>6.0111984\times10^{-9}.
\end{equation}
\end{theorem}

\begin{remark}[Composition of the global certificate]\label{rem:localglobal}
An exact rational Krawczyk inclusion supplies the unique stationary point inside
its microscopic box.  At $\sigma_c$, Proposition~\ref{prop:longwave} covers $0<k^2\le1/2$ and a
weighted logarithmic norm covers $k^2\ge15625/16$.  The intervening compact band
is closed by three \emph{fixed} regions --- one exact tensor-product Bernstein
rectangle on each side of the critical strip, the right-hand one taken after the
reciprocal change $y=1/k^2$ that maps the whole high-wave interval to a single
rectangle, and exact convexity together with parameter monotonicity on the strip
itself.  The compact-band check in \path{global_continuum_certificate.py}
requires no adaptive subdivision.  An exact scalar shift then extends the
stability estimate back to equal diffusion.
\end{remark}

\begin{remark}[Quasi-one-dimensional stripes]\label{rem:2d}
On the Neumann rectangle $\Omega_\ell=(0,4\pi)\times(0,\ell)$ with
$0<\ell\le4\pi/125$, every transverse wave number obeys
$k_{nm}^2=(n/4)^2+(m\pi/\ell)^2\ge(125/4)^2$ for $m\ge1$ and is stable by the
logarithmic-norm bound \eqref{eq:lognorm}, while $(n,m)=(4,0)$ stays simple.  The
normalized transverse constant $\ell^{-1/2}$ enters $G_{21}$ and $\ell_1$ as the
positive factor $\ell^{-1}$, so all signs persist and the branch of
Theorem~\ref{thm:hopf} extends to locally orbitally stable stripes on rectangles
of aspect ratio at least $125{:}1$.  This is a quasi-one-dimensional statement,
not a genuinely two-dimensional one.
\end{remark}

\begin{corollary}[First Neumann instability and first competing mode]\label{cor:intrinsic}
On the fixed-mass space all modes are stable for $0\le\sigma<\sigma_H$.
For every
\begin{equation}\label{eq:postonsetwide}
 \sigma_H<\sigma<\sigma_5,
\end{equation}
Neumann mode $n=4$ ($k=1$, eigenfunction $\cos x$) has exactly one nonreal
conjugate pair in the open right half-plane, while every other admissible
Neumann mode is Hurwitz.  At $\sigma_5\approx0.70641714$, isolated in
\eqref{eq:sigma5}, mode $5$ acquires a simple imaginary pair crossing
into instability.  Mode $4$ remains unstable and the remaining modes
stay Hurwitz.  In particular the single-mode interval includes
$\sigma_H<\sigma\le 0.7064$ and has width greater than $0.0115$.
\end{corollary}

\begin{remark}[Continuum finite-wave interpretation]\label{rem:continuumintrinsic}
For $\sigma>\sigma_H$ sufficiently close to $\sigma_H$, the local continuum dispersion relation has an unstable open interval of wave numbers containing $k=1$.  Proposition~\ref{prop:longwave} gives stability for $0<k\le1/\sqrt2$, while the weighted logarithmic-norm estimate gives stability for $k\ge31.25$ throughout the full robustness interval $\Sigma_{\rm rob}$.  This continuum statement identifies an intrinsic finite-wave band, while Corollary~\ref{cor:intrinsic} is the fully effective bounded-domain result.
\end{remark}

Figure~\ref{fig:spectralatlas} separates four spectral facts that define the mechanism: one discrete spatial mode reaches neutral stability first on the chosen interval, the crossing eigenvalues are genuinely complex, the continuum instability occupies a bounded tongue separated from both $k=0$ and high wave numbers, and the certified global continuum minimum lies slightly below the quantized point $k=1$.

\subsection{Continuation at the wide-interval point}

The spectral interval in Corollary~\ref{cor:intrinsic} concerns the
homogeneous equilibrium. To follow the wave itself, put
$\tau=\sigma-\sigma_H$. At $\tau=1/100$ we enclose a positive
periodic stripe and prove stability against general small Neumann
perturbations on the fixed-mass leaf
(Theorem~\ref{thm:terminal-stripe}). In a suitable temporal phase,
the real part of its $S_0$ coefficient of $\cos x\,e^{i\theta}$
exceeds $2.51$, with $\theta$ the $2\pi$-periodic time angle.

Theorem~\ref{thm:stripe-connection} identifies this orbit with the
endpoint of a continuous family from Theorem~\ref{thm:hopf} on
$0<\tau\le1/100$. The proof uses a regular equation for the four
binding rates after removing the vanishing amplitude and fixing the
phase. Local uniqueness in a moving neighborhood identifies the
orbit. Theorem~\ref{thm:shifted-circle} counts the slowly decaying
directions for $0<\tau\le10^{-5}$. Theorem~\ref{thm:stripe-arc-stability}
uses this count to prove orbital stability up to $\tau=1/100$.
Theorem~\ref{thm:stripe-transverse-transfer} adds a decay estimate
for transverse perturbations on rectangles of width at most $\pi/8$.

\subsection{Waves under kinetic and transport constraints}

Table~\ref{tab:witness-roles} separates the proof roles of the three
points.  All give locally stable Neumann stripes, but their periodic
branch selection and quantitative spectral coverage differ.

\begin{table}[htbp]
\centering
\caption{Three independent exact parameter points and their certified
neighbourhoods.  No common parameter family joining the three examples is
asserted.  None is dimensionally calibrated.}
\label{tab:witness-roles}
{\small
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\linewidth}{@{}lcccl>{\raggedright\arraybackslash}X@{}}
\toprule
Point & $|I|$ & $n$ & Time & Circle & Coverage \\
\midrule
Wide interval & $4\pi$ & 4 & $30000t$ & Standing &
First continuum onset, discrete mode isolation and stability
throughout $0<\sigma-\sigma_H\le0.01$.\\
Balanced passive & $4\pi$ & 1 & $\gamma t$ & Standing &
Comparable currents, passive complexes and separate linear boxes.\\
Equal substrate & $4\pi$ & 1 & $t$ & Travelling &
Global chemical attraction and stable waves under passive caps
(Theorem~\ref{thm:passive-global-sink}).\\
\bottomrule
\end{tabularx}\par}
\smallskip
\begin{minipage}{\linewidth}\small
Here $n$ is the critical Neumann mode on $I=(0,|I|)$.
Time denotes reaction time in terms of PDE time $t$,
with arbitrary $\gamma>0$ for the balanced point.
The stable branch on the circle has period in space dividing
the circumference $4\pi$ for the wide point and $8\pi$ for the other two.
For comparison, the analytical construction uses $|I|=\pi$, $n=1$,
circle length $2\pi$ and slow time $\eps t$.
\end{minipage}
\end{table}

The balanced passive point combines comparable catalytic currents with a
strict upper bound on the mobility of each complex.  Its homogeneous
stability margin is also larger than at the wide-interval point.
\begin{theorem}[Balanced-throughput Hopf stripes with passive complex mobility]\label{thm:constrained}
For the exact data \eqref{eq:constrainedh}--\eqref{eq:constraineddiffusion}, consider
\[
 \partial_t c=\gamma\left[f(c)+\mu\diag(\widehat d)\partial_{xx}c\right]
\]
on $(0,4\pi)$ with no-flux boundary conditions and any $\gamma>0$.  The equilibrium $\widehat c^*$ is asymptotically stable for the well-mixed ODE on its stoichiometric class, and
\[
 \frac{\widehat\beta}{\widehat\alpha}=1.02415.
\]
Every enzyme--substrate complex satisfies the strict passive inequality
\begin{equation}\label{eq:passivecaps}
 \widehat d_{ES}<\min(\widehat d_E,\widehat d_S).
\end{equation}
Here $(ES,E,S)$ ranges over $(S_0K,K,S_0)$, $(S_1K,K,S_1)$,
$(S_2F,F,S_2)$, and $(S_1F,F,S_1)$.

Neumann mode $n=1$ has two simple Hopf crossings at
$\widehat\mu_L\approx0.00452$ and $\widehat\mu_H\approx0.09677$.
It has exactly one unstable nonreal conjugate pair between them and
is Hurwitz on both positive exterior intervals.  At the upper edge
all other modes on the fixed-mass tangent space are stable.

Decreasing $\mu$ through $\widehat\mu_H$ produces a transverse loss
of stability.  Since $\widehat\ell_1<0$, a locally orbitally stable
supercritical standing-stripe branch exists on the fixed-mass manifold
for $\mu$ just below $\widehat\mu_H$.  On the circle $\R/(8\pi\Z)$,
$\Rea\widehat c_s<\Rea\widehat c_c<0$, so standing waves are stable
modulo translations in space and time and travelling waves are unstable.
Appendix~\ref{app:balanced-passive} gives the certified enclosures
and the continuum stability bound \eqref{eq:constrainedray}.
\end{theorem}

The certified point is not isolated.  Two exact parameter neighbourhoods are
proved by \path{constrained_parameter_box_certificate.py}.

\begin{proposition}[Primitive-parameter neighbourhoods of the passive point]
\label{prop:constrainedbox}
Let every one of the fifteen positive reaction coordinates vary independently,
\begin{equation}\label{eq:constrainedreactionbox}
 (1-10^{-6})\theta\le\widetilde\theta\le(1+10^{-6})\theta,
 \qquad
 \theta\in\{\widehat h_1,\ldots,\widehat h_9,
 \widehat p,\widehat q,\widehat r,\widehat s,\widehat\alpha,\widehat\beta\}.
\end{equation}
Then the associated equilibrium is an exact positive mass-action steady state
--- the flux parameterization \eqref{eq:fluxparam} gives $N\widetilde v=0$
identically --- and it is asymptotically stable on its stoichiometric class for
every point of the box.  Separately, keep the reaction Jacobian at its exact
value and let all nine mobilities vary independently,
\begin{equation}\label{eq:constrainedtransportbox}
 (1-10^{-4})\widehat d_i\le\widetilde d_i\le(1+10^{-4})\widehat d_i,
 \qquad i=1,\ldots,9 .
\end{equation}
Then for every point of that box, Neumann mode $n=1$ has exactly one Hopf
crossing $\widetilde\mu_H$ with
\[
 0.094<\widetilde\mu_H<0.100,
\]
and $\Delta_1,\ldots,\Delta_7$ and $a_9$ stay positive while
$\partial_\mu\Delta_8>0$ throughout.
\end{proposition}

These two certificates treat reaction and transport perturbations separately.
They establish linear persistence only.  Neither bounds the nonlinear
coefficients uniformly over its box.

\paragraph{Equal substrate mobility.}
The next point imposes equal mobility of the three substrate forms.
The no-flux conclusion persists, while the preferred periodic branch changes.

\begin{theorem}[Equal-substrate stripes]\label{thm:equalsub}
For the exact rational data
\eqref{eq:equalh}--\eqref{eq:equald} in Appendix~\ref{app:equal-substrate},
the three substrate mobilities are equal,
$\widetilde d_{S_0}=\widetilde d_{S_1}=\widetilde d_{S_2}=1$, every complex
satisfies the strict passive inequality \eqref{eq:passivecaps}, and
$\widetilde\beta/\widetilde\alpha=1.46$.  The two free enzymes have
mobility ratios
\begin{equation}\label{eq:equalenzyme}
 \frac{\widetilde d_K}{\widetilde d_{S_0}}=0.295,
 \qquad
 \frac{\widetilde d_F}{\widetilde d_{S_0}}=0.616 .
\end{equation}
The equilibrium is asymptotically stable for the well-mixed ODE on its
stoichiometric class.  On $(0,4\pi)$ let the diffusion matrix be
$\mu\diag(\widetilde d)$ and write $\xi=\mu n^2/16$ for mode $n$.
The eighth Hurwitz determinant has exactly two simple positive zeros,
$\xi_-\approx0.00260$ and $\xi_+\approx0.02323$.  The dispersion matrix
has exactly one unstable nonreal conjugate pair for $\xi_-<\xi<\xi_+$
and is Hurwitz on both positive exterior intervals.

At $\widetilde\mu_H=16\xi_+\approx0.37172$, mode $n=1$ is the only
critical Neumann mode on the fixed-mass leaf.  As $\mu$ decreases
through this value, the pair crosses transversally into instability.
The sign $\widetilde\ell_1<0$ gives a locally orbitally stable
supercritical standing-stripe branch.  On the periodic circle
$\R/(8\pi\Z)$, the ordering $\Rea\widetilde c_c<\Rea\widetilde c_s<0$
instead gives stable travelling waves and unstable standing waves
modulo spatial and temporal translations.
\end{theorem}

Appendix~\ref{app:equal-substrate} gives the proof and enclosures.
The reversal of \eqref{eq:O2ordering} shows that reaction topology
alone does not determine periodic wave selection.  The balanced and
equal-substrate points have opposite signs of $\Rea(c_s-c_c)$ on the
same circle, although both have stable local stripes under no-flux
conditions.

The separate linear checks in \path{equal_substrate_box_certificate.py}
give well-mixed stability under independent relative perturbations of
the fifteen reaction coordinates by at most $10^{-6}$.  With reactions
fixed, the nine mobilities may vary independently by up to $10^{-4}$
in relative terms, allowing unequal substrate mobilities.
Throughout this transport box, $a_9$ and $\Delta_1,\ldots,\Delta_7$ are
positive for $0.020\le\xi\le0.030$, and $\Delta_8$ changes sign between
the endpoints.  These bounds give a mode-$1$ imaginary-pair crossing
in the bracket.  They establish neither uniqueness nor transversality
over the entire transport box.

\begin{proposition}[Joint local persistence]\label{prop:jointbox}
Independently perturb all nine inverse concentrations, six flux coordinates,
and nine mobilities of Theorem~\ref{thm:equalsub} by relative factors in
$[1-10^{-9},1+10^{-9}]$.  For every resulting parameter point the equilibrium
is positive and well-mixed stable, the passive complex caps and slower-enzyme
inequalities remain strict, and mode $n=1$ has a unique Hopf root in the box
specified in Appendix~\ref{app:jointbox}.  At that root all $n\ge2$ modes are
stable, the crossing enters instability as the diffusion scale decreases,
and $\ell_1<-1/10$ in the fixed-component normalization $q_{S_0}=1$.
Consequently a locally orbitally stable supercritical Neumann stripe branch
exists on the corresponding fixed-mass leaf.  This includes the slice on
which all three substrate mobilities remain equal.
\end{proposition}

This is an explicit joint persistence statement, including nonlinear signs.
Its small radius is a limitation of the present enclosure, not a measured
biochemical tolerance or an upper bound on the true stability region.  Neither
a parameter-uniform finite-amplitude radius nor a global continuum onset
minimum is asserted on this box.

\section{Why diagonal diffusion excludes intrinsic stationary onset}\label{sec:nogo}

We give the proof mechanism for Theorem~\ref{thm:nogo}; the accompanying exact certificate expands and checks every polynomial identity.  The convex steady-state parameterization and the closure of $J\Diff^{-1}$ inside the same Jacobian family are the determinant framework developed by Conradi et~al.~\cite{ConradiMinchevaUecker2026}.  Their criterion supplies sufficient conditions for stationary spatial instability.  The coefficient implication $c_6>0\Rightarrow c_5>0$ also appears in Vassena~\cite[Proposition 4.2]{Vassena2026}, even for independent positive reaction elasticities; its positive-remainder identity covers $c_6=0$ as well.  We retain a self-contained six-flux-block proof here.  The contribution is its use to classify every positive stationary dispersion root, including the equality boundary, and obtain the finite-wave no-go theorem, not priority for that coefficient implication.

Let $J=J(h,v)$ have the convex form \eqref{eq:convexJ}, and let $\Diff=\diag(\delta_i)>0$.  Set
\begin{equation}\label{eq:eta}
 \eta_i=\frac{h_i}{\delta_i}.
\end{equation}
Then
\begin{equation}\label{eq:closure}
 J\Diff^{-1}=N\diag(v)Y^T\diag(\eta)=J(\eta,v),
\end{equation}
so right multiplication by inverse diffusion leaves the positive steady-state Jacobian family invariant.  Moreover,
\begin{equation}\label{eq:detclosure}
 \det(J-\mu\Diff)=\det(\Diff)\det(J\Diff^{-1}-\mu I).
\end{equation}
Thus stationary dispersion roots are positive real eigenvalues of another Jacobian in the same convex family.

For $B=J(\eta,v)$, the characteristic polynomial factors as
\begin{equation}\label{eq:degree6}
 \det(zI-B)=z^3P(z),\qquad
 P(z)=z^6+c_1z^5+c_2z^4+c_3z^3+c_4z^2+c_5z+c_6.
\end{equation}
Exact expansion gives
\begin{equation}\label{eq:c14}
 c_1,c_2,c_3,c_4>0,
\end{equation}
and
\begin{equation}\label{eq:c6H}
 c_6=\alpha\beta\mathcal A\mathcal B\mathcal C\mathcal D\,H(\eta),
\end{equation}
where
\[
 \mathcal A=p+\alpha,\quad \mathcal B=q+\beta,
 \quad\mathcal C=r+\beta,\quad\mathcal D=s+\alpha.
\]
The only delicate coefficient is $c_5$.  Appendix~\ref{app:nogo} decomposes it into six flux blocks and proves two positive-remainder identities.  If $H\ge0$, those identities give
\[
 C_\alpha+C_{\mathcal A}>0,
 \qquad C_\beta+C_{\mathcal C}>0.
\]
Because $C_\alpha,C_\beta>0$, $\mathcal A>\alpha$, and $\mathcal C>\beta$,
\begin{align*}
 \mathcal A C_\alpha+\alpha C_{\mathcal A}
 &=\alpha(C_\alpha+C_{\mathcal A})
   +(\mathcal A-\alpha)C_\alpha>0,\\
 \mathcal C C_\beta+\beta C_{\mathcal C}
 &=\beta(C_\beta+C_{\mathcal C})
   +(\mathcal C-\beta)C_\beta>0.
\end{align*}
In the six-block formula \eqref{eq:c5blocks}, the two potentially mixed pairs are therefore
\begin{align*}
 \mathcal A\mathcal B\mathcal C\mathcal D\,\beta C_\alpha
 +\mathcal B\mathcal C\mathcal D\,\alpha\beta C_{\mathcal A}
 &=\mathcal B\mathcal C\mathcal D\,\beta
   (\mathcal A C_\alpha+\alpha C_{\mathcal A})>0,\\
 \mathcal A\mathcal B\mathcal C\mathcal D\,\alpha C_\beta
 +\mathcal A\mathcal B\mathcal D\,\alpha\beta C_{\mathcal C}
 &=\mathcal A\mathcal B\mathcal D\,\alpha
   (\mathcal C C_\beta+\beta C_{\mathcal C})>0.
\end{align*}
The remaining two blocks are coefficientwise positive.  Hence
\begin{equation}\label{eq:c5implication}
 H(\eta)\ge0\quad\Longrightarrow\quad c_5>0.
\end{equation}
The detailed polynomial $H$ and all coefficient certificates are recorded in Appendix~\ref{app:nogo} and in the supplementary script.

If $H>0$, every coefficient of $P$ is positive, so $P(z)>0$ for $z>0$.  If $H=0$, then
\[
 P(z)=z\bigl(z^5+c_1z^4+c_2z^3+c_3z^2+c_4z+c_5\bigr)>0
 \qquad(z>0),
\]
so the boundary case also has no stationary cutoff.  If $H<0$, then $c_6<0$.  The coefficient sequence has exactly one sign change regardless of the sign of $c_5$.  Descartes' rule of signs, together with $P(0)<0$ and $P(z)\to+\infty$, gives exactly one positive root $\mu_*$.  For $0<\mu<\mu_*$, $P(\mu)<0$, and \eqref{eq:detclosure} yields
\begin{equation}\label{eq:positiveDet}
 \det(J-\mu\Diff)>0.
\end{equation}
A real nonsingular $9\times9$ matrix has nonreal eigenvalues in conjugate pairs with positive product.  A positive determinant in odd dimension forces an odd number of positive real eigenvalues.  Hence all $0<\mu<\mu_*$ are already unstable, proving Theorem~\ref{thm:nogo}.

Set $\eta_i=h_i/d_i(\sigma)$.  Exact natural interval evaluation over the full robustness interval gives
\begin{equation}\label{eq:Hpoint}
 15.8357967817717
 <H(\eta)<
 18.3549603313389
 \qquad(\sigma\in\Sigma_{\rm rob}).
\end{equation}
On the tight root enclosure $\Sigma_H$, this narrows to
\[
 16.1423833351720019<H(\eta)<16.1423833351721222.
\]
Thus Theorem~\ref{thm:nogo} independently predicts the absence of a positive stationary dispersion root not only at the Hopf point but throughout the certified post-onset interval.  This is a direct cross-check between the parameter-free stationary theorem and the separate mode-by-mode Hopf certificate.

This argument excludes only local stationary onset from the homogeneous branch.  It does not exclude disconnected finite-amplitude steady patterns.  It also does not obstruct the oscillatory crossing of Theorem~\ref{thm:hopf}, because a determinant sign cannot detect a conjugate pair crossing the imaginary axis.

The conclusion is network-specific, not a generic consequence of conservation laws.  Mass-conserving reaction--diffusion systems are naturally interpreted through mass redistribution \cite{BraunsHalatekFrey2020}, and conserved systems can possess genuine finite-wavenumber stationary bands --- pattern formation under a conservation law is analysed in general by Matthews and Cox~\cite{MatthewsCox2000}, and Conradi et~al.~\cite{ConradiMinchevaUecker2026} collect further examples.  Theorem~\ref{thm:nogo} rules out that stationary possibility for this particular dual-phosphorylation Jacobian family.

\section{Symmetry and diffusion-created wave onset}\label{sec:involution}

Reversing the phosphorylation sequence and exchanging the two enzymes
defines the involution
\begin{equation}\label{eq:sigma}
 \iota:\ S_0\leftrightarrow S_2,\quad K\leftrightarrow F,\quad
 S_0K\leftrightarrow S_2F,\quad S_1K\leftrightarrow S_1F,\quad
 S_1\ \text{fixed}.
\end{equation}
This exchanges reactions $j$ and $j+6$ for $1\le j\le6$.  On
$\theta=(h,p,q,r,s,\alpha,\beta)$ it permutes $h$ by the species
permutation $P_\iota$ and exchanges $(p,q,\alpha)$ with $(r,s,\beta)$.
Thus \eqref{eq:convexJ} and \eqref{eq:fluxparam} give
\begin{equation}\label{eq:conjugation}
 P_\iota J(\theta)P_\iota^{-1}=J(\iota\theta),\qquad
 P_\iota\Diff(d)P_\iota^{-1}=\Diff(\iota d).
\end{equation}
Call the data \emph{symmetric} if both $\theta$ and $d$ are fixed.
There are five independent inverse concentrations $h_1,\ldots,h_5$,
three flux coordinates $p,q,\alpha$ and five mobilities $d_1,\ldots,d_5$.
In particular $\beta=\alpha>0$.

\begin{theorem}[Stationary onset on the well-mixed stable symmetric locus]\label{thm:nowave}
For symmetric positive data and positive diagonal diffusion,
write $A=K^*$, $B=S_0K^*$ and $E=S_1K^*$.  On the homogeneous
fixed-mass tangent space the following alternatives hold.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item If $A+E<B$, the Jacobian has a positive real eigenvalue.
\item If $A+E=B$, it has a simple zero eigenvalue and all other
      eigenvalues have negative real part.
\item If $A+E>B$, it is Hurwitz.
\end{enumerate}
In cases (ii) and (iii), $J-\mu\Diff$ is Hurwitz for every $\mu>0$
if and only if
\begin{equation}\label{eq:nowavethreshold}
 d_K K^*+d_{S_1K} S_1K^*\ \ge\ d_{S_0K} S_0K^* .
\end{equation}
When the inequality fails there is one simple stationary cutoff $\mu_*>0$.
There is exactly one unstable eigenvalue, real and positive, for
$0<\mu<\mu_*$, and the spectrum is Hurwitz for $\mu>\mu_*$.
No nonzero imaginary eigenvalue occurs at positive wave strength in
either case.  We make no wave exclusion in case (i).
\end{theorem}

\begin{proof}
\emph{The two invariant blocks.}
Use coordinates $(S_0,K,S_0K,S_1,S_1K)$ for the perturbations in the
symmetric subspace, where each partner has the same perturbation.
In the antisymmetric subspace each partner has the opposite perturbation
and the $S_1$ perturbation vanishes.  Write the paired entries of
$\diag(v)Y^T\diag(h)$ as
\[
\begin{array}{llll}
 x=(p+\alpha)h_1, & y=(p+\alpha)h_2, & u=ph_3, & c=\alpha h_3,\\
 X=(q+\alpha)h_4, & Y_b=(q+\alpha)h_2, & U=qh_5, & C=\alpha h_5 .
\end{array}
\]
These eight elasticities have seven degrees of freedom.  Indeed,
$yc(U+C)=Y_b C(u+c)$, and given positive entries satisfying this relation
one can choose any $\alpha>0$, set $p=\alpha u/c$, $q=\alpha U/C$,
and recover each $h_i$ by division.

With $D_+=\diag(d_1,d_2,d_3,d_4,d_5)$, inserting the symmetric
perturbations into the four reaction triples gives
\[
 A_+=
 \begin{pmatrix}
 -x&-y&u&0&C\\
 -x&-y-Y_b&u+c&-X&U+C\\
 x&y&-u-c&0&0\\
 0&-2Y_b&2c&-2X&2U\\
 0&Y_b&0&X&-U-C
 \end{pmatrix}-\mu D_+ .
\]
The two arms contribute equally to the fourth row.  Delete that row
and column to form $A_+'$.  Of the remaining entries only the catalytic
input from $S_1F$ to $S_0$ uses a partner perturbation, so
\begin{equation}\label{eq:signflip}
 A_-=A_+'-2C\,e_1e_4^T.
\end{equation}
Writing $Q=\det(zI-A_-)$ and $P_5=\det(zI-A_+)$ gives
\begin{equation}\label{eq:symmetricfactor}
 \det\bigl(zI-(J-\mu\Diff)\bigr)=Q(z)P_5(z).
\end{equation}

\emph{The symmetric sector.}
The matrix $A_++\mu D_+$ is the Jacobian of the auxiliary cycle
\[
 S_0+K\ \rightleftharpoons\ S_0K\ \longrightarrow\
 S_1+K\ \rightleftharpoons\ S_1K\ \longrightarrow\ S_0+K
\]
with its fourth row doubled.  The incoming and outgoing fluxes at
each of the first two complexes are $p+\alpha$, and at each of the
last two they are $q+\alpha$.  To compensate for the doubled row take
$H_+=\diag(h_1,h_2,h_3,h_4/2,h_5)$.  With
$\varphi_1=h_1w_1+h_2w_2$, $\varphi_2=h_3w_3$,
$\varphi_3=h_4w_4+h_2w_2$ and $\varphi_4=h_5w_5$, multiplication gives
\begin{equation}\label{eq:dissipativity}
\begin{aligned}
 w^T(H_+A_++A_+^TH_+)w
 & =-(2p+\alpha)(\varphi_1-\varphi_2)^2
    -\alpha(\varphi_2-\varphi_3)^2\\
 &\quad -(2q+\alpha)(\varphi_3-\varphi_4)^2
    -\alpha(\varphi_4-\varphi_1)^2\\
 &\quad -2\mu\,w^TH_+D_+w .
\end{aligned}
\end{equation}
This is negative definite for $\mu>0$.  At $\mu=0$ the symmetric
fixed-mass subspace is the span of the three successive complex
differences of the auxiliary cycle, each multiplied by
$T=\diag(1,1,1,2,1)$.  Indeed they are independent and satisfy the two
constraints $w_2+w_3+w_5=0$ and $2w_1+2w_3+w_4+2w_5=0$.
Equality in \eqref{eq:dissipativity} makes $w$ orthogonal to each
such vector in the $H_+$ inner product, since all four potentials
coincide.  Thus the homogeneous restriction is also Hurwitz.

\emph{The antisymmetric sector.}
Set $\zeta_j=z+\mu d_j$,
$G=(\zeta_1+x)(\zeta_3+c)+u\zeta_1$ and $H=\zeta_5+U+C$.
Expansion along the last column of $zI-A_-$ gives
\begin{equation}\label{eq:Qfactor}
 Q=\zeta_2GH+Y_b\zeta_5G+y\zeta_1\zeta_3H-xY_bC\zeta_3 .
\end{equation}
In particular the $(1,4)$ cofactor is $-xY_b\zeta_3$, so the last
term changes sign under the reversal in \eqref{eq:signflip}.
Write $Q=z^4+a_1z^3+a_2z^2+a_3z+a_4$, where the $a_j$ depend on $\mu$.
Only the last term of \eqref{eq:Qfactor} is negative, and it has total
degree one in $(z,\mu)$.  Hence $a_1,a_2>0$ and both $a_3$ and
$\Xi=a_4/\mu$ are strictly increasing polynomials on $\mu\ge0$, with
$\Xi$ extended by cancellation.  In fact the degree-four part
$\zeta_1\zeta_2\zeta_3\zeta_5$ gives both polynomials positive leading
coefficients.  With $F=x\alpha(q+\alpha)/(ABE)>0$ the linear terms give
\[
 a_3(0)=F(A+E-B),\qquad
 \Xi(0)=F(d_2A+d_5E-d_3B).
\]

For $\mu=0$ the antisymmetric fixed-mass constraint is the vanishing
of the perturbation of $K+S_0K+S_1K$.  The quotient by this invariant
hyperplane has zero dynamics, so the restricted characteristic
polynomial is $Q(z)/z$.  Put $L=x+u+c$ and $M=U+C$.  At $\mu=0$,
\[
 a_1=L+M+Y_b+y,\quad a_2=xc+L(M+Y_b)+yM,\quad
 a_3=xc(M+Y_b)-xY_bC .
\]
Thus $a_1a_2-a_3=(L+y)xc+a_1[L(M+Y_b)+yM]+xY_bC>0$.
The cubic Hurwitz criterion gives (iii), the factorization
$z(z^2+a_1z+a_2)$ gives (ii), and the negative constant term
in (i) forces a positive root.

\emph{Exclusion of a nonzero imaginary pair.}
Suppose $A+E\ge B$.  For positive $\mu$ the third quartic Hurwitz
determinant satisfies
\[
 \Delta_3=a_1a_2a_3-a_3^2-a_1^2a_4>0 .
\]
Here is the exact polynomial check.  Substitute
$B=(A+E)/(1+\xi)$, $\xi\ge0$, and use
\[
 (y,Y_b)=\frac{(p+\alpha,q+\alpha)}{A},\qquad
 (u,c)=\frac{(p,\alpha)}{B},\qquad
 (U,C)=\frac{(q,\alpha)}{E}.
\]
Extract $a_j=[z^{4-j}]Q$ from \eqref{eq:Qfactor}.  Expand
$A^3 E^3(A+E)^3\Delta_3$ in $x,p,q,\alpha,A,E,\xi$, the four
mobilities $d_1,d_2,d_3,d_5$ and the wave strength $\mu$.
The integer coefficient check in \path{symmetric_locus_certificate.py}
gives $11{,}289$ nonzero monomials, all positive.  Strict positivity
also holds at $\xi=0$ for $\mu>0$ because the coefficient of $\mu^6$
in $\Delta_3$ is
$\prod_{i<j}(d_i+d_j)>0$ over indices $1,2,3,5$, by expansion of
the degree-four part of $Q$.  At $\mu=\xi=0$ the determinant vanishes,
as required by (ii).  If $Q(i\omega)=0$ with real $\omega\ne0$, its
imaginary part forces $\omega^2=a_3/a_1$, and the real part then forces
$\Delta_3=0$.  This excludes the pair for every $\mu>0$.

Finally $a_3>0$ for $\mu>0$.  If $a_4>0$, then
$a_1a_2-a_3=(\Delta_3+a_1^2a_4)/a_3>0$ and $Q$ is Hurwitz.
If $\Xi(0)\ge0$, strict increase gives this conclusion for every
$\mu>0$, including equality in \eqref{eq:nowavethreshold}.
Otherwise $\Xi$ has one positive root $\mu_*$ with $\Xi'(\mu_*)>0$.
At that root $Q/z$ is Hurwitz by $a_3>0$ and
$a_1a_2-a_3=\Delta_3/a_3>0$.  The simple zero moves with derivative
$-\mu_*\Xi'(\mu_*)/a_3(\mu_*)<0$.  There is therefore one unstable
eigenvalue just below $\mu_*$.  The absence of further imaginary-axis
roots keeps that count constant on $0<\mu<\mu_*$, and reality
of the coefficients forces this single root to be real.
\end{proof}

\begin{corollary}[Wave instability requires symmetry breaking]\label{cor:symbreak}
Every finite-wavenumber oscillatory onset from a well-mixed stable
equilibrium with positive diagonal diffusion breaks the joint symmetry
of the steady state, fluxes and mobilities in \eqref{eq:conjugation}.
\end{corollary}

\begin{proof}
For symmetric data, stability rules out case (i) of
Theorem~\ref{thm:nowave}, and both other cases exclude the required
imaginary pair.
\end{proof}

This condition concerns the full parameter tuple.  For instance, the
balanced passive point in Theorem~\ref{thm:constrained} has comparable
catalytic currents but unequal paired concentrations and mobilities.

\begin{proposition}[Even characteristic data and simple branches]\label{prop:secondorder}
Let $\varepsilon\mapsto(\theta(\varepsilon),d(\varepsilon))$ be a real-analytic parameter
curve through a symmetric point that \emph{reverses} under the
involution,
\[
 \iota\theta(\varepsilon)=\theta(-\varepsilon),\qquad
 \iota d(\varepsilon)=d(-\varepsilon),
\]
and let $A(\varepsilon)=J(\theta(\varepsilon))-\mu\Diff(d(\varepsilon))$.  Then
$A(\varepsilon)$ and $A(-\varepsilon)$ are similar.  Hence their characteristic
polynomials agree and the spectrum, counted as a multiset, is invariant under
$\varepsilon\mapsto-\varepsilon$ for every $\mu$.  If $\lambda_0$ is a simple
eigenvalue of $A(0)$, the unique analytic eigenvalue branch through $\lambda_0$
is even and therefore has zero first derivative at $0$.  At a multiple
eigenvalue, labeled branches may instead be exchanged by the involution and
need not be even individually.
\end{proposition}

\begin{proof}
By \eqref{eq:conjugation}, $P_\iota A(\varepsilon)P_\iota^{-1}
=J(\iota\theta(\varepsilon))-\mu\Diff(\iota d(\varepsilon))
=J(\theta(-\varepsilon))-\mu\Diff(d(-\varepsilon))=A(-\varepsilon)$.
Similar matrices have equal characteristic polynomials.  For a simple
eigenvalue, analytic perturbation theory gives a unique local branch through
$\lambda_0$.  Invariance of the spectral multiset identifies the branches at
$\varepsilon$ and $-\varepsilon$, proving evenness.  Similarity alone gives no
such labeling at a multiple eigenvalue.  The eigenvalues of
$\left(\begin{smallmatrix}0&\varepsilon\\ \varepsilon&0\end{smallmatrix}\right)$,
for example, are $\pm\varepsilon$.
\end{proof}

This evenness is local to each simple branch.  It gives no uniform
lower bound on the asymmetry required for a wave instability.

\section{An analytical construction of stable standing stripes}
\label{sec:rational-stripe-design}

To prove Theorem~\ref{thm:analytical-stripe-family} we first take
the limits $\eps\downarrow0$, $\delta\downarrow0$,
$b\downarrow0$ in that order. On the resulting graph of fast
equilibria we prescribe the critical eigenpair and use the graph's
curvature to compute the cubic coefficients. Restoring the parameters
in reverse order requires two extra checks. At $b=0$ a new conservation
law makes the homogeneous response singular. As $\delta$ and $\eps$
shrink, modes with diverging wave numbers can escape any calculation
at fixed wavelength. We resolve the first difficulty by dividing one
balance equation by $b$ and the second by estimating the resolvent
on each fast scale.

\subsection{A scalar positive fast-equilibrium graph}
\label{sec:scalar-fast-graph}

The two active complexes have the same normalized concentration at
fast equilibrium. The free enzyme concentrations then follow from
the enzyme totals and the free substrates from the binding balances.
Only the substrate mass equation remains.

\begin{theorem}[One scalar equation for the entire positive fast graph]
\label{thm:scalar-fast-graph}
Fix positive inverse equilibrium concentrations $h_i$ in the specified species
order $(S_0,K,C_0,S_1,C_1,S_2,F,Q_2,Q_1)$, and positive fast fluxes
$p_{\!f},s,\alpha$.  Set $q_{\!f}=r=\beta=0$ and normalize $x_i=h_i c_i$.
The positive fast equilibria are exactly
\[
 x_{C_0}=x_{Q_1}=x_{S_0}x_K=x_{S_1}x_F=t>0,
\]
with $C_1,S_2,Q_2$ arbitrary positive spectators.  On every positive fast
mass leaf, define
\[
 T=S_0+S_1+C_0+Q_1,\qquad E=K+C_0,\qquad G=F+Q_1,
\]
and constants
\[
 a=h_{C_0}^{-1},\quad d=h_{Q_1}^{-1},\quad
 U=(h_{S_0}h_K)^{-1},\quad V=(h_{S_1}h_F)^{-1}.
\]
There is exactly one positive fast equilibrium, obtained from the unique
solution of
\begin{equation}\label{eq:scalar-fast-mass}
 T=\Phi(t;E,G):=\frac{Ut}{E-at}+\frac{Vt}{G-dt}+(a+d)t,
 \qquad 0<t<\min\{E/a,G/d\}.
\end{equation}
The equilibrium depends real-analytically on the six positive conserved
coordinates and on the positive parameters $h_i$.
The graph is independent of $p_{\!f},s,\alpha$.
\end{theorem}

\begin{proof}
The $C_0$ and $Q_1$ equations give
$(p_{\!f}+\alpha)(x_{S_0}x_K-x_{C_0})=0$ and
$(s+\alpha)(x_{S_1}x_F-x_{Q_1})=0$.  Substitution in the $S_0$
equation gives $\alpha(x_{Q_1}-x_{C_0})=0$.  These three identities
are also sufficient for every fast reaction equation to vanish.  The six
displayed totals and spectator coordinates are independent fast invariants.
Now $C_0=at$, $Q_1=dt$, $K=E-at$, $F=G-dt$, so
$S_0=Ut/(E-at)$ and $S_1=Vt/(G-dt)$, proving the scalar equation.
Throughout its stated domain,
\[
 \Phi_t=\frac{UE}{(E-at)^2}+\frac{VG}{(G-dt)^2}+a+d>0.
\]
Moreover $\Phi(0;E,G)=0$ and $\Phi$ diverges to $+\infty$ at the
upper endpoint, including when the two denominators vanish together.
Existence and uniqueness follow for every $T,E,G>0$.  The analytic implicit
function theorem applies at every interior solution, and uniqueness joins
these local graphs into the claimed global positive graph.
\end{proof}

\begin{proposition}[Rate-free tangent and curvature return]
\label{prop:scalar-graph-return}
Write $y=(t,k,f,C_1,S_2,Q_2)$ with $k=x_K$, $f=x_F$, and let
\[
 \Gamma(y)=\left(\frac{t}{h_{S_0}k},\frac{k}{h_K},at,
 \frac{t}{h_{S_1}f},C_1,S_2,\frac{f}{h_F},Q_2,dt\right)^T.
\]
Let $L$ send concentrations to the six conserved coordinates in
Theorem~\ref{thm:scalar-fast-graph}.  At any positive reference point set
$A=L\Gamma'$, $R_m=\Gamma'A^{-1}$, $Q=I-R_mL$, and
$\eta_u=A^{-1}u$.  The fast graph in mass coordinates has derivatives
\begin{align*}
 H_m(u,v)&=Q\Gamma''(\eta_u,\eta_v),\\
 \eta_{uv}&=-A^{-1}L\Gamma''(\eta_u,\eta_v),\\
 T_m(u,v,w)&=Q\bigl[\Gamma'''(\eta_u,\eta_v,\eta_w)
 +\Gamma''(\eta_{uv},\eta_w)
 +\Gamma''(\eta_{uw},\eta_v)
 +\Gamma''(\eta_{vw},\eta_u)\bigr].
\end{align*}
If $R,P$ are any dual singular chart, $J_0R=0$, $PR=I$, $PJ_0=0$, then
$S=LR$ is invertible and
$R_mS=R$, $H_m(Su,Sv)=H(u,v)$, and
$T_m(Su,Sv,Sw)=T(u,v,w)$.
Here $H,T$ denote the second and third derivatives of the same
fast graph in the conserved coordinates defined by $P$.
\end{proposition}

\begin{proof}
The positive mass graph proves $A$ invertible.  Differentiate
$L\Gamma(y(m))=m$ once, twice, and three times.  The first derivative is
$A^{-1}$; solving the higher equations gives the displayed formulas.
Both $L$ and $P$ are bases for the same six-dimensional annihilator of the
fast stoichiometric space, so $L=SP$ and the two graphs differ only by the
linear conserved-coordinate transformation $m-m_*=Su$.  Their derivatives
therefore transform as stated.  No inverse of a kinetic fast matrix is
required.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/analytical_fast_equilibrium_graph.png}
\caption{The scalar fast graph and its sensitivity.  The balanced
illustrative data $(E,G,a,d,U,V)=(2,2,1,1,1,1)$ give
$\Phi(t)=2t/(2-t)+2t$ on $0<t<2$, with unique solution $t=1$
at prescribed mass $T=4$ and $dt/dT=1/6$.  The plotted inverse is
$(T+6-\sqrt{(T-2)^2+32})/4$. These illustrative data differ from
the Hopf parameters. Concavity alone does not determine the cubic sign.}
\label{fig:analytical-fast-graph}
\end{figure}

\subsection{Solving for the diffusivities from a prescribed eigenpair}

Work in slow time $\tau=\eps t$. At $\delta=0$ the terminal balance
sets $x_{Q_2}=x_{S_2}x_F$. At $b=0$ the reservoir $S_2$ then decouples,
and only the binding of $S_1$ to $K$ acts on the remaining fast
invariants. Its net slow flux is $v(x_{S_1}x_K-x_{C_1})$.

The active species in order are $(S_0,K,C_0,S_1,C_1,F,Q_1)$.
Their concentrations are $(12,1/25,8,4,3/2,27,1/2)$.
On the fast graph their normalized
concentrations are $(t/k,k,t,t/f,a_1,f,t)$.
Let $R$ be its physical tangent and $L$ the rows for kinase total,
phosphatase total, active substrate total, and $C_1$:
\[
 R=\begin{pmatrix}
 12&-12&0&0\\0&1/25&0&0\\8&0&0&0\\4&0&-4&0\\
 0&0&0&3/2\\0&0&27&0\\1/2&0&0&0
 \end{pmatrix},\qquad
 U=LR=\begin{pmatrix}
 8&1/25&0&3/2\\1/2&0&27&0\\49/2&-12&-4&3/2\\0&0&0&3/2
 \end{pmatrix}.
\]
These are linearized coordinate matrices; the nonlinear graph retains
its variable capacity and curvature.
Prescribe
\begin{equation}\label{eq:rational-prescribed-q}
 q_0=(-1/5-2i/5,\,-11+12i,\,1,\,-1/6+2i/3)^T,
 \qquad \rho=\omega=1.
\end{equation}
With $B_{\rm lin}=e_4(1,1,-1,-1)$, the equation
\[
 \bigl(vB_{\rm lin}-LDR\bigr)q_0=iUq_0
\]
is linear over the reals in the seven diffusivities and the binding flux
$v$. More explicitly,
\[
 \begin{aligned}
 Rq_0=\bigl(&648/5-744i/5,\,-11/25+12i/25,\,-8/5-16i/5,\\
            &-24/5-8i/5,\,-1/4+i,\,27,\,-1/10-i/5\bigr)^T.
 \end{aligned}
\]
The $F+Q_1$ row first determines $d_F,d_{Q_1}$; the $C_1$ row determines
$d_{C_1},v$; the kinase-total row determines $d_K,d_{C_0}$; and the
substrate-total row determines $d_{S_0},d_{S_1}$.  Each step is a real
two-by-two linear solve.  The resulting positive rational data are
\begin{equation}\label{eq:rational-designed-diffusion}
 \begin{split}
 D_a&=\frac1{857088}\diag(226589,2193984,117264,30894231,\\
 &\hspace{41mm}1284864,420608,115278336),\\
 v&=\frac{85}{744}.
 \end{split}
\end{equation}
In this four-dimensional construction write
$M(\rho)=U^{-1}(vB_{\rm lin}-\rho L D_aR)$.
For the cubic calculation write $q=q_0/27$ in reduced coordinates
and $q_p=Rq$ in physical coordinates, so $(q_p)_F=1$.

\begin{theorem}[An exactly placed upper Hopf edge]
\label{thm:rational-designed-hopf}
For the data in \eqref{eq:rational-designed-diffusion}, the pencil
\[
 U^{-1}(vB_{\rm lin}-\rho L D_aR)
\]
has a simple transverse upper Hopf edge at
$\rho=1$, with frequency one.  It is Hurwitz for every $\rho>1$.
There is exactly one lower edge in $(0,1)$ and one unstable conjugate pair
between the two edges.  The homogeneous nonconservation eigenvalue is
negative.
\end{theorem}

\begin{proof}
Substitution of the displayed vector verifies the eigenpair using four
complex equations.  At $\rho=1$ the characteristic polynomial factors as
\[
 (z^2+1)(z^2+a z+b),\qquad
 a=\frac{24474350233}{9351330048}>2,\quad
 b=\frac{22798135471421}{13914779111424}>1.
\]
For general $\rho$ its four coefficients are
\begin{align*}
 a_1&=(23444438553\rho+1029911680)/9351330048,\\
 a_2&=5\rho(18261230168527\rho+3766518581180)/41744337334272,\\
 a_3&=\rho^2(23638231127379019\rho+17004070664342645)
       /15528893488349184,\\
 a_4&=\rho^3(71022562555783951\rho+81633752560851065)
       /93173360930095104.
\end{align*}
They are positive, and
\begin{align*}
 \Delta_2&=\frac{\rho P_2(\rho)}{390365076047825973805056}>0,\\
 P_2(\rho)&=1546403967072749688549459\rho^2
             +108108782089593109111820\rho\\
 &\qquad+19395907398471550912000.
\end{align*}
Direct multiplication gives
\[
 \Delta_3=\frac{36125\rho^3(\rho-1)}
 {6061937687518018779893276764712472674304}
 (A\rho^2+B\rho-C),
\]
where
\[\begin{aligned}
 A&=207910164576827188046407919417245389,\\
 B&=11817073292062426213844010565567828,\\
 C&=7346328723018331530967104964367872.
\end{aligned}\]
Here $A>C>0$ and $B>0$.  The quadratic has one negative root and exactly
one positive root in $(0,1)$.  The quartic Routh test gives stability outside the two positive roots
and two unstable roots between them; positive coefficients exclude
positive real roots.  At either edge the polynomial factors as
$(z^2+a_3/a_1)(z^2+a_1z+a_1a_4/a_3)$, so the imaginary pair is simple.
For a pair $s\pm i\omega$ and stable quadratic $z^2+Az+B_0$,
\[
 \left.\partial_s\Delta_3\right|_{s=0}
 =-2A\{(B_0-\omega^2)^2+A^2\omega^2\}<0.
\]
The two simple zeros of $\Delta_3$ therefore give transverse crossings.
In particular the upper crossing has negative real-part derivative.
No algebraic root enters the nonlinear calculation.  At $\rho=0$ the reaction has
rank one and negative trace, leaving precisely the three conserved zeros.
\end{proof}

\subsection{A phase inequality replaces the fast-tail determinant}
\label{sec:rational-phase-tail}

The argument uses a diagonal energy only for the reversible binding arms;
it does not assume one for the complete catalytic cycle.
Choose the fast binding fluxes $p_{\!f}=s=M$ and keep $\alpha=1$.
The reversible-binding limit first reveals the scalar
feedback below.  A finite-rate identity then proves that $M=1$ already
works; no large-binding threshold is needed.  The complete fast equilibrium
graph and all of its jets remain unchanged.

For each arm write its substrate, enzyme, and complex concentrations as
$(S,E,C)$ and diffusivities as $(a,e,c)$.  Define
\begin{align*}
 A_j&=SE+SC+EC,\\
 B_j&=SE(a+e)+SC(a+c)+EC(e+c),\\
 C_j&=SEae+SCac+ECec,\\
 G_j(z)&=\frac{E(z+e)}{A_jz^2+B_jz+C_j},\qquad G=G_K+G_F.
\end{align*}
Use $(S,E,C)=(12,1/25,8)$ for the kinase arm and $(4,27,1/2)$ for
the phosphatase arm, with the corresponding entries of $D_a$.
All arm denominators are strictly Hurwitz.  On the reversible-binding
manifold the arm capacity and mobility are the positive-definite matrices
\[
 U_j=\begin{pmatrix}S+C&C\\C&E+C\end{pmatrix},\qquad
 V_j=\begin{pmatrix}aS+cC&cC\\cC&eE+cC\end{pmatrix}.
\]
Eliminating their two variables gives exactly $G_j=[1,1](zU_j+V_j)^{-1}e_1$.
The remaining catalytic exchange is rank one.  At diffusion scale $\mu>0$,
its eigenvalue equation, with $z=\lambda/\mu$, is the polynomial return
obtained from $1+\mu^{-1}G(z)=0$.  Denominators are nonzero on the closed
right half-plane, so this return loses no potentially unstable root.

\begin{lemma}[A positive square forbids the destabilizing phase]
\label{lem:rational-phase-square}
For the diffusivities \eqref{eq:rational-designed-diffusion},
$G(iw)$ is never a nonpositive real number, for any real $w$.
Consequently the reversible-binding limit is stable at every positive
diffusion scale.
\end{lemma}

\begin{proof}
Put $t=w^2$ and
\begin{align*}
 Q_j(t)&=(C_j-A_jt)^2+B_j^2t>0,\\
 R_j(t)&=E\{eC_j+(B_j-eA_j)t\},\\
 I_j(t)&=E\{C_j-eB_j-A_jt\}.
\end{align*}
Then $\Rea G=R/(Q_KQ_F)$ and
$\operatorname{Im}G/w=I/(Q_KQ_F)$, where
$R=R_KQ_F+R_FQ_K$ and $I=I_KQ_F+I_FQ_K$; the latter expression extends
continuously to $w=0$.  If $L_0$ is the leading coefficient of $R-I$,
substitution of the rational arm data gives $L_0>0$ and the coefficientwise
lower bound
\[\begin{aligned}
 \frac{R-I}{L_0}
 &\ge t^3-\frac{11}{20}t^2-\frac25t+\frac{11}{25}\\
 &=\left(t-\frac7{10}\right)^2\left(t+\frac{17}{20}\right)
   +\frac3{10}t+\frac{47}{2000}>0\qquad(t\ge0).
\end{aligned}\]
Only three rational coefficient comparisons occur here; $R,I$ are given
above as products of linear and quadratic polynomials.  If $w\ne0$ and
$\operatorname{Im}G(iw)=0$, this inequality forces $\Rea G(iw)>0$.
Also $G(0)>0$.  Thus $1+\kappa G$ has no imaginary zero for any
$\kappa\ge0$.  At $\kappa=0$ both arm quadratics are stable; their
product plus the rank-one feedback numerator is a monic quartic of fixed
degree after division by $A_KA_F$.  Root continuity proves stability for
every finite $\kappa$, in particular $\kappa=1/\mu$.
\end{proof}

\begin{proposition}[One finite binding rate controls every Fourier scale]
\label{prop:rational-finite-binding-tail}
For every $M\ge0$ and $\alpha>0$, the original six-species fast matrix
with $p_{\!f}=s=M$ satisfies
$J_f(M)-\mu D_f$ Hurwitz for every $\mu>0$.  Its three conserved zeros
at $\mu=0$ are semisimple and its effective diffusion is positive stable.
In particular, the strictly positive choice $p_{\!f}=s=\alpha=1$ works.
\end{proposition}

\begin{proof}
Put $L=M+\alpha$.  In six-species order $(S_0,K,C_0,S_1,F,Q_1)$,
let $n_K=(-1,-1,1,0,0,0)^T$, $n_F=(0,0,0,-1,-1,1)^T$,
$H=\diag(1/c_*)$, $v=(1,0,0,-1,0,0)^T$, and
$w^T=(0,0,1/8,0,0,-2)$.  The exact, finite-rate decomposition is
\[
 J_f=L A-\alpha vw^T,\qquad
 A=-(n_Kn_K^T+n_Fn_F^T)H.
\]
Thus $H(LA-\mu D_f)$ is strictly negative definite for $\mu>0$.
Set $\xi=\mu/L$, $\lambda=\mu z$, and $V_j=S_jE_jC_j$.
Eliminating each three-species open binding arm gives
\[
 d_j(z)=A_jz^2+B_jz+C_j+\xi V_j(z+a_j)(z+e_j)(z+c_j),
 \quad G_\xi(z)=\sum_{j=K,F}\frac{E_j(z+e_j)}{d_j(z)}.
\]
The arm determinant is $L\mu^2d_j(z)/V_j$, and its complex-to-substrate
resolvent readout is $E_j(z+e_j)/(\mu d_j(z))$.
The rank-one determinant identity therefore gives the exact return
$1+(\alpha/\mu)G_\xi(z)=0$.  All open-arm denominators are nonzero in
the closed right half-plane, by the strict quadratic form just shown.

For $t=\omega^2$, write
\begin{align*}
 X_j&=C_j-A_jt+\xi V_j\{a_je_jc_j-(a_j+e_j+c_j)t\},\\
 Y_j&=B_j+\xi V_j(a_je_j+a_jc_j+e_jc_j-t),\\
 Q_j&=X_j^2+tY_j^2,\quad
 R_j=E_j(e_jX_j+tY_j),\quad I_j=E_j(X_j-e_jY_j),\\
 Q&=Q_KQ_F,\quad R=R_KQ_F+R_FQ_K,\quad I=I_KQ_F+I_FQ_K,\\
 P&=R-(1+t/100)I.
\end{align*}
Then $\Rea G_\xi=R/Q$ and $\operatorname{Im}G_\xi/\omega=I/Q$.
Every coefficient of $Q=\sum_{k=0}^4\xi^k\mathcal Q_k(t)$ is positive.
Here is a direct check of the only potentially ambiguous coefficient in
an individual square.  Put $x=SE$, $y=SC$, $z=EC$ for that arm.
The coefficients of $t$, $t^2$, and $t^3$ in $Q_j$ are respectively
\begin{align*}
 &B_j^2-2A_jC_j+2\xi V_j
   \{xc(a^2+e^2)+ye(a^2+c^2)+za(e^2+c^2)\}\\
 &\hspace{23mm}+\xi^2V_j^2\{(ae)^2+(ac)^2+(ec)^2\},\\
 &A_j^2+2\xi V_j(xc+ye+za)+\xi^2V_j^2(a^2+e^2+c^2),\qquad
 \xi^2V_j^2.
\end{align*}
Also
\[
 \begin{aligned}
 B_j^2-2A_jC_j={}&x^2(a^2+e^2)+y^2(a^2+c^2)+z^2(e^2+c^2)\\
 &+2xy(a^2+ec)+2xz(e^2+ac)+2yz(c^2+ae)>0.
 \end{aligned}
\]
The constant coefficient is $(C_j+\xi V_jaec)^2$.

Write $P=\sum_{k=0}^3\xi^kP_k(t)$ and $h=[t^3]P_0>0$.
Substitution of the displayed rational arm data gives
\[
 \frac{P_0}{h}\ge t^3-\frac{14}{25}t^2-\frac25t+\frac{11}{25}
 =\left(t-\frac7{10}\right)^2\left(t+\frac{21}{25}\right)
   +\frac{143}{500}t+\frac{71}{2500}>0.
\]
More explicitly, $[t^4]P_0>0$, $[t^2]P_0/h>-14/25$,
$[t]P_0/h>-2/5$, and $[1]P_0/h>11/25$.
Among terms with positive $\xi$ degree, exactly three coefficients of
$P$ are negative.  If their magnitudes are
$a_*=-[\xi^2t^2]P$, $b_*=-[\xi^3t^2]P$, $c_*=-[\xi^3t^3]P$, then
\[
 0<\frac{a_*}{[t^2]\mathcal Q_1}<\frac1{100},\qquad
 0<\frac{b_*}{[t^2]\mathcal Q_2}<\frac1{1000},\qquad
 0<\frac{c_*}{[t^3]\mathcal Q_2}<\frac1{1000}.
\]
These are three rational comparisons between the explicitly defined
low-degree products, not a sixth-degree Hurwitz census.  They give
\[
 \xi Q+P\ge P_0+\xi\mathcal Q_0
 +\frac{99}{100}\xi^2\mathcal Q_1
 +\frac{999}{1000}\xi^3\mathcal Q_2
 +\xi^4\mathcal Q_3+\xi^5\mathcal Q_4>0.
\]
Keep $L,\mu,\xi$ fixed and turn on the catalytic term through
$LA-\gamma\alpha vw^T-\mu D_f$, $0\le\gamma\le1$.
At a nonzero imaginary root one would have $I=0$ and
$R=-(\mu/(\gamma\alpha))Q$; but
$\mu/(\gamma\alpha)=(L/(\gamma\alpha))\xi\ge\xi$, contradicting
the last inequality.  At zero frequency use $G_\xi(0)>0$ separately.
The starting matrix is strictly stable, and finite-degree root continuity
proves stability through the homotopy.  This excludes the required
negative feedback level; it does not assert that $G_\xi$ can never be
negative real.

At $\mu=0$ the characteristic polynomial is $z^3(z^3+f_1z^2+f_2z+f_3)$,
where
\[
 f_1=\frac{5939L}{216},\quad
 f_2=\frac{149435L^2}{2592}+\frac{49\alpha L}{96},\quad
 f_3=\frac{130927\alpha L^2}{10368}.
\]
For $g_K=605/24$, $g_F=247/108$, $a_K=1/96$, $a_F=1/2$,
\[
 f_1f_2-f_3=L^3g_Kg_F(g_K+g_F)
                  +\alpha L^2(a_Kg_K+a_Fg_F)>0.
\]
The cubic is Hurwitz.  Three independent conservation rows imply that
the three zero eigenvalues are semisimple.

Finally, the fast graph and its effective diffusion are rate independent.
Let $N$ be the cubic numerator of the limiting transfer $G$.
As the feedback gain $\kappa\to\infty$, three roots of the stable
quartic tend to the roots of $N$; hence these roots have nonpositive real
part.  The phase inequality excludes imaginary zeros of $N$, and
$N(0)>0$, so $N$ is strictly Hurwitz.  It is exactly the characteristic
polynomial of the final three-dimensional negative effective diffusion,
up to a positive leading constant.  To see the identity without a
determinant expansion, use the \emph{four-dimensional projected} exchange
$-v_4w_4^T$, where
\[\begin{aligned}
 U_4&=\diag(U_K,U_F),\quad v_4=U_4^{-1}(1,0,-1,0)^T,\\
 w_4^T&=(1,1,-1,-1),\qquad w_4^Tv_4=E_K/A_K+E_F/A_F>0.
\end{aligned}\]
Choose a basis consisting of $\ker w_4^T$ and $v_4$.  These are not the
six-dimensional vectors used above, for which $w^Tv=0$.
The coefficient of the gain in the projected characteristic polynomial
is $w_4^Tv_4$ times the diffusion
characteristic polynomial on the projected three-dimensional kernel.
That kernel is exactly the common-complex fast graph.
Thus the same strictly positive-stable effective diffusion applies at
$M=1$, without a compactness argument in the binding rate.
\end{proof}

\subsection{The positive-current mean is a selected limit}
\label{sec:analytical-selected-mean}

At zero weak catalytic current the reservoir creates an additional
homogeneous conservation law.  The small-positive-current limit of the
three-mass inverse is not the inverse on that four-mass endpoint leaf.
At $\delta=b=0$ the critical eigenvector has zero $S_2$ component.
The reservoir equation, divided by its positive current before taking
$b\downarrow0$, imposes
\[
 h_{S_2}=\frac23h_{C_1}-\frac{h_F}{27}
\]
on the complete physical quadratic mean.  Indeed terminal elimination
gives $x_{Q_2}=x_{S_2}x_F$ at $b=0$, and the reservoir balance is
$x_{C_1}=x_{S_2}x_F$; its quadratic product forcing vanishes because the
critical reservoir component is zero.  The selected active constraints are
\begin{equation}\label{eq:round-selected-mean}
 h_K+h_{C_0}+h_{C_1}=0,\quad h_F+h_{Q_1}=0,\quad
 h_{S_0}+h_{C_0}+h_{S_1}+\frac53h_{C_1}+h_{Q_1}-\frac{h_F}{27}=0.
\end{equation}
They include fast-graph curvature.  The selection and analytic extension
are an instance of Lemma~\ref{lem:rank-one-leakage}; the nonzero leakage
derivative needed there is computed in the return proof below.

For clarity, the curvature-aware scalar used in the cubic calculation can
be defined in physical space.  Write $J_0,J_1$ for the fast and slow
active reaction Jacobians, $B_0,B_1$ for their symmetric second derivatives,
$P=U^{-1}L$, and let $G$ invert $J_0$ on its range and vanish
on its kernel, so $J_0G=GJ_0=I-RP$.  Put
\[
 \mathcal E_1(u,h)=P\{B_1(u,h)-(J_1-D_a)G B_0(u,h)\}.
\]
For the mass-coordinate graph $\Psi$, differentiating
$P(\Psi-c_*)=u$ and $f_0(\Psi)=0$ gives
\[
 H(u,v)=-GB_0(Ru,Rv),\qquad
 T(u,v,w)=-G\!\sum_{\rm cyc}B_0(Ru,H(v,w)).
\]
In output mode $j$, replace $D_a$ above by $j^2\rho D_a$ to define
$\mathcal E_j$.  The reduced quadratic tensor is
$\mathcal E_j(Ru,Rv)$ and the direct mode-one cubic is
$\sum_{\rm cyc}\mathcal E_1(Ru,H(v,w))$.
In particular the latter, on $(q,q,\bar q)$, is
$2\mathcal E_1(q_p,H_{11})+\mathcal E_1(\bar q_p,H_{20})$,
where $q_p=Rq$, $H_{11}=H(q,\bar q)$ and $H_{20}=H(q,q)$.
Adding $H_{11},H_{20}$ to the reduced quadratic resolvent solutions gives
the complete physical responses below.  Substitution into the cubic
formula absorbs precisely these direct terms, giving
\[
 \Rea c_s=M+T_2,\qquad \Rea c_c=M+H+T_0,
\]
where the four pathways are derived and bounded below.  The identity for
their scalar feedback is verified explicitly after the response solves;
it is not an assumption that the fast graph is linear.

\subsection{How four quadratic responses determine the cubic sign}
\label{sec:rational-cubic-inequality}

The remaining signs can be proved by elementary rational inequalities,
without reducing an algebraic number or expanding a high-degree cubic-sign
polynomial.  The decimal endpoints below denote exact terminating rationals.
The coordinates of the critical vector, before the physical tangent, are
\[
 (T_q,K_q,F_q)=((-1-2i)/135,\,(-11+12i)/27,\,1/27).
\]
There are four quadratic responses: the selected homogeneous mean $m$,
the stationary second spatial harmonic $h$, and the twice-frequency
responses $r_0,r_2$ in spatial modes zero and two.  Their real cubic
contributions will be denoted $M,H,T_0,T_2$, respectively; $T_2$ includes
the factor $1/2$ from the repeated complex amplitude.

\paragraph{Conservation eliminates all but two variables.}
For the static responses put
$(b_1,b_2,b_3)=(892,4,32)/1215$; for the twice-frequency responses put
\[
 (b_1,b_2,b_3)=\left(-\frac{60+532i}{729},\,
 \frac{12+4i}{3645},\,\frac{64-32i}{1215}\right).
\]
Write the physical response in normalized species coordinates as
\[
 (T-K+b_1,\ K,\ T,\ T-F+b_2,\ A_1,\ F,\ T).
\]
The phosphatase conservation filter is $F=-r_FT$.  The kinase-total
equation eliminates $A_1$.  For the selected mean the remaining system is
\begin{equation}\label{eq:rational-mean-filter}
 \begin{pmatrix}304/27&-181/15\\343/54&77/75\end{pmatrix}
 \binom{T}{K}=\binom{-12b_1-4b_2}{-b_3},\qquad r_F=1/54.
\end{equation}
This uses the three-mass selected mean, including
$h_{S_2}=(2/3)h_{C_1}-h_F/27$, not the four-mass endpoint mean.

For the other responses let $(\nu,n^2)=(0,4),(2i,0),(2i,4)$,
respectively, and write $L_j=\nu+n^2d_j$.  All denominators below are
nonzero for these three cases.  With $r_F=L_{Q_1}/(54L_F)$, the two rows
of the response matrix $S$ and the forcing $b$ are
\begin{align*}
 S_{11}&=12L_{S_0}+4L_{S_1}+L_{Q_1}/2+4L_{S_1}r_F,&
 S_{12}&=-12L_{S_0}-L_K/25,\\
 S_{21}&=1+r_F+\frac{16L_{C_0}}{3L_{C_1}}+\frac{8L_{C_0}}v,&
 S_{22}&=1+\frac{2L_K}{75L_{C_1}}+\frac{L_K}{25v},\\
 b&=(-12L_{S_0}b_1-4L_{S_1}b_2,\,-b_3)^T.&
\end{align*}
These equations follow from the fast quadratic constraints and
$P(\nu I-J_1+n^2D_a)h=PB_1(q_p,q_p')$, with $P=U^{-1}L$ and
$q_p'=\bar q_p$ for the static response or $q_p'=q_p$ for the
twice-frequency responses. Here $h$ is the physical response before
normalization by the species concentrations.

\paragraph{Small rational residuals prove the response bounds.}
For the four systems use the following rational centers and upper bounds
$\widehat U_{ij}\ge |S_{ij}|$, lower bounds $d\le|\det S|$, and residual bounds
$10^{-9}(e_1,e_2)\ge |b-S(T_*,K_*)^T|$ componentwise.
\begin{center}\small
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}ccc@{}}
\toprule
Response & $T_*$ & $K_*$\\
\midrule
$m$ & $-.106299$ & $.632005$\\
$h$ & $-.002885$ & $.022281$\\
$r_0$ & $.005678+.003707i$ & $-.073122-.721875i$\\
$r_2$ & $-.010825+.001477i$ & $.176652+.290549i$\\
\bottomrule
\end{tabular}
\par\medskip
\begin{tabular}{@{}clcr@{}}
\toprule
Response & $\widehat U$ & $d$ & $(e_1,e_2)$\\
\midrule
$m$ & $\left(\begin{smallmatrix}12&13\\7&2\end{smallmatrix}\right)$ & 88 & $(3601,416)$\\
$h$ & $\left(\begin{smallmatrix}3786&14\\45&5\end{smallmatrix}\right)$ & 18117 & $(1692306,19352)$\\
$r_0$ & $\left(\begin{smallmatrix}34&25\\147&2\end{smallmatrix}\right)$ & 3395 & $(27795,71764)$\\
$r_2$ & $\left(\begin{smallmatrix}3726&38\\182&6\end{smallmatrix}\right)$ & 8929 & $(336789,22818)$\\
\bottomrule
\end{tabular}
\end{center}
The bounds require only substitution in the displayed two-by-two systems:
use $|x+iy|\le|x|+|y|$ above, and
$|\det S|\ge\max(|\Rea\det S|,|\operatorname{Im}\det S|)$ below.
Cramer's rule gives, for every row of the table,
\[
 |T-T_*|\le\frac{\widehat U_{22}e_1+\widehat U_{12}e_2}{10^9d}<10^{-6},\qquad
 |K-K_*|\le\frac{\widehat U_{21}e_1+\widehat U_{11}e_2}{10^9d}<2\cdot10^{-5}.
\]
The static solutions are real.  The other two may be enclosed by the
corresponding complex rectangles.  The four filters are
$r_F=1/54,269/53,1/54,(14311-14473i)/5725$.

\paragraph{Three scalar association weights retain every curvature term.}
Let $P=U^{-1}L$, let $p^T$ be the left eigenvector of $M(1)$ for $i$,
normalized by $p^T(q_0/27)=1$, and write $\ell=p^TP$.
For the physical binding stoichiometric vector
$n_1=(0,-1,0,-1,1,0,0)^T$, define
\[
 \mathcal A=v\ell n_1,\quad
 \mathcal K=12(d_{S_0}+i)\ell_{S_0},\quad
 \mathcal F=4(d_{S_1}+i)\ell_{S_1}-\mathcal A.
\]
These weights can be checked without an eigenvector solve: if
$\chi(z)=(z^2+1)(z^2+az+b)$ as above, then
$p^T=27e_3^T\operatorname{adj}(iI-M)/\chi'(i)$.
For completeness, put
\[
 Z=-\frac{24474350233}{9351330048}
       +i\frac{8883356359997}{13914779111424}.
\]
The products $Z\mathcal A,Z\mathcal K,Z\mathcal F$ are, respectively,
\begin{align*}
 -\frac{332124074489275}{1150288406544384}
       +i\frac{484594233025975}{575144203272192},\qquad
 &\frac{7665883725515}{8986628176128}
       -i\frac{873388887341905}{575144203272192},\\
 -\frac{171202812780425}{12368692543488}
       -i\frac{11853649587725}{773043283968}.&
\end{align*}
Ordinary complex division gives the small enclosing rectangles
\[
\begin{array}{c|cc}
 &\Rea&\operatorname{Im}\\\hline
\mathcal A &[.1782,.1783]&[-.2785,-.2784]\\
\mathcal K &[-.4413,-.4412]&[.4725,.4726]\\
\mathcal F &[3.6428,3.6429]&[6.7474,6.7475].
\end{array}
\]

For the outer critical vector use $(T_u,K_u,F_u)=(T_q,K_q,F_q)$ in the
static cases and its conjugate in the twice-frequency cases.  The scalar
channel is
\[\begin{aligned}
 \mathcal A\kappa_1+\mathcal K\kappa_K+\mathcal F\kappa_F,\qquad
 \kappa_1&=K_u(1+r_F)T+(T_u-F_u)K+K_ub_2,\\
 \kappa_K&=K_uT+(T_u-2K_u)K+K_ub_1,\\
 \kappa_F&=\{F_u-r_F(T_u-2F_u)\}T+F_ub_2.
\end{aligned}\]
Halve only the $r_2$ channel.  To verify the curvature return directly,
the vector $g=-12\kappa_K e_{S_0}-4\kappa_F e_{S_1}$ satisfies
$J_0g=-B_0(u,h)$.  Since $p^TM(1)=ip^T$,
\[
 p^T\mathcal E_1(u,h)=\ell B_1(u,h)+\ell(J_1-D-iI)g
 =\mathcal A\kappa_1+\mathcal K\kappa_K+\mathcal F\kappa_F.
\]
Thus no third derivative or quasilinear contribution was discarded.

\begin{theorem}[An explicit rational cubic margin]
\label{thm:rational-cubic-margin}
With physical free-$F$ component one and the selected mean above,
\[
 \Rea(c_s+c_c)<-3/50,\qquad
 \Rea(c_s-c_c)<-13/200.
\]
The inequalities are independent of the positive fast binding fluxes.
\end{theorem}

\begin{proof}
Substitute the response rectangles and weight rectangles into the three
products.  For real intervals multiply using the minimum and maximum of
the four endpoint products; for complex rectangles use
$(x+iy)(u+iv)=(xu-yv)+i(xv+yu)$.  These elementary operations give
\[
\begin{array}{c|c|c}
 &\text{rational enclosure}&\text{sufficient inequality}\\\hline
 M&[-.001579,-.001483]&-1/500<M<0\\
 H&[-.024421,-.024321]&-1/40<H<0\\
 T_0&[.026705,.026839]&0<T_0<3/100\\
 T_2&[-.096797,-.096699]&T_2<-9/100.
\end{array}
\]
Now $\Rea c_s=M+T_2$ and $\Rea c_c=M+H+T_0$.  Consequently
\[
 \Rea(c_s+c_c)=2M+H+T_0+T_2<-3/50,
 \qquad
 \Rea(c_s-c_c)=T_2-H-T_0<-13/200.
\]
The twice-frequency second harmonic is the dominant stabilizing return;
the static contributions help, and the positive competing temporal
response is too small to overturn it.  Independence from the fast rates
follows from the common equilibrium graph and its jets, not from a
universal dissipation law.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/analytical_cubic_balance.png}
\caption{The selected cubic balance.  Exact rational enclosures from
Theorem~\ref{thm:rational-cubic-margin} use the physical normalization
$(q_p)_F=1$, bilinear $p^Tq=1$ in the reduced coordinates, and the
spatial basis $e^{\pm ix}$.
The selected three-mass mean, reservoir capacity one, fast-graph curvature,
and half-factor in $T_2$ are retained.  Dots mark enclosure centers,
not exact coefficient values.  Interval addition and subtraction give
$\Rea(c_s+c_c)<-3/50$ and $\Rea(c_s-c_c)<-13/200$, respectively:
radial saturation and decay of a travelling-component imbalance.
These are boundary-limit bounds; the following return argument is needed
for strictly positive parameters and local PDE branches.}
\label{fig:analytical-cubic-balance}
\end{figure}

\subsection{Restoring positive concentrations and reaction rates}

Two limits remain. As the equilibrium concentration $\delta$ of
$Q_2$ tends to zero, one column of the slow Jacobian grows like
$\delta^{-1}$. Diffusion competes with it when $\rho$ is of the
same order. We first exclude an instability on this scale, then
restore the reaction scale $\eps$ at fixed $\delta$.

\begin{lemma}[The terminal-capacity outer scale is triangular]
\label{lem:terminal-capacity-tail}
Use the fast mass coordinates $(T,E,G,C_1,S_2,Q_2)$ above, and fix
positive spectator diffusivities.  Suppose the active three-by-three
effective diffusion $D_e$ is positive stable (its eigenvalues have positive
real part).  Scale the reference concentration $Q_2^*=\delta$, with slow
terminal dissociation flux $r>0$ and catalytic flux $b\ge0$.
The six-dimensional slow dispersion has the form
\[
 M_{\delta,b}(\rho)=\delta^{-1}K_b+E_b-\rho\mathcal D,
 \qquad \mathcal D=\diag(D_e,d_{C_1},d_{S_2},d_{Q_2}),
\]
where $E_b$ is bounded on compact $b$-intervals, and $K_b$ has only one
nonzero column, its $Q_2$ column:
\[
 (b,0,r+b,0,r,-r-b)^T.
\]
In particular $K_b-\mu\mathcal D$ is Hurwitz for every $\mu>0$.
The high-$\rho$ modes are uniformly stable as $\delta\downarrow0$, provided
the remaining five-dimensional compact-mode limit is stable above a fixed
threshold.  Here ``uniformly'' concerns the range of mode indices, not a
positive unscaled spectral gap at zero wave number.
\end{lemma}

\begin{proof}
The fast graph does not involve spectator concentrations.  Therefore its
diffusion derivative in these mass coordinates has exactly the displayed
block diagonal form.  Dissociation of $Q_2$ produces $S_2+F$ at flux
$r x_{Q_2}$, and catalysis produces $S_1+F$ at flux $b x_{Q_2}$.
Since $x_{Q_2}=Q_2/\delta$, these are precisely the entries of $K_b$;
all association derivatives remain bounded.  The matrix
$K_b-\mu\mathcal D$ is block upper triangular, with diagonal blocks
\[
 -\mu D_e,\quad-\mu d_{C_1},\quad-\mu d_{S_2},
 \quad-r-b-\mu d_{Q_2}.
\]
They are Hurwitz.  The five-dimensional zero eigenspace of $K_b$ is
semisimple, and its effective diffusion is
$\diag(D_e,d_{C_1},d_{S_2})$.  Splitting small, compact, and large $\mu$
therefore gives
\[
 \sup_{\mu>0,\ \Rea z\ge0}
 \mu\norm{(zI-K_b+\mu\mathcal D)^{-1}}<\infty.
\]
For completeness, at small $\mu$ separate the semisimple slow block
$-\mu\diag(D_e,d_{C_1},d_{S_2})+O(\mu^2)$ from the stable scalar
block; on a compact positive $\mu$ interval use continuity and stability;
at large $\mu$ divide the pencil by $\mu$ and use positive stability of
$\mathcal D$.  The same estimates are uniform for $b$ in any compact
nonnegative interval.  Apply a Neumann series to the perturbation
$\delta E_b$, with $\mu=\delta\rho$, to exclude every
$\rho>C\sup_b\norm{E_b}$.  Compact-mode convergence supplies the bounded
remainder of the asserted tail.  No convergence theorem for finite-amplitude
PDE solutions is used here.
\end{proof}

\paragraph{Resolving the mean and controlling the outer modes.}
The homogeneous inverse at $b=0$ and the high spatial modes at
$\eps=0$ require different arguments. We give both here, beginning
with a mean equation in which the leakage parameter $\xi$ will be $b$.

Let $X$ be a finite-dimensional real mass space and let
$L_\xi\colon X\to X$ and $b_\xi\in X$ depend analytically on $\xi$.  At
$\xi=0$, suppose that an additional conservation law $\ell\in X^*$ appears.

\begin{lemma}[Rank-one leakage desingularization]
\label{lem:rank-one-leakage}
Assume
\[
 \ker L_0=\operatorname{span}\{v\},\qquad
 \operatorname{ran}L_0=X_0:=\ker\ell,\qquad \ell(v)=1,
\]
so that the zero eigenvalue is simple and semisimple on $X$.  Suppose moreover
that the broken conservation row and the mean forcing factor as
\[
 \ell L_\xi=\xi m_\xi,\qquad
 \ell(b_\xi)=\xi d_\xi,
 \qquad m_0(v)\ne0,
\]
with $m_\xi\in X^*$ and $d_\xi\in\R$ analytic.  Then, for all sufficiently
small nonzero $\xi$, the solution $h_\xi$ of
$L_\xi h_\xi=b_\xi$ exists uniquely and has an analytic extension to
$\xi=0$.  Its one-sided leakage-selected value $h_+$ is the unique solution
of
\begin{equation}
 \label{eq:leakage-selected-mean}
 L_0h_+=b_0,\qquad m_0(h_+)=d_0.
\end{equation}
If $h_0$ is instead the genuine endpoint-leaf solution
\[
 L_0h_0=b_0,\qquad \ell(h_0)=0,
\]
then
\begin{equation}
 \label{eq:mean-jump}
 h_+-h_0=
 \frac{d_0-m_0(h_0)}{m_0(v)}\,v.
\end{equation}
The eigenvalue released from zero satisfies
$\lambda_{\rm leak}(\xi)=\xi m_0(v)+O(\xi^2)$.
\end{lemma}

\begin{proof}
Put $P=I-v\ell$, the projection onto $X_0$, and define
\[
 \mathcal T_\xi h=(PL_\xi h,m_\xi(h))
       \colon X\longrightarrow X_0\oplus\R.
\]
The first component of $\mathcal T_0$ has kernel
$\operatorname{span}\{v\}$, while $m_0(v)\ne0$ removes that kernel.  Equal
dimensions therefore make $\mathcal T_0$ invertible.  Analytic inversion gives
\[
 h_\xi=\mathcal T_\xi^{-1}(Pb_\xi,d_\xi)
\]
near zero.  For $\xi\ne0$, its two augmented equations imply
$P(L_\xi h_\xi-b_\xi)=0$ and
$\ell(L_\xi h_\xi-b_\xi)=0$, hence they are equivalent to the original
equation.  At zero they give \eqref{eq:leakage-selected-mean}.  Since any two
solutions of $L_0h=b_0$ differ by a multiple of $v$, applying $m_0$ proves
\eqref{eq:mean-jump}.  Finally, the standard simple-eigenvalue derivative,
with left and right vectors $\ell$ and $v$, gives
$\lambda'_{\rm leak}(0)=\ell L'_0v=m_0(v)$.
\end{proof}

The sign $m_0(v)<0$ is the usual stable-leakage condition.  Notice that the
lemma does not identify the leakage-selected continuation with the endpoint
mass leaf: their difference is the explicit neutral displacement
\eqref{eq:mean-jump}.

The next bound controls the spatial modes whose indices may diverge
when the slow reaction scale tends to zero.

\begin{lemma}[Uniform outer-scale resolvent]\label{lem:outer-resolvent}
Let a real matrix $J_0$ have a semisimple zero eigenvalue and a Hurwitz
complement.  Let $D$ be positive diagonal, let $R,P$ be dual kernel
coordinates with $J_0R=0$, $PJ_0=0$ and $PR=I$. Assume that
$-PDR$ is Hurwitz and $J_0-\mu D$ is Hurwitz for every $\mu>0$.  In any fixed operator norm there is a finite
$C$ such that
\[
 \sup_{\mu>0,\ \Rea z\ge0}
 \mu\left\|(zI-J_0+\mu D)^{-1}\right\|\le C.
\]
Consequently, if $\|E(\theta)\|\le M$ on a compact parameter set, then
$J_0+\eps E(\theta)-\mu D$ is Hurwitz whenever
$\mu>CM\eps>0$.
\end{lemma}

\begin{proof}
For small $\mu$, analytic spectral projection separates the slow and fast
clusters by a similarity whose norm and inverse norm stay bounded.  The
blocks are $\mu[-PDR+O(\mu)]$ and $F+O(\mu)$, with $F$ Hurwitz.
After rescaling $z=\mu\zeta$ in the first block, their closed-right-half-plane
resolvents have the required bounds.  Here a compact family of Hurwitz
matrices has a bounded resolvent on that half-plane: compactness handles
bounded $z$, and the Neumann expansion handles large $|z|$.
The same argument handles any compact interval of positive $\mu$.
For large $\mu$, divide the whole matrix by $\mu$ and use convergence to
$-D$.  These three regions give one finite $C$.
The resolvent identity now applies a Neumann series to
$\eps(zI-J_0+\mu D)^{-1}E(\theta)$, whose norm is below one;
there is no eigenvalue in the closed right half-plane.
\end{proof}

\paragraph{Returning the four nonlinear responses.}
In both remaining limits a fast row becomes algebraic. We keep its
forcing in each solve. This gives a direct way to see the curvature
terms that would be lost by restricting the quadratic reaction to
the tangent of the fast graph.

\begin{lemma}[Cubic coefficients through a fast elimination]
\label{lem:finite-jet-return}
In slow time consider a system with constant time matrix
\[
 E_\eta\partial_\tau\binom{u}{w}
  =\binom{G_\eta(u,w)}{K_\eta(u,w)},\qquad
 E_\eta=\diag(I,\eta I).
\]
Assume a real system equivariant under spatial translations and
reflections on the circle, with the Neumann problem on its even subspace.
Work about a homogeneous equilibrium, with analytic dependence on
$\eta$ and the crossing parameter. Assume the Taylor coefficients
through degree three act analytically on the finitely many Fourier
modes used below, and $K_0$ is pointwise with invertible $w$ derivative.
Write $w=W(u)$ for its local zero graph. In the homogeneous component
impose fixed linear masses, with independent rows on the graph at
$\eta=0$ and conserved for $\eta>0$. Assume the mass equations can
replace the corresponding redundant rows analytically through zero.

Suppose the reduced equation $u_\tau=G_0(u,W(u))$ has a simple
transverse mode-one Hopf crossing with frequency $\omega_0>0$.
Assume its four response matrices at
\[
 (n,z)=(0,0),\quad (2,0),\quad (0,2i\omega_0),\quad (2,2i\omega_0)
\]
are invertible on the prescribed spaces. Fix the spatial basis
$e^{\pm ix}$ and a common physical linear normalization nonzero on
the limiting eigenvector. At the continued crossing the slow-time
coefficients satisfy
\[
 c_j(\eta)=c_j(0)+O(\eta),\qquad j=s,c,
\]
where $c_j(0)$ uses the reduced equation with the inherited masses.
\end{lemma}

\begin{proof}
Let $A_n$ be the derivative of the right side in spatial mode $n$.
At $\eta=0$ the lower diagonal block of $zE_\eta-A_n$ is
$-K_{0,w}$. Its Schur complement is
\[
 zI-G_{0,u}-G_{0,w}W',\qquad W'=-K_{0,w}^{-1}K_{0,u},
\]
with each derivative taken in the indicated mode. Simplicity and
transversality give analytic continuation of the root and of the
crossing parameter by the implicit function theorem. Normalize the
left and right nullvectors at the crossing by $p^TE_\eta q=1$ and
the specified physical coordinate of $q$. This pairing is nonzero
before normalization because the derivative of the pencil in $z$
is $E_\eta$ and the reduced root is simple.

At order two the same elimination, with the mass rows in the mean,
gives four invertible systems at zero. Their forcings are analytic
functions of $q,\bar q$ and the quadratic tensors, so the solutions
are analytic as well. At zero the lower row gives the full second
derivative of $W(u)$ along the expansion. For two leading directions
$a,d$ with mixed slow response $h$, this row gives
$W'h+W''(a,d)$. Thus substitution in the top row differentiates the
composed equation twice, including its mass constraints.

For each resonant cubic monomial let $(r_u,r_w)$ denote the forcing
formed from the first two orders and the direct cubic terms.
The coefficient of the amplitude derivative on the left is
$E_\eta q$, so solvability gives $p^T(r_u,r_w)^T$, with the forcing
understood as a block column. At zero this is the reduced left
vector applied to
\[
 r_u-G_{0,w}K_{0,w}^{-1}r_w .
\]
Indeed, solving the algebraic row at degree three adds
$-K_{0,w}^{-1}r_w$ to the linear graph response. This is precisely
the cubic substitution of $W$, including all products of first and
second orders. The projected forcing is analytic at zero, proving
the estimate. Only these finite coefficient equations enter the
argument.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:analytical-stripe-family}]
\emph{Restoring the catalytic current $b$.}
In the slow dispersion matrix the argument for mode $n$ is
$\rho n^2$. We first analyze the homogeneous restriction and mode one.
At $\delta=b=0$, eliminating the terminal complex leaves the four active
slow coordinates above and a reservoir mode.  For every positive modal
parameter $\rho$, the reservoir block is $-\rho d_{S_2}$; the active
quartic is Theorem~\ref{thm:rational-designed-hopf}.  At $\rho=0$ the
three physical mass laws leave one additional zero, released by $b>0$.

To see its sign directly, normalize the reservoir displacement to
$h_{S_2}=1$.  Along the zero-current equilibrium manifold the active
normalized tangent is $(T-K,K,T,T-F,T+K-F,F,T)$.
The differentiated kinase, phosphatase, and substrate masses give
\[
 \frac{19}{2}T+\frac{77}{50}K-\frac32F=0,\quad
 \frac12T+27F=0,\quad
 26T-\frac{21}{2}K-\frac{11}{2}F=-1.
\]
Their solution is $(T,K,F)=(-594,3675,11)/54092$.
The normalized $C_1$ displacement is $T+K-F=3070/54092$, so
the difference between the $C_1$ and terminal associations is
\[
 (T+K-F)-(1+F)=-\frac{51033}{54092}.
\]
The slow reservoir equation is
$\dot S_2=b(x_{C_1}-x_{S_2}x_F)$ at $\delta=0$.
Since $h_{S_2}=1$, this is the derivative of the released eigenvalue:
$\lambda_{\rm leak}'(0)=-51033/54092<0$.
For the mean equation on the fixed three-mass leaf take $\ell$ in
Lemma~\ref{lem:rank-one-leakage} to be the reservoir coordinate.
The entire reservoir field carries the factor $b$, so both its
linear row and its quadratic forcing are divisible by $b$.
The slope just computed is the required nonzero pivot. The lemma
therefore gives the selected mean
\eqref{eq:round-selected-mean} and its finite cubic continuation.
The critical pair persists by the implicit-function theorem, and the
strict cubic bounds in Theorem~\ref{thm:rational-cubic-margin} persist
for small positive $b$.

This first continuation must also control high modes.  The
five-dimensional $\delta=0$ dispersion is a bounded reaction matrix
minus $\rho\diag(D_e,d_{C_1},d_{S_2})$, where $D_e$ is positive stable
by Proposition~\ref{prop:rational-finite-binding-tail}.
On a compact interval of small $b\ge0$ the reaction norm is bounded.
The right-half-plane resolvent of the negative diffusion matrix is
$O(\rho^{-1})$, so a Neumann series gives one stable high-$\rho$ tail.
On the remaining compact range $2\le\rho\le R_*$, the strict gap
persists; since $4\rho_{\rm Hopf}>2$ remains strict near the limiting
$\rho_{\rm Hopf}=1$, this covers
every spatial mode $n\ge2$, not a finite sample.

\emph{Restoring the terminal concentration $\delta$.}
Fix such a $b>0$ and choose $\delta>0$ sufficiently small.
Lemma~\ref{lem:terminal-capacity-tail} closes the terminal outer scale;
compact modal ranges converge by the terminal Schur complement.
For the nonlinear calculation use slow time $\tau=\eps t$ and
$u=(T,E,G,C_1,S_2)$, $w=Q_2/\delta$ on the fast graph. The last row is
\[
 \delta w_\tau=(1+b)(x_{S_2}x_F-w)+\delta\rho d_{Q_2}w_{xx}.
\]
The remaining rows are analytic in these variables, since every
occurrence of $Q_2/\delta$ is now $w$ and the active graph is
independent of $Q_2$. The limiting pivot is $-(1+b)$ and
$W(u)=x_{S_2}x_F$. For the mean we replace the $E,G,T$ rows by
the constraints on the averages of
\[
 E+C_1,\qquad G+\delta w,\qquad T+C_1+S_2+\delta w.
\]
Their pivot in those three coordinates is the identity even at
$\delta=0$. At fixed $b>0$ the homogeneous restriction is Hurwitz
and mode two is strictly stable, so all four response matrices are
invertible. The free-$F$ normalization persists by continuity.
Lemma~\ref{lem:finite-jet-return} therefore changes each slow-time
cubic by $O_b(\delta)$.

\emph{Restoring the reaction scale $\eps$.}
Fix $b,\delta>0$ and take $\eps>0$ sufficiently small.
The full $J_0$ is the physical six-species $J_f$ together with three zero
spectators.  Its kernel is semisimple, its complement is Hurwitz, and
its mass-coordinate effective diffusion is
$\diag(D_e,d_{C_1},d_{S_2},d_{Q_2})$.
Proposition~\ref{prop:rational-finite-binding-tail} and the positive
spectator diffusivities give $J_0-\mu D$ Hurwitz for every $\mu>0$.
Lemma~\ref{lem:outer-resolvent}, applied at fixed $b,\delta$ to
$J_0+\eps J_1-\mu D$, excludes $\mu>C\eps\|J_1\|$.
Equivalently, it supplies an upper bound on all potentially unstable
slow modal parameters $\mu/\eps$, independent of $\eps$.
On the bounded remainder, block reduction gives the slow family plus
$O(\eps)$ and a stable fast block.  It preserves the simple crossing,
the homogeneous fixed-mass gap, and all higher modes.

For the second application of Lemma~\ref{lem:finite-jet-return},
let $P$ extract the six fast invariants of
Theorem~\ref{thm:scalar-fast-graph} and take a constant right inverse
$R$ with range $\ker J_0$. Write $u=Pc$, $w=(I-RP)c$ and
$f=f_0+\eps f_1$. With $\mathcal G(c)=f_1(c)+\rho D c_{xx}$,
the exact equations in slow time are
\[
 u_\tau=P\mathcal G(Ru+w),\qquad
 \eps w_\tau=f_0(Ru+w)+\eps(I-RP)\mathcal G(Ru+w).
\]
Here $Pf_0=0$ identically. On $\ker P$ the transverse derivative
of $f_0$ is invertible, and the zero graph at $\eps=0$ is
$w=\Psi(u)-Ru$, where $\Psi$ is the fast equilibrium in physical
coordinates. The physical masses are linear in $u$ alone. The
previous step gives the required invertibility on their common
leaf and in mode two. With the full eigenvector normalized to have
free-$F$ component one, the lemma and the return from
$\tau$ to $t$ give
\[
 c_j^{\rm full}=\eps c_j^{\rm slow}
       +O_{b,\delta}(\eps^2),\qquad j=s,c .
\]
The two strict real cubic combinations therefore retain their signs.
The fixed-parameter parabolic return in Section~\ref{sec:pde-return}
now gives actual positive local PDE branches, with precisely the stability
and symmetries stated.  The order of choices is essential:
$\|J_1\|$ need not stay bounded as $\delta\downarrow0$.
\end{proof}

\section{Global chemical convergence in the analytical stripe family}
\label{sec:global-chemical-convergence}

Section~\ref{sec:rational-stripe-design} controls small perturbations
of the equilibrium. For Theorem~\ref{overview:wave} we must also
control the well-mixed flow from every boundary point of the mass
leaf. Fix $b>0$ throughout the convergence proof. The physical masses
fix three independent combinations of the six fast invariants, leaving
three variables on the fast equilibrium graph. Letting $\delta$ tend to zero
eliminates one more variable and leaves a planar system. We prove
global attraction there and lift it twice, first to the graph and
then to the full mass leaf.

Use the species order $(S_0,K,C_0,S_1,C_1,S_2,F,Q_2,Q_1)$ and the analytical
family
\begin{equation}\label{eq:global-family-inputs}
 \begin{aligned}
 c^*&=(12,1/25,8,4,3/2,1,27,\delta,1/2),\\
 (p_f,q_f,r,s,\alpha,\beta)&=(1,\eps v,\eps,1,1,\eps b),
 \qquad v=85/744.
 \end{aligned}
\end{equation}
Rate constants are reconstructed from these steady fluxes and
concentrations by mass action.  The physical mass leaf has totals
\[
 E=477/50,\qquad G_\delta=55/2+\delta,\qquad
 S_\delta=27+\delta.
\]
It is a compact nonnegative polytope, and every point on it satisfies
\begin{equation}\label{eq:global-phosphatase-surplus}
 F\ge G_\delta-S_\delta=1/2.
\end{equation}

\begin{lemma}[A boundary-regular globally attracting fast graph]
\label{lem:global-fast-fibers}
Set $\eps=0$ in \eqref{eq:global-family-inputs}, with the spectator
concentrations fixed.  On every resulting physical fast leaf, including
zero active kinase or zero active substrate, the unique fast equilibrium
is globally asymptotically stable.  The equilibria form a smooth graph
on a neighborhood of the compact set of physical spectator values.
The three transverse eigenvalues are uniformly bounded away from the
closed right half-plane.
\end{lemma}

\begin{proof}
Write $T=S_0+S_1+C_0+Q_1$, $E'=K+C_0$, and $G'=F+Q_1$.
Set $U=12/25$, $V=108$, $a=8$, and $d=1/2$.
The usual scalar parameter $t$ satisfies
\[
 C_0=at,\quad Q_1=dt,\quad S_0\cdot K=Ut,\quad S_1\cdot F=Vt.
\]
Its formula involving division by $E'-at$ is unsuitable at $E'=0$.
Instead use $\xi=S_0$ and solve
\begin{equation}\label{eq:global-boundary-fast-chart}
 t=\frac{E'\xi}{U+a\xi},\qquad
 T=\xi+\frac{Vt}{G'-dt}+(a+d)t.
\end{equation}
The derivative of the second right-hand side with respect to $\xi$ is
\[
 1+\frac{E'U}{(U+a\xi)^2}
 \left(\frac{VG'}{(G'-dt)^2}+a+d\right)\ge1.
\]
At every physical solution $G'-dt=F\ge1/2$ by
\eqref{eq:global-phosphatase-surplus}.  Thus the implicit function theorem
extends the graph smoothly through $E'=0$ and $T=0$; compactness gives a
common neighborhood.  All physical concentrations are smooth functions
of this chart, without division by free kinase.

For the dynamics use $c=C_0$, $q=Q_1$, and $w=S_1+Q_1$.  Their equations are
\[
 \dot c=\frac2U(T-w-c)(E'-c)-\frac2a c,\quad
 \dot q=\frac2V(w-q)(G'-q)-\frac2d q,\quad
 \dot w=\frac ca-\frac qd.
\]
At a fast equilibrium their Jacobian is
\[
 \begin{pmatrix}-A&0&-B\\0&-C&D\\1/a&-1/d&0\end{pmatrix},
\]
where
\[
 A=\frac2U(K+S_0)+\frac2a,\quad B=\frac2U K,\quad
 C=\frac2V(F+S_1)+\frac2d,\quad D=\frac2V F.
\]
In particular $A\ge1/4$, $C\ge4$, $D\ge1/108$, and $B\ge0$.
The characteristic coefficients are
\[
 a_1=A+C,\quad a_2=AC+D/d+B/a,\quad a_3=AD/d+BC/a,
\]
and
\[
 a_1a_2-a_3=AC(A+C)+CD/d+AB/a>0.
\]
They prove transverse Hurwitz stability even at $B=0$; compactness makes
the spectral margin uniform.

When $E'>0$ and $T>0$, global attraction is the single-site futile-cycle
application of Angeli and Sontag~\cite[Corollary 3.3 and the following application,
pp.~137--138]{AngeliSontag2008}, whose two enzyme totals are positive here.
At $T=0$ the fast leaf is a singleton.  At $E'=0$, physical states have
$c=K=0$ and $\dot w=-q/d\le0$.  On the compact fast leaf, the largest
invariant subset of $q=0$ has $w=0$, since then $\dot q=2wG'/V$ and
$G'>0$.  LaSalle's argument proves convergence to $S_0=T$.
The transverse Hurwitz calculation supplies local stability at these
boundary equilibria as well.
\end{proof}

\begin{lemma}[The planar limit has one global sink]
\label{lem:global-planar-sink}
Fix any $b>0$, take the first fast limit $\eps=0$, and then the terminal
limit $\delta=0$.  In slow time $\tau=\eps t_{\rm physical}$, write
$X=C_1$ and $Y=S_2$.  The limiting ODE on
\[
 \mathcal P=\{X,Y\ge0:\ X\le E,\ X+Y\le27\}
\]
has the unique equilibrium $(X,Y)=(3/2,1)$, a hyperbolic sink attracting
every point of $\mathcal P$.
\end{lemma}

\begin{proof}
The boundary-regular graph above defines $t$ by
\[
 27-X-Y=\Phi(t;E-X,G),\qquad
 \Phi(t;e,g)=\frac{Ut}{e-at}+\frac{Vt}{g-dt}+(a+d)t,
 \quad G=55/2,
\]
with boundary values understood through
\eqref{eq:global-boundary-fast-chart}.  Put
\[
 k=25(E-X-8t),\qquad f=(G-t/2)/27.
\]
The exact reduced field is
\begin{equation}\label{eq:global-planar-field}
 X'=(v+b)\left(\frac{tk}{f}-\frac23X\right),\qquad
 Y'=b\left(\frac23X-Yf\right).
\end{equation}
The sides $X=0$ and $Y=0$ have nonnegative inward components, the side
$X=E$ has $X'<0$, and on $X+Y=27$ one has $t=0$ and
\[
 X'+Y'=-\frac23vX-bYG/27<0.
\]
At each boundary point at least one active face has a strictly inward
component: on $X=0$ away from $Y=27$ one has $X'>0$, and on $Y=0$
away from the origin one has $Y'>0$.  The already strict sloping-face
inequality treats $(0,27)$, and $X'>0$ treats the origin.
Consequently the polygon is forward invariant and every trajectory
enters its interior at positive time.  No complete trajectory staying
in the polygon can pass through a boundary point, because its backward
continuation would cross one of these strictly inward faces.

In the interior let $K_0=E-X-at$, $F_0=G-dt$, and $L=\Phi_t>0$.
Implicit differentiation gives
\[
 t_X=-\frac{1+Ut/K_0^2}{L}<0,\qquad t_Y=-\frac1L<0,
 \qquad
 (K_0)_X=-\frac{U/K_0+VG/F_0^2+d}{L}<0.
\]
Thus $(tk/f)_X<0$ and $f_Y>0$.  In particular
\begin{equation}\label{eq:global-planar-divergence}
 \partial_X X'+\partial_Y Y'
 <-\frac23(v+b)<0.
\end{equation}
The field extends smoothly to the polygon, so the non-strict version of
this bound holds there.  Bendixson's argument excludes periodic orbits
and closed separatrix polygons in the interior.

At a positive equilibrium set $r=k/f$.  The kinase and phosphatase masses
give
\[
 f(t)=\frac{55-t}{54},\qquad
 r(t)=\frac{477/50-8t}{f(t)/25+(3/2)t},\qquad
 0<t<477/400,
\]
and $X=(3/2)tr$, $Y=tr/f$.  The substrate equation is
\[
 M(t):=\frac{12t}{rf}+\frac{4t}{f}+\frac{tr}{f}
       +\frac{17}2t+\frac32tr=27.
\]
Clearing positive denominators gives a positive multiple of
\begin{equation}\label{eq:global-unique-polynomial}
 (t-1)(401600t^3+120614116t^2+582708558t+38958975).
\end{equation}
The residual cubic has positive coefficients, so $t=1$ is the only
physical root.  Direct differentiation at the resulting equilibrium gives
\[
 \det DF=\frac{119077}{130927}\,b(v+b)>0,\qquad
 \operatorname{tr}DF<0.
\]
Hence it is a hyperbolic sink.  For each fixed $\tau_0>0$, immediate
interior entry and compactness give
$\phi_{\tau_0}(\mathcal P)\Subset\operatorname{int}\mathcal P$.
By the semigroup property every omega-limit set is contained in this
compact interior set.  Poincare--Bendixson, the absence of periodic orbits, and
the unique sink therefore force every omega-limit set to be that sink.
\end{proof}

The next lemma justifies both lifts. It suffices to track the
reduced dynamics until all orbits enter a common local basin.

\begin{lemma}[Global attraction from finite-time tracking]
\label{lem:compact-global-singular-return}
Consider $C^2$ systems
\[
 \dot x=f(x,y,\eta),\qquad \eta\dot y=g(x,y,\eta),\qquad\eta>0,
\]
on nonempty compact forward-invariant sets $D_\eta$ converging in
Hausdorff distance to $D_0$.  Assume that the vector fields extend smoothly
to a common neighborhood of these sets, with bounded derivatives there.
Let $K$ be the projection of $D_0$ onto the $x$ coordinates.  Suppose:
\begin{enumerate}[label=(\roman*)]
\item $g(x,m(x),0)=0$ for a $C^2$ graph $m$ on a neighborhood of $K$,
      and $g_y(x,m(x),0)$ is uniformly Hurwitz on $K$;
\item each nonempty frozen physical fiber of $D_0$ is forward invariant
      under $y_s=g(x,y,0)$, and every point of that fiber converges to
      $m(x)$;
\item $\dot x=f(x,m(x),0)$ leaves $K$ invariant and has a globally
      asymptotically stable hyperbolic sink $x_*$ there.
\end{enumerate}
Then for all sufficiently small positive $\eta$, the continued full
equilibrium is a hyperbolic sink attracting every point of $D_\eta$.
No interior-trapping assumption for the frozen parameter $x$ is needed.
\end{lemma}

\begin{proof}
Uniform Hurwitz stability yields a smooth positive definite matrix
$Q(x)$ solving the fast Lyapunov equation, with uniform positive upper
and lower bounds on a neighborhood of $K$.  Taylor expansion of $g$
therefore gives a common locally stable fast tube of radius $r>0$ about
the graph, including over corners of $K$.
For each point of $D_0$, frozen-fiber convergence gives a finite fast time
at which its orbit lies in a smaller tube.  Continuous dependence gives
the same entry for a neighborhood of that point in $D_0$; uniform local
stability retains entry at later times.  A finite cover of the compact
set $D_0$ gives one entry time $T_f$ for every frozen physical initial
state.  In fast time, the full system is
$x_s=\eta f$, $y_s=g(x,y,\eta)$.  Continuous dependence on the fixed
interval $[0,T_f]$, and the Hausdorff convergence of initial sets, put
every full trajectory into the same fast tube for small $\eta$.

Inside that tube set $e=y-m(x)$.  Applying the same Lyapunov matrix and
absorbing the quadratic remainders gives constants $c,C>0$ independent
of $\eta$ such that
\[
 |e(\tau)|\le C e^{-c(\tau-\eta T_f)/\eta}
                  |e(\eta T_f)|+C\eta,
 \qquad \tau\ge\eta T_f.
\]
This estimate also proves positive invariance of a slightly larger tube.
Its integral over any fixed slow-time interval is $O(\eta)$.
Since $\dot x=f(x,m(x),0)+O(|e|+\eta)$, Gronwall's inequality gives
uniform convergence on each fixed slow-time interval to a reduced orbit
starting in $K$, with an additional $o(1)$ initial displacement when
$D_\eta\ne D_0$.  All comparisons take place in the common smooth
neighborhood; the actual solutions remain in $D_\eta$.

For completeness, the continued full equilibrium has a local basin of
radius independent of sufficiently small $\eta$.  The implicit function
theorem first solves $g(x,m_\eta(x),\eta)=0$, then the reduced equilibrium
equation.  In the coordinates $u=x-x_\eta$ and $v=y-m_\eta(x)$, use the
positive quadratic forms for the Hurwitz reduced and fast linearizations.
The derivative of their sum is bounded above by
$-c_1|u|^2-c_2|v|^2/\eta$ on a fixed sufficiently small neighborhood:
the bounded mixed terms are absorbed by Young's inequality and the
$\eta^{-1}$ fast term, and the nonlinear remainders by reducing that
neighborhood.  This also proves hyperbolicity and local asymptotic
stability, uniformly for small $\eta$.

Reduced global attraction and local stability, applied to compact $K$,
give a common finite slow time after which every reduced orbit lies
strictly inside this local basin.  The uniform finite-time comparison
and fast tracking place every full orbit there too.  Local convergence
finishes the proof.  The limit lies in the closed set $D_\eta$, so the
continued equilibrium is physical.  This proof uses the same compact
entry principle as Wang and Sontag~\cite[Lemma 7]{WangSontagMonotone2008}, but replaces
generic monotone convergence by the single reduced global sink.
\end{proof}

\begin{theorem}[Global well-mixed relaxation with stable diffusion-created waves]
\label{thm:global-relaxation-and-waves}
There is $b_0>0$ such that, for every $0<b<b_0$, there is
$\delta_0(b)>0$ such that, for every $0<\delta<\delta_0(b)$, there is
$\eps_0(b,\delta)>0$ with the following property for
$0<\eps<\eps_0(b,\delta)$.
For \eqref{eq:global-family-inputs}, every well-mixed trajectory on the
closed physical mass leaf converges to $c^*$, which is its unique
equilibrium and a hyperbolic sink relative to that leaf.
With the positive diffusion matrix of Theorem~\ref{thm:analytical-stripe-family}, the Neumann PDE on $(0,\pi)$ nevertheless has positive,
nonconstant, orbitally asymptotically stable time-periodic solutions
for diffusion parameters sufficiently close to and below its upper
mode-$1$ Hopf edge.
At any fixed sufficiently small positive $(b,\delta,\eps)$ and a fixed
member of that stable periodic branch, both conclusions persist on a
nonempty open set of positive reaction rates and diagonal diffusion
coefficients, keeping the three physical masses fixed: the unique
attracting homogeneous equilibrium and the stable periodic orbit vary
with those parameters.
\end{theorem}

\begin{proof}
\emph{From the plane to the three-dimensional graph.}
First take $\eps=0$ at fixed $b,\delta>0$ and project to the fast graph.
The terminal reactions contribute $Z/\delta$ to the slow derivative
of $S_2$ and $-(1+b)Z/\delta$ to that of $Z=Q_2$. To cancel these
singular terms, choose
\[
 X=C_1,\qquad R=S_2+\frac{Q_2}{1+b},\qquad
 Y=R-\frac{Z}{1+b}.
\]
Write $k=25K$ and $f=F/27$ for the free enzymes on this graph.
Then $x_{C_1}=2X/3$, $x_{S_1}x_K=tk/f$, and
$x_{S_2}x_F=Yf$.  The exact slow system is
\begin{equation}\label{eq:global-terminal-standard-form}
 X'=(v+b)(tk/f-2X/3),\quad
 R'=b(2X/3-Yf),\quad
 \delta Z'=-(1+b)Z+\delta(1+b)Yf.
\end{equation}
Here the active fast totals are
\[
 E'=E-X,\quad G'=G_\delta-Z,\quad
 T=S_\delta-X-R-\frac{bZ}{1+b}.
\]
The physical domain is the compact polytope
\[
 X,Z\ge0,\quad X\le E,\quad R\ge Z/(1+b),\quad
 X+R+bZ/(1+b)\le S_\delta.
\]
Its invariance also follows directly from
\eqref{eq:global-terminal-standard-form}: on $Y=0$ one has
$Y'=2bX/3+Z/\delta\ge0$; on $T=0$, where $t=0$, one has
$T'=2vX/3+bZ/\delta\ge0$; the other faces have nonnegative inward
components.  The domains converge in Hausdorff distance as $\delta\to0$.
Lemma~\ref{lem:global-fast-fibers} makes their graph fields smooth on a
common neighborhood.

In terminal fast time the limiting equation is exactly
$Z_s=-(1+b)Z$, with $X,R$ fixed.  It preserves the frozen physical
fiber: as $Z$ decreases, both $Y$ and $T$ increase.  It is globally
exponentially attracting with uniform derivative $-(1+b)$.
The reduced equation at $Z=0,\delta=0$ is
\eqref{eq:global-planar-field}.  Lemmas~\ref{lem:global-planar-sink}
and~\ref{lem:compact-global-singular-return} prove that the
three-dimensional graph flow has a unique global hyperbolic sink for
all sufficiently small $\delta>0$ at each fixed $b>0$.
Its prescribed equilibrium is
$(X,R,Z)=(3/2,1+\delta/(1+b),\delta)$.

\emph{From the graph to the mass leaf.}
Fix such $b,\delta$ and restore $\eps>0$. In slow time the full
reaction ODE has the first fast subsystem of
Lemma~\ref{lem:global-fast-fibers} with fast parameter $\eps$.
All coefficients, including those containing $1/\delta$, are fixed and
bounded at this step.  The compact physical mass polytope is independent
of $\eps$.  The frozen fibers are globally attracting, their graph is
smooth across the boundary, and their transverse gap is uniform.
Apply Lemma~\ref{lem:compact-global-singular-return} again, now using the
globally attracting three-dimensional reduced sink just proved.  This
establishes global convergence of the complete nine-species ODE for
sufficiently small $\eps>0$.

\emph{Coexistence and persistence.}
Intersect these thresholds with the nested thresholds in
Theorem~\ref{thm:analytical-stripe-family}, whose diffusion matrix
and strict Hopf and cubic signs provide the asserted stable periodic
Neumann branch.  The ODE conclusion is independent of diffusion.
Finally, at a fixed positive parameter point, global attraction on a
compact mass polytope and a hyperbolic sink imply a common finite entry
time into a local basin; continuous dependence and local hyperbolic
stability retain that entry under small rate changes.  Positive rate
changes preserve the same mass polytope.  A fixed sufficiently small
stable periodic PDE orbit is hyperbolic modulo time translation and
therefore persists with its orbital stability under small changes in
reaction rates and positive diagonal diffusion.  Their intersection is
the claimed open parameter set.
\end{proof}

\begin{remark}[Scope and mechanism]
The proof gives no numerical lower bound for $b_0$, $\delta_0$,
$\eps_0$ or the size of the open neighborhood. It controls the
homogeneous mass leaf. Nonconstant spatial modes can redistribute
the conserved quantities locally and so escape this argument.
\end{remark}

\subsection{One explicit member of the analytical family}
\label{sec:finite-analytical-member}

The successive limits explain the construction but leave open how
small to choose the parameters. We now bypass the limits at a single
rational point.

\begin{proposition}\label{prop:finite-member}
In the family of Theorem~\ref{thm:analytical-stripe-family} take
$(b,\delta,\eps)=(3/100,1/1000,1/100000)$.
Every nonnegative well-mixed trajectory on the stated mass leaf
converges to $c^*$. A simple mode-one Hopf crossing occurs at
$1.202583<\rho_H<1.202584$. The competing modes are stable there.
The standing waves born for $\rho<\rho_H$ are locally orbitally
asymptotically stable with the symmetries of that theorem.
\end{proposition}

\begin{proof}
\emph{Bounding a complete orbit.}
Write $E,G,S$ for the three totals above and use coordinates
\[
 a=(x,k,u,z,q,g)=(C_1,K,S_1+Q_1/2,S_2+Q_2/(1+b),Q_1,Q_2).
\]
Recover $C_0=E-x-k$, $F=G-q-g$, $S_1=u-q/2$,
$S_2=z-g/(1+b)$ and $S_0=S-E-z-bg/(1+b)-u-q/2+k$.
Put $X=\eps(v+b)(25S_1 k/4-2x/3)$ and
$Y=\eps b(2x/3-g/\delta)$. The reaction equations give
$\dot a_i=\lambda_i(a)(U_i(a)-a_i)$, where
\[
\begin{gathered}
 \lambda=(2\eps(v+b)/3,(1+50S_0/3)/4,F/108,
                 \eps bF/27,4,\eps(1+b)/\delta),\\
\begin{aligned}
 U_1&=75S_1k/8,& U_2&=(E-x-4X)/(1+50S_0/3),\\
 U_3&=q/2+108(C_0/8-X-Y)/F,&
 U_4&=g/(1+b)+18x/F,\\
 U_5&=S_1F/216,& U_6&=\delta S_2F/27 .
\end{aligned}
\end{gathered}
\]
Here products such as $S_1F$ denote multiplication of free concentrations.
Every $\lambda_i$ is positive, including on the boundary.

Each coordinate reaches both extrema on the compact omega-limit
set. Through each extremizer passes a complete trajectory in that
set, so the corresponding coordinate equals $U_i$ there.
Consequently if a box $B$ contains the set then so does
$B\cap[U](B)$, where brackets denote interval evaluation.
Start with lower endpoints zero and upper endpoints $(E,E,S,S,G,S)$.
Intersect the reconstructed concentrations with their physical bounds,
in particular $1/2\le F\le G$, at each evaluation. After 32 steps the
box is inside $|a_i-a_i^*|\le w_i/10$, where
\[
 w=(1,.013,.75,.9,.13,.0012).
\]
For every $0\le h\le1/10$ the weighted box of radius $h$ maps
under $U$ into the one of radius $.85h$. To check this write
each scalar as its center $c$ with error at most $hp$.
For factors $(c,p),(d,q)$ use error coefficients
$|c|q+|d|p+pq/10$ for the product and
$(p+|c/d|q)/(|d|-q/10)$ for the quotient, with positive
denominator. Substituting $a^*,w$ bounds each resulting error
coefficient by $.85w_i$. Iteration reduces the limit set to $c^*$.

\emph{Isolating the crossing.}
In slow time let $J_s=J/\eps$ and set $\rho=6/5+y$.
For the characteristic polynomial of $J_s-\rho D$, the first
seven Hurwitz minors and the constant coefficient $a_9$ have
strictly positive coefficients in $y$. The degree-36 eighth minor
has negative constant coefficient and every other coefficient
positive. Its unique positive zero lies between $.0025$ and $.0026$.
At this zero the Routh auxiliary quadratic gives
$\omega_s^2=a_9\Delta_6/\Delta_7$. The preceding positive
pivots give a stable complement, and for larger $\rho$ the full
matrix is Hurwitz. This covers all higher harmonics. The six-dimensional
homogeneous mass restriction passes the Hurwitz test separately.

Bisection of the eighth minor and outward interval solution of the
right and left eigenvector equations, with $q_F=1$ and $p^Tq=1$,
give $1.212347<\omega_s<1.212348$ and
$-.034869<-\Rea(p^TDq)<-.034868$. Using the mass restriction
for the constant response and the other three harmonic solves
of Section~\ref{sec:pde-return} gives in slow time
\[
 -.124093<\Rea(c_s+c_c)<-.124092,\qquad
 -.126195<\Rea(c_s-c_c)<-.126194.
\]
The checks in \path{code/analytical_member.py} use the same
reaction table for the six coordinate identities and the spectral
calculation. The local bifurcation result of Section~\ref{sec:pde-return}
now applies. No finite amplitude radius is inferred.
\end{proof}

\subsection{Global chemical convergence at the passive equal-substrate point}
\label{sec:passive-global-sink}

\begin{theorem}[Global convergence under passive mobility]\label{thm:passive-global-sink}
At the equal-substrate point of Theorem~\ref{thm:equalsub}, vary the nine inverse
concentrations and six flux coordinates independently by relative errors
at most $10^{-6}$. For each choice reconstruct the rates at the specified
equilibrium. Every nonnegative well-mixed trajectory on the mass leaf
of that equilibrium converges exponentially to it.
Thus on the joint $10^{-9}$ box of Proposition~\ref{prop:jointbox}, including the nine mobility
perturbations, global chemical attraction holds together with the strict
passive caps and the locally stable Neumann standing waves born at the
indicated Hopf crossing.
\end{theorem}

\begin{proof}
Use the species order
$(S_0,K,S_0K,S_1,S_1K,S_2,F,S_2F,S_1F)$ and write
$x=(c-c^*)_{I}$, $I=(3,4,5,6,8,9)$. Define $S$ by $c-c^*=Sx$
on the mass leaf. Its rows $I$ give the identity, and rows $1,2,7$
give $-\sum_j x_j$, $-x_1-x_3$ and $-x_5-x_6$, respectively.
Let $N_I$ denote rows $I$ of the stoichiometric matrix, $Y$ the
reactant matrix, $h_i=1/c_i^*$ and $v$ the twelve equilibrium fluxes.

For each binding of a substrate $s$ to an enzyme $e$, use
\[
 se-s^*e^*=e(s-s^*)+s^*(e-e^*).
\]
Thus in unscaled reaction time the exact equation is
\[
 \dot x=Ax,\qquad
 A=LBR,\quad L=N_I\operatorname{diag}(v),\quad R=\operatorname{diag}(h)S,
\]
where $B$ is $Y^T$ with the substrate entry in each association row
replaced by $e/e^*$. Hence $A$ is affine in just two quantities,
the free enzyme concentrations. For the conserved totals
$k=M_K$, $g=M_F$ and $t=M_S$, we have $k>t>g$.
Indeed, each total varies relatively by at most $\delta_p/(1-\delta_p)$
for $\delta_p=10^{-6}$, and their nominal values lie in
$(55,56)$, $(9,10)$ and $(11,12)$, respectively. Since bound
enzymes together consume at most $t$ substrate, the free pair
$(K,F)$ belongs to the convex hull of
\[
 (k,g),\quad (k,0),\quad (k-t+g,0),\quad (k-t,g).
\]

In the coordinates $x$ use the symmetric matrix
\[
 P=
\begin{pmatrix}
1110&489&-118&165&226&-35 \\
489&731&217&88&258&143 \\
-118&217&1016&849&842&240 \\
165&88&849&1201&982&113 \\
226&258&842&982&994&108 \\
-35&143&240&113&108&162
\end{pmatrix}
 .
\]
At the nominal point put $W=-PA-A^TP$ at each vertex.
Exact rational evaluation gives
\[
 25I_6<P<3000I_6,\qquad W>25I_6,\qquad
 \big\||L|B|R|\big\|_{\mathrm F}<303 ,
\]
where absolute values are entrywise and the norm is Frobenius.
The matrix inequalities follow by checking the six leading principal
minors of each difference. The exact checks are reproduced by
\path{code/equal_substrate_global_sink.py}.

At corresponding vertices each nonzero free enzyme changes
relatively by at most $9\delta_p/5$, since the nominal totals satisfy
$(k+t+g)/(k-t)<9(1-\delta_p)/5$. Zero entries stay zero.
Each component of $v$ is a flux coordinate or a positive sum of them.
Thus each nonzero summand in an entry of $LBR$ varies relatively by
at most $5\delta_p$, using the two extreme products
$(1\pm\delta_p)^3(1\pm9\delta_p/5)$. Consequently
\[
 \|\Delta A\|_2<303\cdot5\delta_p,\qquad
 \|\Delta W\|_2\le2\|P\|_2\|\Delta A\|_2<10 .
\]
The perturbed $W$ therefore exceeds $15I_6$ at every vertex,
hence on the entire projected leaf by affinity.
The nonnegative mass leaf is compact and forward invariant by
conservation and mass action. There $V=x^TPx$ satisfies
$\dot V\le-15\|x\|_2^2\le-V/200$. This proves global attraction
including boundary initial conditions and excludes any second
equilibrium on the same leaf. The spatial conclusion follows from
Proposition~\ref{prop:jointbox}. The three mass
constraints used to define $x$ hold pointwise in the homogeneous
ODE. For the PDE they constrain only spatial averages, so this
estimate imposes no decay requirement on nonconstant modes.
\end{proof}

\section{Locating the first oscillatory instability}\label{sec:linearproof}

\subsection{Modal reduction}

We return to the three sets of rational data in
Table~\ref{tab:witness-roles}. The dispersion proof starts with
the wide-interval point. We work in reaction time until converting
back to the time variable of~\eqref{eq:pde}.

The Neumann eigenfunctions on $(0,4\pi)$ are
\begin{equation}\label{eq:neumann}
 \phi_n(x)=\cos\left(\frac{nx}{4}\right),\qquad n=0,1,2,\ldots,
\end{equation}
with Laplacian eigenvalues $-(n/4)^2$.  The unscaled dispersion matrix for mode $n$ is
\begin{equation}\label{eq:An}
 A_n(\sigma)=J-\mu_0\left(\frac n4\right)^2\Diff(\sigma).
\end{equation}
The factor $\gamma$ multiplies the spectrum but does not alter its signs.  The critical mode is $n=4$, so $A_4=J-\mu_0\Diff$.

For a real $9\times9$ matrix $A$, write
\begin{equation}\label{eq:charpoly}
 \det(zI-A)=z^9+a_1z^8+\cdots+a_9.
\end{equation}
Let $\Delta_j$ be the leading $j\times j$ Hurwitz determinant associated with \eqref{eq:charpoly}.  At a simple Hopf boundary with one pair $\pm i\omega$ and all other roots in the open left half-plane,
\begin{equation}\label{eq:hopfhurwitz}
 \Delta_1,\ldots,\Delta_7>0,\qquad \Delta_8=0,\qquad a_9>0,
\end{equation}
and
\begin{equation}\label{eq:omegahurwitz}
 \omega^2=\frac{a_9\Delta_6}{\Delta_7}.
\end{equation}
Condition \eqref{eq:hopfhurwitz} is the simple-Hopf criterion (CH1) of
Liu~\cite{Liu1994} in his reversed indexing $p_0=a_9$, equivalently the case
$m=n-2$ of Yang~\cite[Theorem~1]{Yang2002}.  Liu proves it \emph{equivalent} to a
simple imaginary pair with all other roots in the open left half-plane, a second
pair being excluded because it would force some $\Delta_j$, $j\le7$, to be
nonpositive; his nondegeneracy (CH2) is $\partial_\sigma\Delta_8\ne0$, supplied
by \eqref{eq:criticalwide}.  Neither source states \eqref{eq:omegahurwitz}: it
follows from the factorization $\det(zI-A)=(z^2+\omega^2)q(z)$, $q$ Hurwitz of
degree $n-2$, used inside Liu's proof, and the certificate reconfirms it by
enclosing an eigenvector of $A_4-i\omega_HI$.  See also
Gantmacher~\cite{Gantmacher1959} and Kuznetsov~\cite{Kuznetsov2004}.  Detecting Hopf bifurcations from
coefficient data rather than eigenvalues has a substantial computational-algebra
literature: Guckenheimer et~al.~\cite{GuckenheimerMyersSturmfels1997} for the general resultant
formulation, El~Kahoui and Weber~\cite{ElKahouiWeber2000} for quantifier elimination,
Gatermann et~al.~\cite{GatermannEiswirthSensse2005} for the toric and graph-theoretic route,
and, closest to the present setting, Errami et~al.~\cite{ErramiEtAl2015} for Hopf detection
in mass-action networks written directly in convex coordinates.

\begin{figure}[t]
\centering
\begin{subfigure}[t]{0.48\textwidth}
  \centering
  \includegraphics[width=\linewidth]{figures/mode_crossing.png}
  \caption{Isolated discrete-mode crossing.}
\end{subfigure}
\hfill
\begin{subfigure}[t]{0.48\textwidth}
  \centering
  \includegraphics[width=\linewidth]{figures/hopf_root_locus.png}
  \caption{Complex-pair root locus for $k=1$.}
\end{subfigure}

\vspace{0.6em}
\begin{subfigure}[t]{0.48\textwidth}
  \centering
  \includegraphics[width=\linewidth]{figures/stability_tongue.png}
  \caption{Full-scale continuum instability tongue.}
\end{subfigure}
\hfill
\begin{subfigure}[t]{0.48\textwidth}
  \centering
  \includegraphics[width=\linewidth]{figures/continuum_minimum_zoom.png}
  \caption{Certified continuum minimum and quantized crossing.}
\end{subfigure}
\caption{\textbf{Spectral anatomy of finite-wavelength Hopf onset.}
(a) Along the diffusion path \eqref{eq:diffpath}, Neumann mode $n=4$ ($k=1$, eigenfunction $\cos x$) reaches zero growth at $\sigma_H$ while the adjacent discrete modes remain stable.  (b) The associated conjugate pair crosses the imaginary axis at $\pm i\Omega_H$ as $\sigma$ increases, distinguishing the event from a stationary Turing crossing at the origin.  (c) Floating-point evaluation shows a bounded continuum instability tongue separated from both the long-wave and high-wave-number limits.  The certified global continuum minimum $(\sigma_c,k_c)$ and the discrete point $(\sigma_H,1)$ are indistinguishable at this scale.  (d) Rescaled local coordinates reveal their certified separation: the continuum neutral curve has its global first point at $(\sigma_c,k_c)$, while the admissible Neumann mode $k=1$ crosses later.  Sampled curves and color fields are explanatory diagnostics; the spectral statements and point enclosures are certified by Theorems~\ref{thm:hopf} and \ref{thm:continuum}.}
\label{fig:spectralatlas}
\end{figure}

\subsection{Homogeneous and explicit long-wave stability}

The exact characteristic polynomial of $J$ factors as
\begin{equation}\label{eq:Jfactor}
 \det(zI-J)=z^3P_6(z).
\end{equation}
The factor $z^3$ represents the conservation laws.  Since $\operatorname{rank}J=6$, the geometric multiplicity of zero is three; because $P_6(0)\ne0$, its algebraic multiplicity is also three.  Thus the structural zero is semisimple.  Exact rational evaluation gives all six Hurwitz determinants of $P_6$ strictly positive, proving statement (i) of Theorem~\ref{thm:hopf}.  Exact real-root isolation gives six simple negative nonzero roots, with the rightmost one satisfying
\begin{equation}\label{eq:odegap}
 -7.45406606677871\times10^{-8}
 <\lambda_{\rm ODE}^{\max}
 <-7.45406606670252\times10^{-8}.
\end{equation}
Consequently, with $\omega_H=\Omega_H/\gamma$ the unscaled Hopf frequency,
\begin{equation}\label{eq:gapratio}
 \frac{|\lambda_{\rm ODE}^{\max}|}{\omega_H}\approx2.16882\times10^{-3},
 \qquad
 \frac{\omega_H}{|\lambda_{\rm ODE}^{\max}|}\approx461.08.
\end{equation}
The ODE is therefore rigorously stable but only weakly separated from the
conservation spectrum.

At the critical wave number $k=1$, the nine diagonal transport rates obey
\begin{equation}\label{eq:transportscales}
 4.52718469838\times10^{-6}
 <\min_i\mu_0d_i(\sigma_H)
 \le\max_i\mu_0d_i(\sigma_H)
 <2.72192076348\times10^{-3}.
\end{equation}
Every diagonal transport rate therefore exceeds the slow ODE gap by a factor between approximately $60.7$ and $3.65\times10^4$.  This quantifies why the critical direction can be dominated by the diffusion-split conservation spectrum even though the well-mixed equilibrium is strictly stable.

Long-wave stability requires more care because diffusion splits the three structural zero eigenvalues.  Let $R_0$ and $Z_0$ contain bases of the right and left nullspaces of $J$, respectively.  First-order perturbation theory reduces the three small eigenvalues of $J-\mu\Diff(\sigma)$ to the eigenvalues of
\begin{equation}\label{eq:K0}
 -\mu K_0(\sigma)+O(\mu^2),\qquad
 K_0(\sigma)=(Z_0^TR_0)^{-1}Z_0^T\Diff(\sigma)R_0.
\end{equation}
On the full visible interval $\Sigma_{\rm rob}$, exact rational subdivision proves the cubic characteristic polynomial of $-K_0$ Hurwitz.  Numerically, the three slopes at $\sigma_H$ are approximately
\begin{equation}\label{eq:slopes}
 -2.10395,\qquad -3.56940\pm5.22986i.
\end{equation}
Hence all three diffusion-split conservation modes enter the left half-plane.  Proposition~\ref{prop:longwave} strengthens this perturbative conclusion by applying the full ninth-degree Routh--Hurwitz test on the explicit interval $0<k\le1/\sqrt2$; the separate calculation is not needed for the discrete Neumann-mode theorem.

\subsection{Critical-mode isolation}

For $A_4(\sigma)$, the eighth Hurwitz determinant is a rational polynomial of degree $36$ in $\sigma$.  Exact evaluation on the isolating enclosure gives
\begin{equation}\label{eq:delta8endpoints}
 \Delta_8(\inf\Sigma_H)>0,
 \qquad
 \Delta_8(\sup\Sigma_H)<0.
\end{equation}
Exact rational subdivision on the much wider interval proves
\begin{equation}\label{eq:criticalwide}
 \Delta_1,\ldots,\Delta_7>0,\qquad a_9>0
 \quad(\sigma\in\Sigma_{\rm rob}),
 \qquad
 \partial_\sigma\Delta_8<0
 \quad(\sigma\in\Sigma_{\rm rob}).
\end{equation}
Hence $\Delta_8$ has exactly one simple root $\sigma_H$ in $\Sigma_H$, passing monotonically from the Hurwitz side to the unstable side and remaining negative through the upper endpoint of $\Sigma_{\rm rob}$.  At $\sigma=\sigma_H$, equations \eqref{eq:hopfhurwitz}--\eqref{eq:omegahurwitz} establish a simple Hopf pair.  For every $\sigma_H<\sigma\le0.7064$, the Routh first column has signs
\[
 +,+,+,+,+,+,+,+,-,+,
\]
so $A_4(\sigma)$ has exactly two right-half-plane eigenvalues.  Exact
Bernstein coefficients also prove that all nine characteristic coefficients of
$A_4(\sigma)$ are positive on $[0.6948,0.7064]$.  Descartes' rule therefore
excludes positive real eigenvalues, so those two roots form one nonreal
conjugate pair through $0.7064$.  For the earlier part of the path,
Theorem~\ref{thm:continuum} gives stability of every positive mode from
$\sigma=0$ to $\sigma=0.6948$.  Strict decrease of $\Delta_8$ in
\eqref{eq:criticalwide} now implies stability of mode $4$ for
$0.6948\le\sigma<\sigma_H$.
The exact frequency enclosure before time rescaling is
\begin{equation}\label{eq:omega2box}
 1.18124752631551\times10^{-9}
 <\omega_H^2<
 1.18124752631553\times10^{-9}.
\end{equation}
Thus $\Omega_H=\gamma\omega_H$ satisfies \eqref{eq:freqinterval}.

\subsection{The global continuum minimum}

To separate intrinsic wavelength selection from mode quantization, let
$\nu=k^2$ vary continuously in \eqref{eq:Acontinuum}.  The eighth Hurwitz
determinant $\Delta_8(\nu,\sigma)$ has $697$ nonzero terms and bidegree
$(36,36)$.  Write $B_c=I_c\times\Sigma_c$ for the closed box of radius
$\epsilon_c=10^{-20}$ in each coordinate given by
\begin{align}
 I_c&=[\bar\nu-\epsilon_c,\bar\nu+\epsilon_c],
 &\bar\nu&=0.999677432116272320425176763697,\label{eq:nucbox}\\
 \Sigma_c&=[\bar\sigma-\epsilon_c,\bar\sigma+\epsilon_c],
 &\bar\sigma&=0.694862129197452989125616115354.\label{eq:sigmacbox}
\end{align}
The exact rational Krawczyk operator for
$F=(\Delta_8,\partial_\nu\Delta_8)$ maps $B_c$ strictly inside itself,
proving existence and uniqueness of a zero $(\nu_c,\sigma_c)$ there.
Exact interval evaluation on $B_c$ gives
$\Delta_1,\ldots,\Delta_7,a_9>0$, $\partial_\sigma\Delta_8<0$ and
$\partial_{\nu\nu}\Delta_8>0$.  Thus \eqref{eq:hopfhurwitz} gives a simple
Hopf pair with stable complement and the crossing enters instability as
$\sigma$ increases.  The implicit-function formula
$\Sigma''(\nu_c)=-\partial_{\nu\nu}\Delta_8/\partial_\sigma\Delta_8>0$ then makes
$\nu_c$ a strict minimum of the neutral curve.  Squaring the endpoints gives
\begin{equation}\label{eq:kcbox}
 0.99983870304978308556<k_c=\sqrt{\nu_c}<0.99983870304978308559 .
\end{equation}
Exact rational comparison with \eqref{eq:sigmaint} gives \eqref{eq:separation}.

We next check every $\nu>0$ at $\sigma_c$.  Proposition~\ref{prop:longwave}
covers $0<\nu\le1/2$ and the weighted logarithmic norm of
Section~\ref{sec:linearproof} covers $\nu\ge15625/16$.  On the compact remainder,
split at the Krawczyk centre $\bar\nu$ into $L=[1/2,\bar\nu-1/50]$,
$C=[\bar\nu\pm1/50]$ and $R=[\bar\nu+1/50,15625/16]$.  Exact tensor-product
Bernstein coefficients prove $\Delta_1,\ldots,\Delta_8,a_9>0$ on
$L\times[0.6948,\sup\Sigma_c]$, and the same after the reciprocal change
$y=1/\nu$ on $R$, which maps the entire high-wave interval to one rectangle.  On
$C\times[0.6948,\sup\Sigma_c]$, Bernstein bounds keep
$\Delta_1,\ldots,\Delta_7,a_9$ positive and interval evaluation gives
$\partial_\sigma\Delta_8<0$.  On $C\times\Sigma_c$ one also has
$\partial_{\nu\nu}\Delta_8>0$.  Strict convexity at $\sigma_c$ and
$F(\nu_c,\sigma_c)=0$ now give $\Delta_8(\nu,\sigma_c)>0$ for every
$\nu\in C\setminus\{\nu_c\}$.  These checks use
\path{global_continuum_certificate.py} together with the local inclusion
in \path{continuum_onset_certificate.py}.

Finally let $r_c=\sigma/\sigma_c$ for $0\le\sigma\le1$.  The affine path
\eqref{eq:diffpath} gives $\Diff(\sigma)=(1-r_c)I+r_c\Diff(\sigma_c)$, hence
\begin{equation}\label{eq:continuum-shift}
 A(\nu,\sigma)=A(r_c\nu,\sigma_c)-\mu_0\nu(1-r_c)I.
\end{equation}
Thus $s_A(\nu,\sigma)/\nu=\mu_0(r_c-1)+s_A(r_c\nu,\sigma_c)/\nu$.
For $r_c>0$ the last term is nonpositive and vanishes exactly at
$\nu=\nu_c/r_c$.  There the critical pair translates to
$\mu_0\nu(r_c-1)\pm i\omega_c$.  For $r_c=0$ the last term vanishes for
every $\nu>0$ by the conservation zeros and homogeneous stability
in \eqref{eq:Jfactor}.  This proves both \eqref{eq:continuum-rate} and
\eqref{eq:continuum-decay}.  Near $(\nu_c,\sigma_c)$ the critical pair is
simple and isolated, so $s_A$ is smooth and $\partial_\nu s_A(\nu_c,\sigma_c)=0$
at the maximum in $\nu$.  Differentiating \eqref{eq:continuum-shift} at
fixed $\nu_c$ yields $\partial_\sigma s_A(\nu_c,\sigma_c)=\mu_0\nu_c/\sigma_c>0$.
The rescaling $\nu\mapsto r_c\nu$ uses the full continuum of wave numbers
and need not preserve a discrete Neumann spectrum.

\subsection{Exclusion of every other spatial mode}

The infinite set of noncritical modes is divided into a resolved finite block and a high-mode tail.  The certificate is deliberately carried out on the visible interval $\Sigma_{\rm rob}$ rather than on the microscopic root enclosure $\Sigma_H$.

For each integer $1\le n\le124$, $n\ne4$, the coefficients of \eqref{eq:charpoly} are evaluated as exact rational polynomials in $\sigma$.  Adaptive rational subdivision, followed by exact interval LU factorization of the Hurwitz matrix on each subinterval, proves
\begin{equation}\label{eq:modehurwitz}
 \Delta_1^{(n)},\ldots,\Delta_8^{(n)}>0,
 \qquad a_9^{(n)}>0
 \qquad(\sigma\in\Sigma_{\rm rob}).
\end{equation}
Therefore all resolved noncritical modes are Hurwitz throughout the full robustness interval.  The most demanding case is $n=5$, for which the adaptive proof uses 36 rational boxes; across all 123 resolved noncritical modes it uses 162 boxes.

For $n\ge125$, use the rational positive weight vector
\begin{equation}\label{eq:weights}
 w=(2.93\!\times\!10^6,1.88\!\times\!10^4,3.02\!\times\!10^6,
 2.78\!\times\!10^4,46.4,3.11,6.42\!\times\!10^4,1,196)^T.
\end{equation}
The weighted infinity logarithmic norm obeys
\begin{equation}\label{eq:lognorm}
 \mu_{\infty,w}(A_n)
 \le \max_i\left[J_{ii}-\mu_0\left(\frac n4\right)^2d_i(\sigma)
 +\sum_{j\ne i}|J_{ij}|\frac{w_j}{w_i}\right].
\end{equation}
At $n=125$, exact interval evaluation over $\Sigma_{\rm rob}$ gives
\begin{equation}\label{eq:highbound}
 \mu_{\infty,w}(A_{125})<-5.3234456864\times10^{-5}.
\end{equation}
Every diffusion entry is positive on $\Sigma_{\rm rob}$, so the bound
decreases strictly with $n$ and covers all $n\ge125$.  Together with
\eqref{eq:modehurwitz} this excludes every competitor up to $0.7064$.

The first competing crossing and a later mode-$3$ crossing satisfy
\begin{align}
0.7064171414140&<\sigma_5<0.7064171414143,\label{eq:sigma5}\\
0.7148903806616&<\sigma_3<0.7148903806619.\label{eq:sigma3}
\end{align}
On each isolating interval $\Delta_8$ changes from positive to negative,
with negative derivative and positive $\Delta_1,\ldots,\Delta_7,a_9$.
To establish the ordering, \path{neighbor_mode_crossings.py} covers the
entire closed interval $[0.7064,0.7064171414143]$.  For mode $5$ exact
interval Horner evaluation proves the same derivative and lower Hurwitz
signs across this interval.  For $1\le n\le124$, $n\ne5$, rational
interval evaluation of the Routh recursion gives all positive first
columns except for mode $4$, whose column retains the signs above and
whose characteristic coefficients remain positive.  The nine weighted
row bounds in \eqref{eq:lognorm} at $n=125$ are affine in $\sigma$
and negative at both endpoints.  This covers the remaining infinite
tail and proves Corollary~\ref{cor:intrinsic}.  The separate bracket
for mode $3$ entails no ordering of crossings after $\sigma_5$.

\subsection{Transversality}

Let $q$ and $p$ be right and bilinear left eigenvectors at the positive imaginary eigenvalue,
\begin{equation}\label{eq:eigenvectors}
 A_4q=i\omega_Hq,
 \qquad p^TA_4=i\omega_Hp^T,
 \qquad p^Tq=1.
\end{equation}
Then
\begin{equation}\label{eq:crossingformula}
 \frac{d\lambda}{d\sigma}
 =p^T\left[-\mu_0\diag(d^{(1)}-\mathbf1)\right]q.
\end{equation}
An outward-rounded solve for $q$ and $p$ on the joint enclosure of
$\sigma_H$ and $\omega_H$ gives the positive real-part interval
\eqref{eq:crossing-speed-enclosure}, proving transversality.

\subsection{Certification of the constrained point}

For Theorem~\ref{thm:constrained}, exact substitution first verifies $N\widehat v=0$, positivity of all twelve reconstructed rates, $0.8\le\widehat\beta/\widehat\alpha\le1.25$, and the four strict inequalities \eqref{eq:passivecaps}.  The well-mixed characteristic polynomial factors as $z^3\widehat P_6(z)$, and all six Hurwitz determinants of $\widehat P_6$ are positive.

After its forced factor $\mu^3$ is removed, the coefficient signs of
$\widehat\Delta_8(\mu/16)$ have exactly two variations.  Descartes' rule and
the two exact sign-changing brackets therefore give precisely the two
positive roots in \eqref{eq:constrainedlowerbox} and
\eqref{eq:constrainedmubox}.  At the lower root,
\begin{align*}
 \widehat\omega_L^2&\in(4.3276362757035,4.3276362764512)\times10^{-5},\\
 \Rea\lambda'(\widehat\mu_L)&\in(0.132389057569,0.132389058701).
\end{align*}
The pair therefore enters the unstable band.
The upper root has the opposite orientation in
\eqref{eq:constrainedspeed}.  At both roots the lower Hurwitz determinants and
the constant coefficient are positive.  In fact, exact Bernstein coefficients
prove positivity of all nine characteristic coefficients throughout a closed
interval containing the complete unstable band.  Descartes' rule therefore
excludes positive real eigenvalues.  Orlando's identity and exact Routh counts
at one rational point in each of the three complementary intervals prove that
mode $n=1$ has zero, two, and zero right-half-plane roots, respectively, with
one nonreal conjugate pair throughout the middle interval.

All competing modes are excluded by one coefficient-sign argument.  Put
\[
 \xi_+=0.096765194397290/16=0.006047824649830625,
 \qquad t=\xi-\xi_+.
\]
For the characteristic polynomial of $\widehat J-\xi\diag(\widehat d)$, exact
expansion gives
\begin{equation}\label{eq:constrainedpositivecoefficients}
 \widehat\Delta_j(\xi_++t)
   =\sum_{r=0}^{j(j+1)/2}c_{jr}t^r,
 \qquad c_{jr}>0,
 \qquad 1\le j\le8,
\end{equation}
and its constant characteristic coefficient is a degree-nine polynomial in
$t$ with all ten coefficients strictly positive.  Hence the
Routh--Hurwitz criterion proves \eqref{eq:constrainedray} on the entire
unbounded ray $t\ge0$.

There is also a shorter sign proof sufficient for discrete mode exclusion.
Before shifting, $\widehat\Delta_1,\ldots,\widehat\Delta_6$ are
coefficientwise positive, while
\[
 \widehat\Delta_7(\xi)=\xi F_7(\xi),\qquad
 \widehat\Delta_8(\xi)=\xi^3F_8(\xi),\qquad
 \widehat a_9(\xi)=\xi^3G_6(\xi).
\]
The polynomial $G_6$ is coefficientwise positive.  In each $F_j$, only the
linear coefficient is negative; writing these pairs as $(f_1,f_2)$ and
$(g_1,g_2)$, exact arithmetic gives
$100f_1+f_2>0$ and $100g_1+g_2>0$.  Pairing the linear and quadratic terms
proves every Hurwitz condition positive for $\xi\ge1/100$.  At any $\mu$ in
\eqref{eq:constrainedmubox}, a Neumann
mode $n\ge2$ has
$\xi=\mu n^2/16\ge0.096765194397280/4>1/100$, so this elementary sign argument
excludes every competing mode without enumeration or a separate high-wave
estimate.  Finally, the same four quadratic resolvent pathways used below are
evaluated with 60-decimal outward-rounded interval arithmetic.  With unit
right-eigenvector normalization, write
\[
 \widehat c_s=M+T_2,\qquad
 \widehat c_c=M+S_2+T_0.
\]
The separate real-part enclosures are
\[
\begin{array}{c|cccc}
 &M&S_2&T_0&T_2\\ \hline
\text{lower}&-0.000604983&-0.000378914&-0.000411659&-0.001563739\\
\text{upper}&-0.000604794&-0.000378876&-0.000410720&-0.001563594
\end{array}
\]
so every pathway is negative individually: supercriticality does not result
from cancellation of large terms.  Moreover,
$\Rea(T_2-S_2-T_0)\in(-0.0007742,-0.0007730)$ transparently gives
$\Rea\widehat c_s<\Rea\widehat c_c$.  These enclosures give
\eqref{eq:constrainedl1}--\eqref{eq:constrainedO2}.  The fixed-mass parabolic
Hopf argument applies verbatim because $\widehat d_i>0$, completing the theorem.
All assertions are executed by \path{constrained_point_certificate.py}.

\section{Nonlinear Hopf reduction and stability}\label{sec:normalform}

\subsection{Parabolic Hopf theorem on the mass manifold}

Let $Z\in\R^{9\times3}$ have as columns the three conservation covectors corresponding to \eqref{eq:MK}--\eqref{eq:MS}.  On the real Hilbert space
\begin{equation}\label{eq:XM}
 X_{\cM}=\left\{u\in L^2(I;\R^9):
 \int_I Z^Tu(x)\,dx=0\right\},
\end{equation}
consider
\begin{equation}\label{eq:operator-domain}
 \cL(\sigma)u=Ju+\mu_0\Diff(\sigma)u_{xx},
 \qquad
 D(\cL)=H_N^2(I;\R^9)\cap X_{\cM},
\end{equation}
where $H_N^2$ denotes the $H^2$ functions satisfying the Neumann trace conditions.  Writing $u=c-c^*$, the PDE on the fixed-mass manifold becomes
\begin{equation}\label{eq:semilinear}
 u_t=\gamma\left[\cL(\sigma)u+\frac12B(u,u)\right].
\end{equation}
Here $B=D^2 f(c^*)$ is constant because only association reactions are
bimolecular.  We use reaction time $s=\gamma t$ throughout the reduction.

\begin{proposition}[Verification of the parabolic Hopf hypotheses]\label{prop:pdehopf}
For $\sigma$ near $\sigma_H$, the operator $\cL(\sigma)$ on $X_{\cM}$ is sectorial with compact resolvent, the fixed-mass space is invariant under \eqref{eq:semilinear}, and the nonlinear map is smooth from the fractional domain $H^1(I;\R^9)\cap X_{\cM}$ to $X_{\cM}$.  At $\sigma_H$, the restricted spectrum contains exactly the simple pair $\pm i\omega_H$ on the imaginary axis, with no zero eigenvalue and no higher harmonic resonance.  The pair crosses transversally.  Consequently, \eqref{eq:semilinear} has a two-dimensional local center manifold and a smooth local family of periodic solutions.
\end{proposition}

\begin{proof}
Since $Z^TN=0$, the reaction term lies pointwise in
$\cS=\ker Z^T=\operatorname{im}N$.  The integral of the diffusion term
vanishes by the Neumann conditions.  Thus only the constant Fourier
coefficient is constrained, to $\cS$, and all other coefficients range
over $\R^9$.  In this decomposition the positive diagonal diffusivities
give a sectorial Neumann generator on $X_{\cM}$ with dense domain
\eqref{eq:operator-domain}.  Its shifted half-power domain is
$H^1\cap X_{\cM}$ by the cosine expansion.  The bounded perturbation $J$
preserves sectoriality and the compact embedding $H^2\hookrightarrow L^2$
gives compact resolvent.  The quadratic term is smooth from $H^1\cap X_{\cM}$
to $X_{\cM}$ by $H^1(I)\hookrightarrow L^\infty(I)$.  On the common
operator domain the whole field is polynomial in $(u,\sigma)$.

The modal proof in Section~\ref{sec:linearproof} leaves only
$\pm i\omega_H$ on the imaginary axis, so $im\omega_H$ is in the resolvent
for every integer $m\ne\pm1$, including zero.  With the compact analytic
semigroup and \eqref{eq:crossingformula}, this verifies the hypotheses of
Kielh{\"o}fer~\cite[Theorem~I.8.2]{Kielhofer2012}.  The periodic reduction is smooth
to every finite order here because its defining map on the periodic
H\"older spaces is polynomial.  Reversing the signed amplitude shifts
time by half a period, so the frequency and bifurcation parameter are even.

For the dynamical reduction, the complementary spectrum has a strict
gap, uniform for nearby parameters, by the high-mode estimate and
continuity of the finite blocks.  Indeed, for mode $n$ the real parts
are bounded above by $\norm J_2-\mu_0(n/4)^2\min_i d_i(\sigma)$, which
tends uniformly to $-\infty$.  Thus the sectorial invariant-manifold
construction of Henry~\cite[Theorems~6.1.2 and~6.1.7, Corollary~6.1.5]{Henry1981} gives a locally
attracting graph over the critical pair.  For any fixed finite order of
smoothness needed below, one can shrink the parameter interval and the
cutoff radius so that the growth rate on the critical block times this
order lies below the stable gap and the cut-off quadratic term has
arbitrarily small Lipschitz constant.  The same construction on the
circle uses both critical Fourier modes and a symmetry-invariant cutoff.
\end{proof}

Conservation laws create three zero eigenvalues in the unrestricted homogeneous problem, but they are absent on $X_{\cM}$.  The quadratic forcing $B(q,\bar q)$ lies in the stoichiometric subspace, so the inverse of $J$ appearing below is unambiguously taken on that six-dimensional subspace.

\subsection{Normal-form coefficient}

Use the orthonormal Neumann basis on $I=(0,L)$ with $L=4\pi$,
\begin{equation}\label{eq:orthobasis}
 \varphi_0=L^{-1/2},\qquad
 \varphi_n=(2/L)^{1/2}\cos(n\pi x/L),\quad n\ge1.
\end{equation}
The critical function is $\varphi_4=(2/L)^{1/2}\cos x$ and
\begin{equation}\label{eq:phisquare}
 \varphi_4^2=L^{-1/2}\varphi_0+(2L)^{-1/2}\varphi_8.
\end{equation}
Let
\begin{equation}\label{eq:A2}
 A_{\rm harm}=A_8(\sigma_H)=J-4\mu_0\Diff(\sigma_H),
\end{equation}
the matrix for the second spatial harmonic $\cos 2x$.  In general
$A_{\rm harm}$ is evaluated at twice the critical wave number, so it
corresponds to mode $2$ for the two mode-$1$ examples.
Put $\Phi=q\varphi_4$.  Write the center manifold at onset as
\[
 u=z\Phi+\bar z\bar\Phi+|z|^2h_{11}
 +\tfrac12(z^2h_{20}+\bar z^2\bar h_{20})+O(|z|^3).
\]
By \eqref{eq:phisquare} the quadratic forcing has no critical component.
Equating the constant and second temporal harmonics gives
\begin{align}
h_{11}={}&-L^{-1/2}J_{\cS}^{-1}B(q,\bar q)\,\varphi_0
 -(2L)^{-1/2}A_{\rm harm}^{-1}B(q,\bar q)\,\varphi_8,
\label{eq:h11}\\
h_{20}={}&L^{-1/2}(2i\omega_HI-J)^{-1}B(q,q)\,\varphi_0\notag\\
&+(2L)^{-1/2}(2i\omega_HI-A_{\rm harm})^{-1}B(q,q)\,\varphi_8.
\label{eq:h20}
\end{align}
Here $J_{\cS}^{-1}$ denotes inversion on the stoichiometric subspace.  Projecting
$B(\bar\Phi,h_{20})+2B(\Phi,h_{11})$ back onto $\varphi_4$ uses
\begin{equation}\label{eq:projectionfactors}
 \langle\varphi_4,\varphi_4\varphi_0\rangle=L^{-1/2},
 \qquad
 \langle\varphi_4,\varphi_4\varphi_8\rangle=(2L)^{-1/2},
\end{equation}
and gives
\begin{align}
G_{21}={}&-\frac{2}{L}B\!\left(q,J_{\cS}^{-1}B(q,\bar q)\right)
          -\frac{1}{L}B\!\left(q,A_{\rm harm}^{-1}B(q,\bar q)\right)\notag\\
&+\frac{1}{L}B\!\left(\bar q,(2i\omega_HI-J)^{-1}B(q,q)\right)\notag\\
&+\frac{1}{2L}B\!\left(\bar q,(2i\omega_HI-A_{\rm harm})^{-1}B(q,q)\right).
\label{eq:G21}
\end{align}
Thus every spatial normalization factor in \eqref{eq:G21} is explicit.  There is no trilinear contribution because the reaction field is quadratic.

The first Lyapunov coefficient is
\begin{equation}\label{eq:l1}
 \ell_1=\frac{1}{2\omega_H}\Rea\left(p^TG_{21}\right).
\end{equation}
Its numerical value depends on the amplitude normalization of $q$, but its sign does not.  With $\norm{q}_2=1$ and $p^Tq=1$, an 80-digit diagnostic gives
\begin{equation}\label{eq:l1point}
 \ell_1\approx-1.29804334870526\times10^{-4}.
\end{equation}
With the interval solver's normalization $q_K=1$, outward-rounded arithmetic gives
\begin{equation}\label{eq:l1interval}
 -14.57253268578<\ell_1<-14.57128051418.
\end{equation}
The scaling changes the magnitude by a positive factor only.  The interval \eqref{eq:l1interval} proves $\ell_1<0$.

On the periodic circle, write the amplitudes in
$L^{-1/2}qe^{ix}$ and $L^{-1/2}qe^{-ix}$ as $A$ and $B$, where $L=4\pi$.
For the balanced and equal-substrate points the critical wave number is
$1/4$, so use $L^{-1/2}qe^{\pm ix/4}$ on the circle of circumference $8\pi$.
The spatial factors then have squared norm two.  For a circle of
circumference $P$, the dual spatial projection onto
$L^{-1/2}e^{ikx}$ is $(\sqrt L/P)\int_0^P e^{-ikx}(\cdot)\,dx$.
Thus each resonant cubic product contributes the spatial factor $1/L$
in both geometries.  A circle of circumference $4\pi$ would not admit
the critical wave number $1/4$.
The four terms in \eqref{eq:G21} split into the travelling self-coupling
\begin{align}
c_s={}&p^T\left[-\frac1L B\!\left(q,J_{\cS}^{-1}B(q,\bar q)\right)
+\frac1{2L}B\!\left(\bar q,(2i\omega_HI-A_{\rm harm})^{-1}B(q,q)\right)\right],
\label{eq:O2self}
\end{align}
and the counterpropagating cross-coupling
\begin{align}
c_c={}&p^T\left[-\frac1L B\!\left(q,J_{\cS}^{-1}B(q,\bar q)\right)
-\frac1L B\!\left(q,A_{\rm harm}^{-1}B(q,\bar q)\right)\right.\notag\\
&\left.\hspace{4.9em}+\frac1L B\!\left(\bar q,(2i\omega_HI-J)^{-1}B(q,q)\right)\right].
\label{eq:O2cross}
\end{align}
Their sum is $p^TG_{21}$.  On the reflection-fixed subspace,
$A=B=z/\sqrt{2}$ gives the leading profile $zq\varphi_4$ and its
conjugate at the wide-interval point, with $\varphi_1$ replacing
$\varphi_4$ at the two other points.  The Neumann cubic coefficient is
$(c_s+c_c)/2$.  For $\norm q_2=1$ and $p^Tq=1$, the point diagnostics are
\begin{equation}\label{eq:O2point}
 \Rea c_s\approx-6.67730776386\times10^{-9},\qquad
 \Rea c_c\approx-2.24525574481\times10^{-9}.
\end{equation}
With the fixed eigenvector scaling of the interval solver, outward-rounded arithmetic gives
\begin{align}
-7.49620135551\times10^{-4}&<\Rea c_s<-7.49576407790\times10^{-4},\notag\\
-2.52074827281\times10^{-4}&<\Rea c_c<-2.52032482218\times10^{-4}.
\label{eq:O2interval}
\end{align}
Both intervals are negative and the first lies strictly below the second,
proving \eqref{eq:O2ordering}.  The radial standing perturbation is controlled
by $\Rea(c_s+c_c)<0$, while the amplitude-asymmetry direction is proportional
to $\Rea(c_s-c_c)<0$.  A travelling branch has transverse growth proportional
to $1-\Rea c_c/\Rea c_s>0$.  The $O(2)$-equivariant Hopf classification of
Golubitsky et~al.~\cite[Chapter~XVII]{GolubitskyStewartSchaeffer1988}, in which exactly this sign
ordering separates stable standing from stable travelling branches, therefore
gives Corollary~\ref{cor:O2}; see also Golubitsky and Stewart~\cite{GolubitskyStewart2002}.  The
remaining Fourier modes are stable by the Neumann certificate.  Indeed,
on the circle of length $4\pi$ the admissible wave numbers $m/2$ correspond
to Neumann indices $2|m|$, while on the circle of length $8\pi$ the indices
are $|m|$.

For the Neumann problem, the critical coordinate $z$ has normal form
\begin{equation}\label{eq:amplitude}
 \dot z=\left[\lambda'(\sigma_H)\tau+i\omega_H+O(\tau^2)\right]z
 +\tfrac12 p^TG_{21} z|z|^2+O(|z|^4+|\tau||z|^2),
\end{equation}
with $\tau=\sigma-\sigma_H$ and $\Rea\lambda'(\sigma_H)>0$.  Returning to $t$ multiplies
the entire right-hand side by $\gamma$.  Since
$|z|=\sqrt{L/2}\,|a|+O(a^2)$ in \eqref{eq:stripeexpansion},
the radial equation yields
$\kappa=-L\Rea(p^TG_{21})/(4\Rea\lambda'(\sigma_H))>0$ in \eqref{eq:sigmabranch}.
The negative real cubic makes the branch radially attracting.
Attraction in the complementary directions transfers orbital asymptotic
stability to the full fixed-mass problem.  Positivity follows by
$H^1$ closeness to $c^*>0$.

\section{A stable stripe at finite amplitude}\label{term:section}

Does a stable wave exist at a prescribed distance from the
wide-interval crossing? The local Hopf theorem gives no explicit
radius. We construct a wave at displacement $1/100$.
Section~\ref{bridge:section} then connects it to the local family.

\begin{theorem}[Finite-amplitude standing stripe]\label{thm:terminal-stripe}
For the data of Theorem~\ref{thm:hopf} at $\sigma=\sigma_H+1/100$,
\eqref{eq:pde} admits a strictly positive classical standing stripe,
locally exponentially orbitally stable in $H^1$ on the prescribed
three-mass leaf on $(0,4\pi)$. Write $c=c^*+u$ and
\[
 u=\sum_{j\ge0,\,m\in\mathbb Z}u_{jm}\cos(jx)e^{im\theta},
 \qquad \theta=\Omega s
\]
where $s$ denotes the physical time $t$ of \eqref{eq:pde} in this
section. Only $j+m$ even occurs. In a suitable phase
$\Rea(u_{11})_{S_0}>2.51$ and the primitive period $2\pi/\Omega$
lies between $5.97032$ and $5.97034$. For the explicit deviation
polynomial $U$ and frequency $\omega$ specified below,
\begin{equation}\label{term:aligned}
 \sum_{i,j,m}|(u_{jm}-U_{jm})_i|<3.70\,10^{-17},
 \qquad |\Omega-\omega|<1.7\,10^{-33}.
\end{equation}
\end{theorem}

\paragraph{Proof strategy.}
Time translation prevents contraction along a periodic orbit. We
therefore follow a moving section transverse to an approximate orbit
$U$. A periodic quadratic form measures distance on this section.
We first prove dissipation for a whole neighbourhood of $U$, allowing
uncertainty in the state, tangent and frequency. The small residual
of $U$ then forces the flow inwards on the boundary of a tube.
A compact half-period return gives an exact orbit inside the tube.
Smoothing places that orbit in the neighbourhood where dissipation
was proved. This last step gives stability even against modes excluded
by the symmetry used to find the orbit.

\subsection{Mass constraints and symmetry}

Write $F$ for the right side of \eqref{eq:pde} in deviation coordinates,
$D=\gamma\mu_0\Diff(\sigma)$, and
$F(h)=D h_{xx}+\gamma Jh+Q(h,h)$ with $Q$ the quadratic reaction
term. Use ordinary cosine coefficients, with no factor in the constant
mode. In the homogeneous component use the six coordinates of the
first linearly independent columns of $N$, scanned in reaction order.
Denote this embedding by $E_0$ and its left inverse by $P_0$, obtained
by inverting the lexicographically first nonsingular six-row minor
after selecting those rows. Thus $E_0P_0N=N$. Our Hilbert norm is
the Euclidean coefficient norm with this replacement at mode zero.
In these coordinates $F$ includes embedding on input and projection
on output. A coefficient sum for a state always uses all nine physical
components, ordinary cosines and both signs of the temporal frequency.

In a fourfold profile only Neumann indices $n=4j$ occur. We call $j$
the shell. Such profiles extend evenly and $2\pi$-periodically in
space. Translation by $\pi$ there gives $G\cos(jx)=(-1)^j\cos(jx)$.
The half-period relation $u(\theta+\pi)=Gu(\theta)$ is exactly the
parity in the theorem.

The residual requires a much larger Fourier polynomial than the
construction of the metric. We use three polynomials of increasing
degrees $(j,|m|)$, specified in Appendix~\ref{app:finite-inputs}.
We construct the metrics at $U^0$ of degrees $(18,20)$, prove
dissipation near $U^1$ of degrees $(24,28)$ and trap the orbit near
$U$ of degrees $(96,124)$.
For the reference motion on the mass leaf, projecting the mean of
$U^1$ by $E_0P_0$ changes the coefficient sum by less than
$2\,10^{-17}$ and preserves the reduced tangent. The polynomial $U$
already satisfies the mean constraint. Existence will follow from
estimates on these prescribed inputs independently of how they were
found.

\subsection{Transverse dissipation on the full interval}

For a fourfold profile $V$ of frequency $\nu$ put $v=\nu V_\theta$ in the
reduced coordinates. Multiplication by $V$ preserves the mode sets
$0\bmod4$, $2\bmod4$ and all odd indices taken together. In the first
block take $A=DF(V)-\eta vv^*$, with $\eta\simeq0.01900202$
specified in Appendix~\ref{app:finite-inputs}. In the other blocks
take $A=DF(V)$. The correction acts in the phase direction and
disappears from the energy identity whenever $\langle Pv,h\rangle=0$.
For a perturbation evolving by $A$, the rate of decrease of
$\langle h,Ph\rangle$ is the quadratic form of
\[
 \mathcal D(P,A,\nu)=-\nu P_\theta-A^*P-PA .
\]

\begin{lemma}[Dissipation in the three mode classes]\label{term:metric}
Assume the fourfold state, reduced physical-time tangent and frequency
differ from those of $U^1$ by at most
\[
 \begin{aligned}
 2\,10^{-11}&\ \text{in coefficient sum},\\
 5\,10^{-8}&\ \text{in phase-uniform Hilbert norm},\\
 10^{-8}&\ \text{in absolute value},
 \end{aligned}
\]
respectively. Each block has a fixed bounded coercive $2\pi$-periodic
metric $P(\theta)$ with $\mathcal D(P,A,\nu)\succeq qI$ on the
parabolic domain. The respective choices of $q$ are
$0.0023560$, $0.00003954$ and $0.00010137$. In the first block
\[
 7.56\,10^{-10}I\preceq P\preceq13200I,\qquad
 \|\nu P_\theta\|<16000 .
\]
There one can also use the stronger form bound
\begin{equation}\label{term:gradient}
 \langle h,\mathcal D h\rangle
 \ge 0.00235\|h\|^2+2\,10^{-5}Y^2,\qquad
 Y^2=\sum_{j>131}(j^2-131^2)\|h_j\|^2 .
\end{equation}
\end{lemma}

\begin{proof}
In each class we construct a metric on finitely many modes and use
diffusion to control the rest. The difficulty is the coupling across
the split. In the class containing the phase direction we need cross
terms in the metric itself. In the other two classes a block-diagonal
metric suffices. We work first with the archived dyadic coefficients
at $U^0$, then estimate the changes in profile and coefficients.

\paragraph{Finite matrices.}
For each temporal Fourier polynomial $H$ tested on a uniform grid of
spacing $d$, linear interpolation costs at most
$d^2\sum_k k^2\|H_k\|_F/8$ in operator norm. For two phase variables
the two costs add by successive interpolation. Node bounds use interval
trigonometric enclosures. In a numerical eigenbasis $Z$, a positive
Gershgorin lower bound for $Z^*HZ$, decreased by the evaluation and
matrix-product errors, is divided by $1+\|Z^*Z-I\|$ after verifying
$\|Z^*Z-I\|<1$. The numerical eigenvalues themselves are unnecessary.
All metric matrices use their symmetric parts.

\paragraph{Arithmetic model.}
The matrix tests here and the nodal tests in
Section~\ref{bridge:section} use IEEE binary64 round-to-nearest
with explicit error bounds. In a real dot product each input product
acquires a factor $\prod_l(1+\delta_l)$ along its path through
the sum, with $|\delta_l|\le u=2^{-53}$ in the normal range.
With at most $k$ roundings per path, the absolute error is bounded by
\[
 \frac{ku}{1-ku}\sum_i |x_i y_i|,\qquad ku<1.
\]
Thus any BLAS summation order within that count is admissible,
including correctly rounded fused multiply--adds, each counted
once. We assume no overflow, full precision and the stated
underflow allowances. The bounds also charge for Fourier
convolution, assembly and normalization. Appendix~\ref{app:finite-inputs}
gives the disk and transform estimates for continuation.

\paragraph{Finite dissipation bounds.}
The stored periodic metrics for $U^0$ on the initial finite blocks give
the following lower bounds on 512 phase cells. The first numerical
column for $P$ is after the invertible normalizing congruence, and
the last column bounds the original dissipation.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Full Neumann modes & Dimension & Normalized $P$ & $\mathcal D$\\
\midrule
$0,4,\ldots,316$ & 717 & $0.01391$ & $0.93347$\\
$2,6,\ldots,318$ & 720 & $0.10852$ & $0.85121$\\
$1,3,\ldots,319$ & 1440 & $0.03980$ & $0.25344$\\
\bottomrule
\end{tabular}
\end{center}
In the last two rows the base calculation uses the multiplying
profile only through shell 12. The displayed bounds include shells
13 through 18 and the parity projection. Indeed for a reaction with
column $b$, association constant $k$ and omitted reactant sums
$h_l,h_r$, the cost is at most
$2|\gamma k|(h_l+h_r)\sum_m\|P_m(I\otimes b)\|_F$.
This follows by compressing multiplication by a cosine, of norm at
most one on the equally normalized nonconstant modes. Summation gives
costs below $0.006307$ and $0.022855$ in the two rows.

\paragraph{Modes divisible by four.}
At a split write
\[
 A=\begin{pmatrix}A_C&B\\C&A_H\end{pmatrix},
 \qquad P=\begin{pmatrix}P_C&S\\S^*&P_H\end{pmatrix}.
\]
The two diagonal dissipation corrections are $-SC-C^*S^*$ and
$-B^*S-S^*B$. The upper off-diagonal block equals
\[
 -(\nu S_\theta+A_C^*S+P_CB+C^*P_H+SA_H).
\]
Its terms are added with signs before taking norms. If the corrected
diagonal floors are $a,b$ and the cross norm is at most $c$, a floor
$q<\min(a,b)$ follows from $(a-q)(b-q)>c^2$.

First add shells $80,\ldots,105$ with a periodic metric and a cross
term on shells $62,\ldots,79$ by $80,\ldots,105$. A 256-cell cover
gives metric lower bound $0.00957$, diagonal floors $0.46995065$ and
$0.53858017$, and cross norm below $0.11351764$. The certified
unrounded comparison gives dissipation above $0.3856747029770$.
For shells $j\ge106$ take $P_H=10^{-4}M$ with $M$ the recorded
diagonal species metric repeated on every shell. Replacing diffusion
by its value at shell 106 gives a translation-invariant reaction and
diffusion form compressed to the half-line. There is no reflected image
since $U^0$ has bandwidth 18. Zero extension and spatial Fourier
transformation reduce its lower bound to the species symbol at every
phase and spatial angle. A $128\times128$ cover gives norm decay
above $823.88824$ in the $M$ metric. Additional diffusion commutes
with $M$ and is favorable.

The second cross term has temporal degree 24, supported on shells
$62,\ldots,105$ by $106,\ldots,131$. Its off-diagonal residual
has degree at most 44 and support $44,\ldots,105$ by
$106,\ldots,149$. Thus 128 equispaced time values determine its
coefficients without aliasing. In coordinates given by the contractive
congruence $\diag(I,M^{-1/2})$, a 256-cell cover gives corrected
diagonal floors $0.0415271$ and $0.1086018$ and cross norm below
$0.000338628$. The full physical floor exceeds $0.0415254$.
The two joins include a cost below $2^{-50}$ for the finite metric's
transpose discrepancy.

Positivity of the resulting metric at phase zero is checked by
congruence. At any earlier phase integrate the energy identity forward
to phase zero. The terminal energy is nonnegative and the integral
of dissipation is strictly positive on nonzero initial data.
Below the constant tail level any minimizing eigenvector is supported
through shell 131. At a minimizing phase its fixed-vector Rayleigh
derivative vanishes. Testing the dissipation on that vector gives the
lower bound
\[
 \min\left\{10^{-4}\min_i M_{ii},
   \frac{0.0415254}{2\sup_\theta\|A_{\le131}\|}\right\},
 \qquad \sup_\theta\|A_{\le131}\|<2.74616\,10^7 ,
\]
where the subscript denotes compression. The recorded bounds give
the claimed coercivity. Fourier coefficient sums bound $P$ and its
derivative.

\paragraph{Modes congruent to two modulo four, and odd modes.}
Here use block-diagonal metrics with a diagonal tail $W^2$.
The signed energy coupling is $P_CB+C^*W^2$. For the split
$318/322$ in the second residue the generator couples only 18 modes
on each side. Bound the coupling on the columns of species $i$ by
$b_i$ by summing Fourier norms after addition. With $a=0.83$ and
the positive allocations $\lambda_i$ in the certificate summing to
one, Young's inequality costs $a$ on the finite side and
$b_i^2/(a\lambda_i W_{ii}^2)$ in the $i$th scaled tail coordinate.
After this subtraction a $128\times128$ symbol cover at the least
tail diffusion leaves a scaled floor of $88$. The physical floor
exceeds $7.039\,10^{-5}$.

For the odd modes split at $319/321$ with 36 modes in each interface
and replace $W$ by $7W/5$. A rational triangular congruence and
a $32\times32$ cover give a transformed tail floor of $17/20$.
In the same coordinates the signed coupling has norm at most $0.43$
at 1024 phase nodes, verified by upper bounds on the Frobenius norm
of the 32nd power of its Gram matrix. For any fixed unit test vectors
the corresponding scalar polynomial has degree at most 28. Parseval
bounds the supremum of its second derivative by
$(\sum_{|k|\le28}k^4)^{1/2}$ times its supremum. The chord error
estimate then gives a uniform coupling bound $0.435697$, whose
square is below $(1/4)(17/20)$. Accounting for the norm of the
tail coordinate change in the two-block test gives physical
dissipation above $0.0002580$.

\paragraph{Changing the profile.}
For a derivative term $b e_i^T$ multiplied by a scalar change $h$
in the other reactant, write $h_j=\sum_m|\widehat h_{jm}|$,
$z=(\sum_{j>0}h_j^2)^{1/2}$. The operator norms between the mean
and the positive modes of the zero residue have the entrywise bound
\[
 \begin{pmatrix}
 \|P_0b\|\|e_i^TE_0\|h_0&\|P_0b\|z/2\\
 \|b\|\|e_i^TE_0\|z&\|b\|\sum_j h_j
 \end{pmatrix}.
\]
The half is the constant coefficient in the square of a nonconstant
cosine. The lower right entry uses compressed multiplication in
$L^2$. Sum the matrices with absolute scaled rate weights and take
the Frobenius norm. This bounds the generator change from $U^0$
to $U^1$ by $1.216\,10^{-6}$ before the tangent correction, and
any further change by $9567$ times its coefficient sum (test each
unit species in the mean and off it). For a tangent change of norm
$t$ add $\eta(2\|v\|+t)t$. To obtain the dissipation cost multiply
the total by $2\sup\|P\|$ and add $|\Delta\nu|\sup\|P_\theta\|$.
For the other residues bound the metric times each reaction column
directly by the larger of the finite response and $\|W^2 b\|$ as
in the finite calculation. The resulting floors throughout the
three specified radii are $0.00240$, $0.00005169$, $0.00015960$.

\paragraph{Exact reaction and diffusion.}
Let $D_d$ be the dyadic diffusion and choose the largest
$\alpha\le1$ with $R_D=D-\alpha D_d\succeq0$ throughout
$\Sigma_H+1/100$. Endpoint comparison gives $\alpha>1-9.4\,10^{-16}$.
Subtract $\alpha$ times the dyadic inequality. Beyond the last
nondiagonal metric modes $524,318,319$, respectively, the extra
diffusion commutes with the metric and contributes a nonnegative
form. The remaining costs are bounded by
\[
 2\sup\|P\|\left[
 \|R_D\|(n_{\rm last}/4)^2+\delta_f+
 (1-\alpha)\eta\sup\|v\|^2\right]
 +(1-\alpha)|\nu|\sup\|P_\theta\| ,
\]
omitting the tangent term in the last two blocks. Here $\delta_f$
bounds the reaction derivative difference, exact minus $\alpha$
times dyadic. Use the larger of the physical and projected mean
Frobenius bounds for the linear difference. For each association
use the absolute rate difference times the column norm and the
two reactant coefficient sums increased by their radii, allowing
also the displacement of the equilibrium with the larger rate.
The chart factor $2\max(1,\|E_0\|_F)\max(1,\|P_0\|_F)$ covers
embedding, projection and cosine normalization. This gives the
three claimed floors for the original equations.

In the first block the same proof allows capping $j^2$ at $131^2$
in both diffusions, since the cross terms end there and the far
symbol uses only $j^2\ge106^2$. Restoring the excess exact diffusion
gives \eqref{term:gradient} by $2P_{ii}D_{ii}\ge2\,10^{-5}$ on this
diagonal tail. All form comparisons extend from finite vectors by
density.
\end{proof}

\subsection{Trapping the orbit and proving stability}

\begin{proof}[Proof of Theorem~\ref{thm:terminal-stripe}]
\emph{Accuracy of the reference orbit.}
Each part of each coefficient of $U$, and $\omega$, is a multiple of
$2^{-200}$. The record supplies an integer $b$ with consecutive grid
points $b/2^{200},(b+1)/2^{200}$ in $\Sigma_H$ giving opposite signs
$+,-$ of the eighth Hurwitz determinant for mode four. These points
bracket $\sigma_H$. The estimates below apply on this bracket shifted
by $1/100$.

Use reference time $t$ with phase $\omega t$, period $T=2\pi/\omega$,
$v=\dot U$, $d=v-F(U)$. Exact substitution uses Laurent images
$\pm j$ of weight $1/2$ for every positive cosine. Each of the four
quadratic products has support $|j|\le192$, $|m|\le248$. Multiplying
packed integer polynomials with stride the full output harmonic width
and radix greater than twice the largest possible absolute convolution
entry recovers every coefficient by balanced digits. Affinity in
$\sigma$ adds at most
$2^{-200}\gamma\mu_0\sum_{i,j,m}|d_i^{(1)}-1|j^2
(|\Rea U_{ijm}|+|\Ima U_{ijm}|)$ to the residual at the lower end.
The physical sum of absolute real and imaginary parts of $d$ is
$\epsilon<3.83\,10^{-50}$, and the reduced sum is below $2\,10^{-49}$.
The differences from the mean-projected $U^1$ in state, reduced
tangent, reduced acceleration and frequency are bounded respectively by
$7.66\,10^{-12}$, $1.74\,10^{-11}$, $1.90\,10^{-10}$ and
$1.41\,10^{-14}$, using the corresponding coefficient sums.
Thus Lemma~\ref{term:metric} applies at $U$.

\emph{Moving transverse section.}
To compare a nearby trajectory with $U$, let the reference clock
adjust so that their difference stays orthogonal to the tangent
in the metric $P$. We need the clock to run forwards and to remain
close enough to physical time to preserve dissipation.
Average the first metric with $G^*P(t+T/2)G$, writing $P(t)$ for
the metric evaluated in reference time. The form inequalities survive
by linearity and parity. With $\ell h=\langle Pv,h\rangle$ put
$\mathcal E=\langle h,Ph\rangle$. On the section $\ell h=0$ take
$\mathcal E\le R^2$, $R=10^{-38}$. Coercivity implies
$x=\|h\|\le r=4\,10^{-34}$. An exact trajectory $U(t)+h(t)$ in
physical time $s$ must satisfy
\[
 \dot h=aF(U+h)-v,\qquad
 a=\frac{ds}{dt}=\frac{\ell v-\dot\ell h}{\ell F(U+h)}.
\]
Both scalar forms exceed 26. The verification first convolves the
metric with the projected $U^1$ tangent. At that reference the two
cross terms start at shell 62, above the tangent support, and the
finite metric commutes with the glide. The averaged and original
duals therefore agree there. Bound the constant term of $\ell v$
from below and subtract the other Fourier moduli. For the adjoint
of multiplication, double the positive cosine coefficients of
the dual before physical integration. With $A_0=DF(U^1)$ evaluated
after mean projection, coefficient sums give at that reference
\[
\begin{aligned}
 \ell v&\ge26.31,& \|\ell\|&\le130,& \|\dot\ell\|&\le162,\\
 \|\ell A_0\|&\le154,& \|\dot\ell+\ell A_0\|&\le46,&
 |\ell Q(h,h)|&\le2639x^2.
\end{aligned}
\]
The last estimate pairs a bounded trigonometric polynomial with a
product in $L^1$. Transfer to $U$ uses the tangent, acceleration
and frequency bounds above, $\|\Delta\ell\|\le13200\|\Delta v\|$,
and adjoint norm at most $2.55\,10^6$ on duals supported through
shell 131 at the initial reference. The signed difference of the
two clock forms at $U$ is bounded by
$47x+2640x^2+131\|d\|_\infty$, where $\|d\|_\infty$ denotes the
phase-uniform reduced Hilbert norm. Hence
\[
 \max\{|a-1|,|a^{-1}-1|\}\le
 \kappa=2r+6\|d\|_\infty<9\,10^{-34}.
\]

The phase dyad drops out of the energy derivative on this section.
By \eqref{term:gradient},
\[
 a^{-1}\dot{\mathcal E}
 \le -0.00235x^2-2\,10^{-5}Y^2+
 (a^{-1}-1)\langle h,\dot P h\rangle
 +2\langle Ph,Q(h,h)-d\rangle .
\]
Split one reactant at shell 131 in the supremum norm, using
$\sum_{j>131}(j^2-131^2)^{-1}=(\sum_{k=1}^{262}1/k)/262$
and Cauchy--Schwarz, and take the other in $L^2$. Including the
chart factors gives $\|Q(h,h)\|\le70448x^2+929xY$.
On $\mathcal E=R^2$, $\|Ph\|\le115R$ and $R^2\le13200x^2$.
Using the weaker bounds $|a^{-1}-1|\le10^{-7}$,
$\|d\|_\infty\le10^{-10}R$ and $R\le10^{-11}$, the costs in units
of $x^2$ are at most
\[
 16000\,10^{-7}+230\cdot13200\,10^{-10}
 +230\cdot70448\,10^{-11}
 +\frac{2\cdot115^2\cdot929^2\,10^{-22}}{2\,10^{-5}}.
\]
The final term comes from Young's inequality with half the gradient
reserve. Thus $\dot{\mathcal E}\le
-a(0.00028425x^2+10^{-5}Y^2)<0$.

\emph{Compact return for the original PDE.}
Use the even $2\pi$-periodic spatial extension of the fourfold Neumann
subspace. In physical time $s$ solve $z_s=F(z)$ together with
$t_s=\ell F(z)/(\ell v-\dot\ell h)$, $h=z-U(t)$, starting on the slice.
The functional $\ell F(z)$ is locally Lipschitz in spatial $L^2$ because the
diffusion can be moved onto the finite spatial covector, and the
quadratic product maps $L^2\times L^2$ to $L^1$. Differentiation for
smooth solutions preserves the slice equation. The one-dimensional heat
semigroup maps $L^1$ into $L^2$ with short-time norm $O(s^{-1/4})$.
The mild integral equation is thus locally well posed and locally
Lipschitz in $L^2$, uniformly on bounded sets, and smooths at positive
times. The extended scalar equation is regular in a neighborhood of
the slices by the strict denominator bound. Approximation by interior
smooth slice data (truncate and correct the one finite smooth covector)
extends slice preservation and the boundary trapping argument to mild
data on the closed ball. The strict energy inequality prevents a first
outward crossing by an interior solution. Continuity gives invariance
also for boundary data. The bounded norm and clock guarantee continuation
until the first half-turn, with physical elapsed time bounded above and
away from zero.

The half-return is continuous by continuous dependence and strictly
positive phase speed. It is compact in $L^2$ because the forcing is
uniformly bounded in $L^1$ and the heat kernel from $L^1$ to $H^1$ has
integrable short-time singularity $O(s^{-3/4})$. Compose the half-return
with $G$. This maps the closed convex ball in the initial hyperplane into
itself since $U,v,P$ are glide-equivariant. Schauder's fixed point
theorem and uniqueness of the evolution give a glide-symmetric periodic
solution after two half-turns. Denote its physical period by $T_*$. The
frequency and amplitude estimates below exclude a time-independent return.

\emph{From spatial trapping to Fourier bounds.}
It remains to recover physical tangent and space--time coefficient
control from trapping in spatial $L^2$. On the periodic orbit put
$e(s)=z(s)-U(t(s))$. Use normalized Fourier Sobolev norms on the
even spatial circle. Then $\sup\|e\|_{L^2}\le5r$ and
\[
 e_s=D e_{xx}+J_f(U)e+Q(e,e)-d+(1-t_s)v .
\]
Here $J_f$ contains only the reaction derivative. For $0\le k\le2$,
its $H^k$ multiplier norm is below $10^6$ using the bound 67 for the
sum of the reference coefficients weighted by $(1+j)^2$ and the
quadratic column norm sum $\beta<4500$. The latter also gives
$\|Q(e,e)\|_{L^1}\le4500\|e\|_{L^2}^2$ and, for $k=1,2$,
$\|Q(e,e)\|_{H^k}\le36000\|e\|_{H^k}^2$. Indeed the Fourier
coefficient sum is bounded by $2\|e\|_{H^1}$, and
$\langle n+l\rangle^k\le2^{k-1}(\langle n\rangle^k+\langle l\rangle^k)$.
Both $v,\dot v$ have $H^2$ norm below 206 and $0.13<D_{ii}<83$.

Apply the mild identity on backward windows $\tau=10^{-5}$ of the
periodic solution. In one derivative the heat operator norm is bounded
by $1+(2\mathrm e\,0.13s)^{-1/2}$, below 1000 at $\tau$ and with
integral below $1/50$. From $L^1$ to $H^1$ its norm is bounded by
$20s^{-3/4}$ on this window (split at half time and sum the
one-dimensional Gaussian), with integral below 5. Write $b_0=5r$
and $\epsilon=\sum_{i,j,m}(|\Re d_{ijm}|+|\Im d_{ijm}|)$. A first uniform bound
in $H^1$ is
\[
 b_1=(1000+10^6/50)b_0+22500 b_0^2+
       \tau(206\kappa+193\epsilon).
\]
For $k=1,2$ obtain the successive bounds
\[
 b_{k+1}=1000b_k+
 (10^6 b_k+36000 b_k^2+206\kappa+193^k\epsilon)/50 .
\]
They give $b_1<4.3\,10^{-29}$, $b_2<9\,10^{-25}$,
$b_3<1.9\,10^{-20}$. This also gives pointwise positivity, since
$\|e\|_\infty\le2b_1$ and the global reference minimum from its
coefficient sum exceeds $0.00076$.

Put $\lambda=T/T_*$. Since $|t_s-1|\le\kappa$, also $|\lambda-1|\le\kappa$,
and $|t(s)-\lambda s|\le32\kappa$ over the full turn. Compare the state to
$U(\lambda s)$ in uniform phase $\theta=2\pi s/T_*$. The $H^1$ norm of
$F(z)-v(t)$ is at most $83b_3+10^6b_1+36000b_1^2+193\epsilon$.
Time alignment changes the tangent and the state by at most $206(32\kappa)$
each. The derivative of the aligned state error with respect to $\theta$
costs additionally $206\kappa$ and a factor at most two for division by
the orbital frequency. Parseval and Cauchy--Schwarz on the spatial and
temporal indices bound the unweighted species coefficient sum by 12
times the mixed $H^1_\theta H^1_x$ norm, since
$3\sum_{n\in\mathbb Z}(1+n^2)^{-1}<12$. Both Laurent images together
have the absolute sum of their nonconstant cosine coefficient.
Thus the aligned state differs from $U$ by less than
$3.70\,10^{-17}$ in coefficient sum, its reduced physical tangent
change below $6.16\,10^{-18}$ (the chart costs at most four), and its
frequency change below $1.7\,10^{-33}$. Adding the bounds on the
differences between $U$ and $U^1$ gives all three inequalities of
Lemma~\ref{term:metric}. The reference coefficient and frequency
give the stated amplitude and period bounds after these errors.
The nonzero first time harmonic ensures primitivity.

\emph{Stability under all fixed-mass perturbations.}
On this exact orbit $v_*=\Omega u_\theta$ solves the variational
equation. Subtracting $\eta v_*v_*^*$ leaves the induced evolution
modulo $\operatorname{span}(v_*)$ unchanged by variation of constants.
In every block the metric inequality gives exponential decay of
the modified flow by integration, so the original time-$T_*$ map
contracts exponentially under iteration on the quotient.
Positive-time smoothing transfers this decay to $H^1$.
A smooth local section transverse to $v_*$ has return derivative
conjugate to that quotient map. Some iterate is a contraction near
the fixed point by continuous differentiability of the parabolic
flow at positive times. Bounded evolution between returns gives
local exponential orbital stability on the full mass leaf.
\end{proof}

\section{Continuation at fixed masses}\label{bridge:section}

The preceding argument locates a stable stripe without following
the branch from onset. Could that stripe belong to a different
branch? To decide this we construct a continuous family and prove
local uniqueness at both ends.

\begin{theorem}[Connection of the two standing waves]\label{thm:stripe-connection}
For the wide-interval data of Theorem~\ref{thm:hopf} and every
$0<\tau=\sigma-\sigma_H\le h=1/100$ there is a positive classical
standing stripe on the original mass leaf. These solutions form
a continuous family from the local mode-four Hopf branch to the
orbit of Theorem~\ref{thm:terminal-stripe}, up to time translation.
Their represented periods are primitive. After scaling and fixing
the phase the family is regular through $\tau=0$ and unique in the
boxes defined below. Uniqueness outside these boxes remains undecided.
\end{theorem}

\paragraph{Two reductions.}
Only four association reactions contribute quadratic terms. Given
their four rate profiles, we can recover the nine concentrations by
linear solves, apart from the critical harmonic. This leaves a
closed equation for the four profiles and two scalars. At the Hopf
point the amplitude vanishes, so we solve instead for its square
divided by $\tau$. The resulting equations are regular at $\tau=0$.
One contraction estimate now covers the entire interval, including
the endpoint where we know the orbit independently.

\subsection{Eliminating concentrations and scaling the critical harmonic}

Write $u=c-c^*$ as a sum of $\cos(jx)e^{im\Omega t}$ on $(0,4\pi)$,
with $j\ge0$ integral, $m\in\Z$, $j+m$ even, and conjugate coefficients
at opposite time indices. This is the glide symmetry class of the
terminal solution. Spatial index one denotes Neumann mode four.
Require $u_{0m}\in\operatorname{im}N$ for each $m$. Use the sum
$\|\cdot\|_1$ of coefficient moduli including both time signs.
Cosine multiplication has nonnegative weights summing to one, so
scalar profiles form a Banach algebra.

Let $S$ contain $\gamma$ times columns $1,4,7,10$ of $N$, in that
order. Let $C(u,v)$ be the symmetric polarization of the corresponding
four quadratic rates, including their rate constants. Thus
$SC(u,u)=\gamma B(u,u)/2$. The mode equations are
\[
 M_{jm}u_{jm}=S C(u,u)_{jm},\qquad
 M_{jm}=im\Omega I-\gamma(J-\mu_0j^2\Diff(\sigma)).
\]
Write $L_{jm}$ for the inverse of $M_{jm}$, restricted at $j=0$
to the mass tangent space, and at $(1,\pm1)$ obtained by deleting
the $S_0$ row and column before inversion and restoring a zero row
and column afterwards. Existence of all these inverses in the
required rectangle is checked below. Set $T_{jm}=L_{jm}S$.
At $(1,1)$ suppress subscripts on $M,L$, let $e$ extract $S_0$, and put
\[
 v=(I-LM)e^T,\quad w=e(I-ML),\quad d=wMe^T.
\]
Then $ev=1$, $eL=0$, $Mv=d e^T$ and $wM=de$. Let $V$ consist of
$v$ at $(1,1)$ and its conjugate at $(1,-1)$. Write $q=v$ at onset.
In particular $M_{11}(0)q=0$, since the deleted block is invertible
and the original block is singular there.

Fix the phase by requiring $eu_{11}=a>0$. The fundamental harmonic
has odd time index. Its square excites only even harmonics at order
$a^2$, and their interaction with the fundamental first contributes
to the odd rates at order $a^3$. We therefore divide the even and
odd parts of $C(u,u)$ by $a^2$ and $a^3$ respectively, calling the
results $E$ and $O$. In the unknown $z=(E,O,R,\nu)$ the two real
scalars $R>0$ and $\nu$ describe the amplitude and frequency.
In this section $s$ denotes the squared amplitude.
\[
 \Omega=\Omega_H+\tau\nu,\qquad s=\tau R,\quad a=\sqrt{s},
 \quad X=V+sTO,\quad Y=TE,\quad u=aX+sY.
\]
Define the residual $\mathcal F$ by
\begin{equation}\label{bridge:residual}
 \begin{aligned}
 \mathcal F_E&=E-C(X,X)-sC(Y,Y),\\
 \mathcal F_O&=O-2C(X,Y),\\
 \mathcal F_b&=w\big[(\gamma\mu_0(\Diff(1)-I)+i\nu I)q-RSO_{11}\big].
 \end{aligned}
\end{equation}
The last entry is a pair of real coordinates. For $\tau>0$ it
equals $d/\tau-RwSO_{11}$, by subtracting the onset equation for
$q$. The first two equations yield $C(u,u)=sE+a^3O$ by parity.
All mode equations then hold except possibly the deleted pair,
which hold precisely when $ad=a^3wSO_{11}$. Conversely any solution
in this class with $eu_{11}\ne0$ can be phased to make $eu_{11}=a>0$,
giving $R=a^2/\tau$ and the two rate sequences by division of the
even and odd parts by $s$ and $a^3$. The nonzero fundamental rules
out a repeated period.

At $\tau=0$ the first two equations successively fix
$E_0=C(V,V)$ and $O_0=2C(V,TE_0)$. Simplicity gives $wq\ne0$
and $p^T=w/(wq)$ is the normalized left eigenvector. The last equation
divided by $wq$ is
\[
 i\nu-\gamma\lambda'(\sigma_H)=R c_3,\qquad
 c_3=p^T S(O_0)_{11}.
\]
Indeed $TE_0$ is the mean and second-harmonic response and its
product with $V$ gives the resonant cubic. In the orthonormal
normalization of Section~\ref{sec:normalform} the amplitude is
$\sqrt{|I|/2}\,a$, giving $c_3=\gamma |I|p^TG_{21}/4$ with the
present eigenvectors. Thus $\Rea c_3<0$ and
$R_0=-\gamma\Rea\lambda'(\sigma_H)/\Rea c_3>0$ is uniquely determined.
The derivative in $z$ is triangular there, with identity sequence
blocks and independent last columns $-c_3,i$ after division.

\subsection{A uniform contraction along the periodic branch}

We approximate the scaled solution by a polynomial $z_c(\tau)$.
The aim is to enclose a unique zero near this polynomial for every
$\tau$, including the points between the interpolation nodes.
The rate profiles and the two scalars have very different sizes.
We keep separate error bounds for the four components and use a
weighted sum for the contraction. With an amplitude bound $A=2.55$,
rate weights $P=(1,180,60,4)^T$ and scalar weight $\beta=10^{-5}$, put
\[
 \|b\|_P=\sum_\ell P_\ell\|b_\ell\|_1,\qquad
 \mathcal N(z)=(\|E\|_P,\|O\|_P,|R|,|\nu|),\qquad
 \|z\|_\beta=(1,A,\beta,\beta)\cdot\mathcal N(z).
\]
For residuals the last coordinates are real and imaginary parts.
Component inequalities below are entrywise. With
\[
 r=10^{-12},\quad G=(100,60,5\cdot10^8,2\cdot10^6),\qquad
 \mathcal B=\{z:\mathcal N(z)\le G\},
\]
we use the boxes $z_c(\tau)+r\mathcal B$. Put $\xi=200\tau-1$ and
write $\mathsf T_k$ for the Chebyshev polynomials of the first kind.
Let $z_i$ be the approximate solutions at $\tau_i=i/1000$ for
$0\le i\le10$. The center interpolates the two endpoints exactly.
Its nine correction coefficients $b_k$ and the $z_i$ are the dyadic
data specified in Appendix~\ref{app:finite-inputs}. Thus
\[
 z_c=\tfrac12(1-\xi)z_0+\tfrac12(1+\xi)z_{10}
         +(1-\xi^2)\sum_{k=0}^8 b_k\mathsf T_k(\xi).
\]

\begin{lemma}[Uniform residual and derivative bounds]\label{bridge:estimates}
On $0\le\tau\le h$ there are continuous bounded real-linear maps
$H(\tau)$ equal to the identity except on 146 real input coordinates,
such that
\[
 \begin{aligned}
 \mathcal N(Hv)&\le G\|v\|_\beta,&
 \|\mathcal F(\tau,z_c)\|_\beta&<4.91\cdot10^{-14},\\
 \sup_{z\in z_c+r\mathcal B}
 \|I-D_z\mathcal F(\tau,z)H\|_\beta&\le0.897475 .
 \end{aligned}
\]
The entire box has $R>0$ and all multipliers used in
\eqref{bridge:residual} are well defined there.
\end{lemma}

\paragraph{Why these estimates suffice.}
For fixed $\tau$, set $z=z_c+Hv$ and iterate
$v\mapsto v-\mathcal F(\tau,z_c+Hv)$ on the closed ball
$\|v\|_\beta\le r$. The first bound keeps $z$ in the box. The
derivative bound makes the map a contraction, and its image lies
strictly inside the ball since
\[
 4.91\cdot10^{-14}+0.897475r<r .
\]
The product
$D_z\mathcal F\,H$ is invertible by a Neumann series. Thus $H$
is injective and hence invertible by its triangular form with a
finite square diagonal block and complementary identity. This also
proves regularity. If two zeros belonged to the box, averaging the
derivative along their segment and multiplying by $H$ would still
give an invertible product, forcing equality. Continuity follows
from the uniform contraction and continuity of its data.

\subsection{Proof of the uniform bounds}

\begin{proof}[Proof of Lemma~\ref{bridge:estimates}]
We split the inputs according to whether the corresponding column
of $H$ can remain unchanged. Step~1 estimates the omitted columns
throughout each box, conditional on profile bounds. Steps~2 and~3
verify these bounds directly from the approximate branch and the
box radii, without assuming that a zero exists. For the remaining
146 real inputs, step~4 tests a right inverse at eleven nodes.
Step~5 controls its interpolation error along the center curve.
The second derivative estimate of step~3 then extends this control
across each box.

\paragraph{1. Which inputs require an approximate inverse?}
We first derive a column test under bounds on the profiles that
will be verified in step~3.
Use the rectangle
$0.69485\le\sigma\le0.70488$, $1.03\le\Omega\le1.055$.
For $a\le A$ impose the bounds
\[
 A\|X_i\|_1+A^2\|Y_i\|_1\le B_i,\qquad
 (B_{S_0},B_K,B_{S_1},B_{S_2},B_F)=(7.30,0.0222,0.385,0.168,1.94).
\]
Put zero on the four unused species in $B$ and set $g y=2P^TC(B,y)$.
For fixed scalars the derivative of the nonlinear rate terms per
unit weighted input in column $(j,m,\ell)$ is bounded by
$(g|T_{jm}|)_\ell/P_\ell$. Indeed the factors multiplying
$T\delta E$ and $T\delta O$, after accounting for the extra odd
weight on output and input, are bounded by
$s\|Y_i\|_1+A\|X_i\|_1$ and $s\|Y_i\|_1+(s/A)\|X_i\|_1$ respectively.

For $j\ge700$ or $|m|\ge60000$ the diagonal before subtracting
$\gamma J$ has modulus at least $60000$, since
$\min_i\gamma\mu_0 d_i>0.13$. Exact row sums give
$\|\gamma J\|_\infty<31581$ and $g\mathbf1<0.609$. Hence the ratio
is at most $0.609\cdot30000/(60000-31581)<0.644$. This argument
also gives $L_{jm}=O((j^2+|m|)^{-1})$ at infinity. Differentiating
an inverse inserts at most one factor of order $j^2+|m|$ between
two inverses, giving the same decay for derivatives. Thus the
equation is smooth locally in the coefficient space. At any zero
the reconstructed state gains the weight $1+j^2+|m|$ relative to
the rates. Iteration, using the convolution inequality for powers
of this weight, gives classical solutions.

For the remaining nonnegative indices use successive integer
intervals starting at zero, singletons up to $j<14$, $m<42$,
then $[j,j+\lfloor j/5\rfloor]$, $[m,m+\lfloor2m/5\rfloor]$ until
the next starts reach the cutoffs. Removing singleton pairs of
wrong parity and $(0,0),(1,1)$ leaves 1944 rectangles. For each
symbol $D$ with midpoint $D_c$ and diagonal corner radii $d_i^*$,
the integer comparisons for a dyadic test inverse $Z$ are
\[
 W\ge |I-ZD_c|+|Z|\diag(d_i^*),\qquad
 U_*>|ZB_*|+WU_*,\quad U_*>0.
\]
Here $B_*$ denotes the required right sides. Each column of $U_*$
gives a contracting weighted maximum norm for $W$, hence
$|D^{-1}B_*-ZB_*|\le WU_*$. Moduli of integer numerators are
bounded by integer square root rounded upwards. For the column
test use $B_*=S$ and $2^{-68}$ test matrices. Retain all rate columns
at $(0,0),(1,\pm1)$ and every column whose ratio bound from $U_*$
is at least $0.9$, with conjugates. All such additional rectangles
are singletons. The four rates contribute $97,35,3,9$ real
coordinates respectively. On every omitted column the ratio
is at most $0.897475$. Let $\Pi$ retain these
144 coordinates and both scalars. The last row of
\eqref{bridge:residual} has zero derivative on complementary inputs.

To control the variation of the profiles we also need bounds on
the inverses themselves. Use $2^{-120}$ test matrices with
right sides $[I\ S]$, including the two exceptional blocks with
their prescribed restrictions. For the mean take a basis $U_0$ of
pivot columns of $N$ and the left inverse $P_0$ from its first
invertible six-row minor in lexicographic order. Use
$U_0(P_0 M_{0m}U_0)^{-1}P_0$, equal for $m\ne0$ to
$M_{0m}^{-1}U_0P_0$. Obtain $v,w$ by the deleted solve and its
transpose with first entry fixed at one. For a test row $w_c$ with
this entry, use $wS=w_cS-w_c M T_{11}$ to retain cancellation.
In the exterior, an entrywise bound for $|mL_{jm}|$ follows by
comparison with a positive supersolution of
\[
 U_*>\max(I,|U_0P_0|)/1.03+|\gamma J|U_*/60000.
\]
The other exterior bounds follow from the same diagonal estimate
using also the lower bound $1.03|m|$.

\paragraph{2. The residual along the approximate branch.}
The degrees of the rate profiles are fixed, but recovering $X,Y$
requires solving linear systems whose coefficients vary with $\xi$.
We approximate each solution by a polynomial and bound the error
using an inverse estimate uniform in $\xi$. We check the power coefficients of $z_c$
on the grid $1/U_\star$ with $U_\star=2^{180}$. For a polynomial use the
absolute sum of coefficients, summing both real coordinates for
complex quantities. For the residual convert first to Chebyshev
coefficients using $x^k=2^{-k}\sum_l\binom{k}{l}\mathsf T_{|k-2l|}(x)$.

Realify each block with $j\le20$, $|m|\le32$, replacing the
fundamental first equation by the prescribed coordinate and
adding $I-U_0P_0$ at the mean. This last change forces the
complement to vanish for tangent right sides because $J$ takes
values in the tangent space. The rounded symbol
$D(\xi)=\sum_{k=0}^{11}D_k\xi^k$ has error sum per entry below
$2^{-140}$. Indeed the onset parameter is isolated by opposite
eighth Hurwitz determinant signs on a $2^{-200}$ cell in
$\Sigma_H$. For the unscaled characteristic coefficients and
leading Hurwitz determinants, rational interval evaluation of
$\Omega_H^2=\gamma^2 a_9\Delta_6/\Delta_7$ and integer square
root give both onset constants within $2^{-160}$. Their multipliers
are bounded by $400\cdot117$ and $32$, with further rounding
below $2000/U_\star$.

For a proposed inverse $Z$ at $\xi=0$ set
\[
 W=|I-ZD_0|+|Z|
 \left(\sum_{k>0}|D_k|+2^{-140}\mathbf1\mathbf1^T\right),
 \qquad D_0=D(0).
\]
A positive vector $y$ with $y^T(I-W)\ge\mathbf1^T$ and
$y^T|Z|<10^5\mathbf1^T$ certifies a column norm bound $10^5$
for the true inverse by geometric summation. For a degree-28
solution proposal $P_*$ with rounded forcing $f_*$, the error is
at most
\[
 10^5\big(\|f_*-DP_*\|_{\rm coeff}
    +18\cdot2^{-140}\|P_*\|_{\rm coeff}
    +\text{forcing error}\big).
\]
The product includes degrees above 28. For $X+Y$ the forcing is
$sSO$ or $SE$ with the prescribed fundamental entry one. Rounding
costs at most $300000/U_\star$ over the $22\cdot221\cdot18$ real
entries. The error sum over nonnegative time indices is
$e_*<10^{-24}$ and the proposal has coefficient sum below three.

Write $g_*$ for the bracket in $\mathcal F_b$ and recover $q$ by
evaluation at $\xi=-1$. The error in $g_*$ is at most
$e_g=122 e_*+1000/U_\star$ from the diagonal slope bound $117$ and
$|\nu_c|<2.14$. Compute $wg_*=eg_*-eMLg_*$ by a second degree-28
solve with prescribed zero. Its proposal has coefficient sum below
one and the two real output rows of $eM$ have joint column norm
below $40000$. If $e_v$ is the linear solve error for the rounded
forcing, add $e_g+40000(e_v+10^5e_g)+18\cdot2^{-140}$ to the
Chebyshev bound of this subtraction. The unweighted result is
below $3\cdot10^{-12}$.

We compute the products of the dyadic polynomials exactly by the
convolutions in Appendix~\ref{app:finite-inputs}. We include every
output through $j,|m|\le40$ before
subtracting rates and summing Chebyshev bounds. Each product error
is at most $21\cdot 2e_*$ since both signed sums are below ten.
We add this error with factors $3$ for the odd weight,
$7$ for $s_c$, and the rate weights, checking each association
constant is below one. This gives a rate norm below $4.9\cdot10^{-14}$,
hence the stated defect including the weighted last row.

\paragraph{3. Variation across each box.}
The same polynomial bounds, with moduli rounded up by integer square
roots for profile coefficients and $2A^2 e_*$ added per reactant,
give
\[
 \begin{gathered}
 \|E_c\|_P\le0.0015,\quad \|O_c\|_P\le0.00015,\\
 600\le R_c\le681,\quad \tau R_c\le6.4,\quad
 1.031\le\Omega_c\le1.054,\\
 A\|X_{c,i}\|_1+A^2\|Y_{c,i}\|_1\le0.995 B_i
 \qquad (B_i>0).
 \end{gathered}
\]
For $R_c=\sum r_i\xi^i$ the checked inequalities
$r_0>\sum_{i>0}(1+2i)|r_i|$ and $R_c(1)<640$ give the correlated
bound on $\tau R_c$ by monotonicity. Over the boxes the frequency
changes by at most $2\cdot10^{-8}$ and $s\le6.400005<A^2$.

The next two estimates justify the profile bounds in step~1 and
control the change in the derivative from the center of a box.
For $u_1,u_2\in\mathcal B$ we obtain throughout the boxes
\[
 \max_{B_i>0}\frac{A\|X_i\|_1+A^2\|Y_i\|_1}{B_i}<0.996,\qquad
 r\|D_z^2\mathcal F[u_1,u_2]\|_\beta<0.41 .
\]
To prove these inequalities, use the center
bounds above for $E,O,R$ increased by $rG$ componentwise. In
differentiating $X=V+sTO$, $Y=TE$ bound first variations of
$E,O,R,\nu$ by $G$, of $s,\Omega$ by $hG_R,hG_\nu$, and take
their second variations zero. Bound $s$ by $h(681+rG_R)$.
Use entrywise absolute products on each inverse rectangle before
taking maxima. With primes denoting frequency derivatives,
\[
 \begin{aligned}
 T'&=-imL_{jm}T,&T''&=-2m^2L_{jm}^2T,\\
 v'&=-iLv,&v''&=-2L^2v,\\
 (wS)'&=-iwT_{11},&(wS)''&=-2wLT_{11},\qquad d''=2wLv .
 \end{aligned}
\]
These follow by differentiating the restricted equations.
Take the maximum per species over multiplier columns divided by
$P_\ell$, count $v$ twice and divide the $wS$ columns by
$2P_\ell$ since only one time sign enters. For the second
$\nu$ derivative of $d/\tau$ use $\tau d''$ also at zero.
For clarity, let $x_k,y_k$ denote the resulting species bounds for
derivatives of $X,Y$ of order $k=0,1,2$ obtained by the product rule.
Tighten $x_2,y_2$ by taking minima with
\[
 2hG_\nu M_*x_1+2hG_R T_*G_O,\qquad 2hG_\nu M_*y_1 ,
\]
where $M_*$ bounds $|mL_{jm}|$ entrywise and $T_*$ is the
weighted species bound for $T$. This follows by twice differentiating
the original linear equations with forcings $sSO,SE$.
Integrating $x_1,y_1$ from the center gives the first comparison.
For $P_*(b,c)=2P^TC(b,c)$ the second variations of the two rate
rows cost at most
\[
 \begin{aligned}
 &P_*(x_1,x_1)+P_*(x_0,x_2)+h(681+rG_R)
    (P_*(y_1,y_1)+P_*(y_0,y_2))+2hG_RP_*(y_0,y_1),\\
 &P_*(x_2,y_0)+2P_*(x_1,y_1)+P_*(x_0,y_2).
 \end{aligned}
\]
Add the product-rule bound on the scalar row $d/\tau-RwSO_{11}$,
using $1.415>\sqrt2$ to sum its real components, with the
prescribed row weights. This gives the second comparison.

\paragraph{4. The retained columns at the eleven nodes.}
At $\tau_i=i/1000$ solve the projected derivative equations at
$z_i$ on $j\le20, |m|\le32$ against the 146 retained real axes.
Test these dyadic proposals $H_i^{\rm f}$ on \emph{all} output
harmonics. Write $b=E+O$, $Z_*=X+Y$ and $\lambda_m=s$ for odd
$m$, one otherwise. Differentiation gives
\[
 \begin{aligned}
 \delta Z_{*,jm}
 &=\lambda_m T_{jm}\delta b_{jm}
   +\mathbf1_{\{m\ {\rm odd}\}}\tau\delta R\,T_{jm}b_{jm}
   -im\tau\delta\nu L_{jm}Z_{*,jm},\\
 \delta(\mathcal F_E+\mathcal F_O)
 &=\delta b-2C(\delta X,X+Y)-2C(\delta Y,X+sY)
                     -\tau\delta R\,C(Y,Y),\\
 \delta\mathcal F_b&=i\delta\nu\,w X_{11}
                 -wS(\delta R\,O_{11}+R\,\delta O_{11}).
 \end{aligned}
\]
The last formula uses $\partial_\Omega d=iwv$ and
$\partial_\Omega w=-iwL$. Replacing each nonconstant cosine by
two half-sized Laurent coefficients preserves the norm. Products
have support $|j|\le40$, $|m|\le52$, so a $128^2$ cyclic convolution
recovers every output. A half-grid translation separates the two
spatial parities, hence the time parities.

We enclose these products by complex disks, including the errors
in the inverse matrices and the Fourier transforms. The rounding
and transform estimates are given in Appendix~\ref{app:finite-inputs}.

For each axis subtract that input axis from the enclosed output,
sum the weighted errors and divide by its input weight including
both time signs. Twice the maximum is below $0.000235$ using
binary64 $\beta$. The factor two covers complex directions by
bounding each real component by the modulus. The ratio between
the binary and exact scalar weights in either direction is below
$1+10^{-14}$.

\paragraph{5. Interpolation between nodes.}
Extend $H_i^{\rm f}$ by the identity on the complement of $\Pi$.
Interpolate these operators at $\xi_i=(i-5)/5$ by
$H(\xi)=\sum_{j=0}^{10}H^{[j]}\mathsf T_j(\xi)$. For the evaluation
matrix $V_*=(\mathsf T_j(\xi_i))$ we check
the inverse over denominator $74317824$. Apply that inverse to
the signed dyadic columns before taking absolute values. For each
degree bound the four output sizes on every axis. For two axes of
a complex coordinate combine the two bounds per component by their
Euclidean length rounded up by integer square root, then divide by the
weight of the pair. This bounds all input directions by Cauchy--Schwarz.
With the complementary identity included at degree zero, the component
maxima $G_j$ satisfy
\[
 \mathcal N(H^{[j]}v)\le G_j\|v\|_\beta,\qquad
 \sum_jG_j<(25,14,153000000,370000)<G .
\]
The polynomial center differs from $z_i$ at each node by at most
$10^{-17}G$ in component sizes by rational evaluation. The preceding
second derivative estimate therefore costs at most $0.41\cdot10^{-5}$
there. The nodal bound for $I-D_z\mathcal F(\tau,z_c)H$ on retained
inputs is consequently below $0.00024$.

Although $H$ is a polynomial of degree ten, the \emph{product}
$D_z\mathcal F(\tau,z_c)H$ need not be. To pass from the nodes
to the interval we must bound the interpolation error of this product.
Let $\mathcal I$ be the node interpolant and
$\Lambda=\sum_{i,j}|(V_*^{-1})_{ij}|<52$. We bound power
coefficients absolutely, retaining degrees 0 through
14 and summing higher degrees in slot 15. Nonnegative products add
indices with saturation at 15, rounding upwards on the $2^{-88}$ grid.
For the modified symbols used in computing the defect, the inverse
residual at zero including pencil errors times $10^5$ is below
$2^{-100}$. Thus the constant complex inverse is bounded by the
moduli from $Z$ plus one grid unit. Apply $Z$ to the forcing columns
before taking moduli, zeroing their prescribed row at the fundamental.
Add 32 units here since $\|S\|_1\le90000$.

Concatenate these two bounds as $P_0^+$, and let $B_l^+$ be the
constant inverse bound times the absolute $l$th symbol coefficient
including one grid unit for rounding. The inverse recurrence gives
majorants $P_k^+$ by the verified comparisons
\[
 P_k^+\ge\sum_{l=1}^{\min(11,k)}B_l^+P_{k-l}^+
 \ (1\le k<15),\qquad
 P_{15}^+\ge\sum_{l=1}^{11}B_l^+\sum_{a=15-l}^{15}P_a^+ .
\]
The additional strict inequality $P_{15}^+>(\sum_l B_l^+)P_{15}^+$
gives convergence by a weighted maximum norm. At the fundamental,
use the prescribed column for $v$ and zero it for $L$. Use
$w=e(I-ML)$ with the original row.

Substitute the majorants in the first variation formulas above,
forming $s_c$ before taking moduli. Omit the identity on rates,
whose product with $H$ is interpolated exactly. For each of the
four input groups of $\mathcal N$ use a unit component bound.
For rate inputs take species maxima over modes and columns divided
by $P_\ell$, and for scalar inputs sum over both time signs. On the
last row divide odd input columns by $2P_\ell$ and bound both real
components by the modulus. Let $C_{ka}$ be the resulting output
cost in $\|\cdot\|_\beta$ for slot $k$ and group $a$.
For $k<15$ take $b_{kj}$ to be the absolute Chebyshev coefficient
sum of $(1-\mathcal I)(\xi^k\mathsf T_j)$ computed by the three-term
recurrence. For the last slot take $b_{15,j}=1+\Lambda$, valid for
every higher degree. The rational comparison is
\[
 \sum_{k=0}^{15}\sum_{j=0}^{10} b_{kj}\sum_{a=1}^4 C_{ka}G_{j,a}
 <10^{-5}.
\]
This bounds the interpolation remainder by absolute convergence.

\paragraph{Combining the estimates.}
The interpolated nodal error is at most $52\cdot0.00024$. Adding
the remainder gives a bound below $0.013$ on retained inputs at
every center. Since $\mathcal N(Hv)\le G\|v\|_\beta$, integration
of the second derivative bound in step~3 adds at most $0.41$ across
each box. On the omitted inputs $H$ is the identity and step~1
applies throughout the box. Thus for $K=I-D_z\mathcal F\,H$,
\[
 \|Kv\|_\beta\le(0.013+0.41)\|\Pi v\|_\beta
       +0.897475\|(I-\Pi)v\|_\beta\le0.897475\|v\|_\beta .
\]
The last inequality uses additivity of the norm over disjoint
input coordinates. This is why the two bounds enter through their
maximum.
\end{proof}

\subsection{Identifying both ends of the branch}

\begin{proof}[Proof of Theorem~\ref{thm:stripe-connection}]
\emph{The finite-amplitude end.}
We know the trapped orbit in concentration coordinates, whereas
box uniqueness holds in rate coordinates with a fixed phase.
The four complex species allow us to recover the rates directly.
Use the aligned polynomial $U$ at frequency $\omega$ in
\eqref{term:aligned} and the bounds
$\epsilon=3.70\cdot10^{-17}$ in state coefficient sum and
$\epsilon_\omega=1.7\cdot10^{-33}$ in frequency. Let
$\alpha_0=eU_{11}$, $\alpha=eu_{11}$ before phase fixing and set
$a_-=2^{-200}\lfloor 2^{200}|\alpha_0|\rfloor-\epsilon$.
The endpoint bounds give
$2.51<a_-\le|\alpha|\le|\alpha_0|+\epsilon<A$ and the scalar
rectangle. At the lower end of the bracket for $\sigma_H$ shifted
by $h$, and at frequency $\omega$, form
$\widehat b_{jm}=(M_{jm}U_{jm})_{\rm complexes}/\gamma$.
These rows of $S/\gamma$ form the identity in association order.
The error against $C(u,u)$ for a rate $k$ and reactants $l,r'$
is bounded in coefficient sum by
\[
 \epsilon_d/\gamma+
 k\epsilon(\|U_l\|_1+\|U_{r'}\|_1+\epsilon),
\]
where $\epsilon_d$ is the full physical defect bound of $U$.

For a rate coefficient of $z_{10}$ undo scaling and phase fixing
by multiplication by $P_m(\alpha)=|\alpha|^b e^{im\arg\alpha}$,
with $b=2$ on even harmonics and $3$ on odd ones. For $m\ge0$ use
\[
 P_m(\alpha_0)=\alpha_0^m(|\alpha_0|^2)^{(b-m)/2},\qquad
 |P_m(\alpha)-P_m(\alpha_0)|\le(b+m)A^{b-1}\epsilon .
\]
Parity gives an integer exponent. The inequality follows from
the radial and angular derivatives on the disk of radius $A$.
Sum the absolute real and imaginary differences from $\widehat b$
with both signs, adding the last error times the comparison
coefficient modulus and the rate error above, and divide by
$a_-^b$. Thus only the finite comparison polynomial incurs phase
uncertainty. Using $R=|\alpha|^2/h$ and
$\nu=(\Omega-\Omega_H)/h$ with the enclosed frequencies gives
for the phase-fixed trapped solution
\[
 \mathcal N(z_*-z_{10})<
 (1.24\cdot10^{-14},1.46\cdot10^{-14},
   9.54\cdot10^{-10},2.68\cdot10^{-12})<rG.
\]
Since $z_c(h)=z_{10}$, box uniqueness identifies the terminal orbit.

\emph{The Hopf end.}
At zero the scaled solution is the unique one computed above.
Reconstruction gives $u=aV(0)+o(a)$ uniformly in phase in $H^1$
by the multiplier decay, so local Hopf uniqueness identifies the
small solutions. For $\tau>0$, $eu_{11}=a>0$ throughout.

\emph{Positivity along the branch.}
Strict positivity, valid near onset, is open by uniform continuity
on the phase cylinder and closed along this branch. Indeed, any
limit of positive profiles is a nonnegative periodic solution.
Each species solves a scalar diffusion equation with bounded loss
coefficient and nonnegative source. Positivity of the Neumann
heat kernel and periodicity imply that a species vanishing anywhere
vanishes identically. A missing free enzyme forces both its
complexes to vanish by release, contradicting its mass. With
both free enzymes positive, absence of any free substrate forces
absence of every precursor complex by catalysis and hence its
source substrate by binding. The connected conversion cycle would
then have zero substrate mass. Every complex is consequently
positive by binding. This proves positivity up to the terminal point.
\end{proof}

\section{Orbital stability along the stripe branch}
\label{sec:stripe-arc-multipliers}

Box uniqueness controls profiles with the prescribed symmetry and
phase. Stability requires control of all perturbations preserving
the three masses. A direct unit-circle test is singular because
time translation contributes a multiplier at $1$. We count the
multipliers outside a slightly smaller circle, then use the
half-period symmetry to distinguish phase from amplitude.

\subsection{Which multipliers can cross?}
We use the continuous branch of Theorem~\ref{thm:stripe-connection}, with $0<\tau\le1/100$ and
$T=2\pi/\Omega$ in physical time. Write $u$ for the deviation from
equilibrium and $A(t)=DF(u(t))$ for the variational generator on
the fixed-mass tangent. Denote its evolution by $\Phi$ and its period
map by $M$. The Neumann basis on $(0,4\pi)$ is $\cos(nx/4)$.
The three invariant blocks have $n\equiv0\pmod4$, $n\equiv2\pmod4$,
and $n$ odd, respectively.

\begin{proposition}[Restrictions on secondary crossings]
\label{prop:stripe-arc-parity}
On the first and third blocks put
\[
 \mathcal S_{4j}=(-1)^j I,\qquad \mathcal S_n=(-1)^{(n^2-1)/8}I\quad(n\text{ odd}),
 \qquad \mathcal H=\mathcal S\Phi(T/2,0).
\]
Then $M=\mathcal H^2$ on each of these blocks. The eigenvalue $1$ of $\mathcal H$
on the first block is algebraically simple. An additional multiplier
$1$ of $M$ in this block must therefore come from $-1$ of $\mathcal H$.
A simple multiplier $-1$ of the full period map can occur only in
the second block.
\end{proposition}

\begin{proof}
The profile has spatial shells $4j$ and temporal harmonics $m$
with $j+m$ even. A time shift by $T/2$ multiplies the profile on
shell $j$ by $(-1)^j$. In the variational equation its contribution
is linear in the profile, since the reactions are quadratic.
Multiplication by $\cos(jx)$ couples shell $i$ to $|i\pm j|$.
Thus $A(t+T/2)=\mathcal S A(t)\mathcal S$ on the first block, giving
$\Phi(T,T/2)=\mathcal S\Phi(T/2,0)\mathcal S$ and $M=\mathcal H^2$.
For $n$ odd, multiplication by shell $j$ sends $n$ to
$|n\pm4j|$, and
$\mathcal S_{|n\pm4j|}=(-1)^j \mathcal S_n$. This gives
$A(t+T/2)=\mathcal S A(t)\mathcal S$ on the odd block as well. Periodic parabolic
smoothing makes both half-maps compact. Every negative real eigenvalue
of a square of a real compact operator has even algebraic multiplicity,
since its two square roots are nonreal conjugates and the corresponding
generalized eigenspaces have equal dimensions. The sign rule fails on
the second block already at $|2-4|=2$.

On the first block set $v=\dot u$. The phase vector $v(0)$ is fixed
by $\mathcal H$. Another independent fixed vector generates a variational
solution $w$ with $w(t+T/2)=\mathcal S w(t)$. A Jordan vector with
$(\mathcal H-I)w(0)=v(0)$ instead gives
$w(t+T/2)=\mathcal S(w(t)+v(t))$. In the latter case set
$y=w-2tv/T$ and $\delta\Omega=2\Omega/T$, and in the former
set $y=w$ and $\delta\Omega=0$. In both cases $y$ has the glide
symmetry and
\[
 (\partial_t-A)y+\delta\Omega\,u_\theta=0,
 \qquad \theta=\Omega t .
\]
Subtract a multiple of $v$ so that the variation of the fundamental
$S_0$ coefficient is real. This is possible since the coefficient is
$a>0$. Smoothness and absolute Fourier summability follow by parabolic
smoothing on the even extension, using periodicity of $y$.

At fixed $\tau>0$ the linearized elimination of Section~\ref{bridge:section} is reversible.
Indeed take $\delta R=2a\,\delta a/\tau$ and
$\delta\nu=\delta\Omega/\tau$, and differentiate the even and odd
rate quotients with denominators $a^2$ and $a^3$. The invertible
noncritical and deleted-row solves reconstruct $y$, and the remaining
two real equations are the differentiated border. Thus either putative
vector gives a nonzero kernel vector of the scaled derivative. Its
invertibility follows from Lemma~\ref{bridge:estimates} and the finite-dimensional form of its preconditioner.
This excludes both alternatives.
\end{proof}

The unshifted Fourier test in Proposition~\ref{prop:stripe-arc-finite-test}
reduces the unit-circle problem to a finite matrix. At frequency
zero this matrix still has a kernel. The next lemma explains why
shifting the circle avoids estimating a small spectral gap.

\begin{lemma}[Separating the phase multiplier]\label{lem:shifted-count}
Let $\mathcal H$ vary continuously in operator norm on an interval
of parameters, with values in the real compact operators on a Banach
space. Suppose $1$ is algebraically simple for $\mathcal H$ throughout.
Let $0<r_*<1$ vary continuously so that $M=\mathcal H^2$ has no
spectrum of modulus $r_*$. At one parameter suppose the spectral
subspace of $M$ outside this circle has dimension at most two and,
if it has dimension two, the second eigenvalue of $\mathcal H$ there
belongs to $(0,1)$. Then $1$ is algebraically simple for $M$ throughout
and every other multiplier lies strictly inside the unit circle.
\end{lemma}

\begin{proof}
The exterior spectral projection varies continuously by the resolvent
formula, so its rank is constant. It commutes with $\mathcal H$ and
preserves the real space. Its range contains the phase direction.
In dimension two the remaining eigenvalue of $\mathcal H$ is real
and continuous, being the trace on this range minus one. Its modulus
exceeds $\sqrt{r_*}$, so it stays positive. It cannot reach one by
simplicity. Squaring proves the assertion in both dimensions.
\end{proof}

\subsection{A quantitative stable interval on the standing stripe branch}
\label{sec:shifted-circle}

The Hopf radial exponent tends to zero at onset. We count the radial
and phase directions together on a circle strictly inside the unit
circle. The half-period symmetry then separates their multipliers.

\begin{theorem}[Exclusion on a shifted circle]\label{thm:shifted-circle}
For every $0<\tau=\sigma-\sigma_H\le10^{-5}$ the wave in
Theorem~\ref{thm:stripe-connection} is locally exponentially orbitally
stable on the full fixed-mass leaf on $(0,4\pi)$.
Write $T=2\pi/\Omega$ in physical time. In the block of Neumann
indices divisible by four there are exactly two Floquet multipliers
of modulus at least $e^{-0.0015T}$, namely the simple phase multiplier
and a simple real multiplier in $(e^{-0.0015T},1)$. In the other
blocks every multiplier has modulus less than $e^{-0.00002T}$.
\end{theorem}

\begin{proof}
Use the continuation chart of Section~\ref{bridge:section}. The reaction Jacobian at the
homogeneous equilibrium is $\gamma J$ and the diffusion matrix is
$D=\gamma\mu_0\mathsf D(\sigma)$. The columns of $S$ are $\gamma$
times the four association columns of the stoichiometric matrix.
We reserve $\mathcal S$ for the spatial sign operator. Write
$C$ for the symmetric polarization of the corresponding quadratic
rates, including the rate constants. In the deviation $u$ from
equilibrium, the extra linearized term is $2SC(u,\cdot)$.
Lemma~\ref{bridge:estimates} and its proof give
\[
 u=aX+a^2Y,\quad
 A\|X_i\|_1+A^2\|Y_i\|_1\le B_i\quad (B_i>0),\qquad
 A=2.55,\quad r=a/A\le0.0324.
\]
Here $\|\cdot\|_1$ sums absolute cosine and complex time coefficients,
including both temporal signs. The bound applies only to the five
reactants entering $C$, with
$(B_{S_0},B_K,B_{S_1},B_{S_2},B_F)=(7.30,0.0222,0.385,0.168,1.94)$.
The four remaining entries of $B$ are placeholders set to zero.
The amplitude estimate uses $a^2=\tau R$, $R<681.001$.
The onset isolators and $|\nu|<2.141$ in
$\Omega=\Omega_H+\tau\nu$ give
\[
  0.694862\le \sigma\le0.694873,\qquad 1.03\le\Omega\le1.032.
\]
The spatial indices of $X$ are $4j$ with $j$ odd and those of $Y$
are $4j$ with $j$ even. In both, $j$ and the temporal index have the
same parity.

\emph{Resolvent test.}
Put $z=0.0015$ on indices $n$ divisible by four and $z=0.00002$
elsewhere. At real frequency $\omega$ set
\[
 T_n(\omega)=\big((-z+i\omega)I-\gamma J+D n^2/16\big)^{-1} S,
 \qquad g(W)y=2W^T C(B,y).
\]
At $n=0$ invert on the mass tangent. For positive rate weights $P,W$
let
\[
 L_n(P,W)=\max_\ell \frac{(g(W)|T_n(\omega)|)_\ell}{P_\ell},
\]
with absolute values taken entrywise. Define
$P_*=(1,1500,500,4)$, $W_*=(1,2500,5000,3)$ and $P_o=(1,1500,200,3)$.
The following bounds hold on the entire parameter rectangle.
In each row, $L_n(P,W)<g_1$ on $G$, $L_n(W,P)<g_2$ on $H$.
Groups refer to residues modulo eight.
\[
\begin{array}{c c c c r r r}
 G&H&P&W&g_1&g_2&t\\ \hline
 4&0&P_*&W_*&410&2.2&0.072\\
 4&0&P_*&W_*&20&9&0.5\\
 \{3,5\}&\{1,7\}&P_o&P_o&78&12&0.392\\
 \{2,6\}&\{2,6\}&P_o&P_o&26&26&1
\end{array}
\]
The first row requires $|\omega|\notin(2.17,4)$ at $n=8$ alone.
The second requires $|\omega|\notin(0.99,1.07)$ at $n=4$ alone.

Here are the exact comparisons, implemented in
\path{code/shifted_circle.py}. Form $H_n=\gamma J+z I-D n^2/16$.
At the mean use the six-dimensional stoichiometric basis $U$
and left inverse $V$ of the continuation chart, so the matrix is
$VH_0U$ and the transfer is $U(i\omega I-VH_0U)^{-1}VS$.
For $n<200$ compute the characteristic polynomial $d$ and the
reactant rows $N$ of the transfer numerator by the
Faddeev--LeVerrier recurrence. Routh counts at the left endpoint
of the $\sigma$ interval give two open right half-plane roots for
$n=4$ and none elsewhere. For each column verify
\[
 (g_1 P_\ell)^2 |d(i\omega)|^2
  -\sum_i \frac{g(W)_i^2}{\alpha_i}|N_{i\ell}(i\omega)|^2>0,
\]
interchanging the weights and using $g_2$ on $H$. The five $\alpha_i$
in the stated reactant order are $(400,450,80,20,50)/1000$ for
$4\mid n$ and $(410,460,80,3,47)/1000$ otherwise.
Cauchy--Schwarz gives the table. The unrestricted bounds of 410
at $n=4$ and 9 at $n=8$ also ensure nonsingularity for every real
frequency. Thus the Routh counts persist throughout the interval.

For detail, the difference above is polynomial in $\omega^2$ and the
affinely normalized parameter $s\in[0,1]$. Clear the denominator
after $s=v/(1+v)$ and test every coefficient in $v$, including
the top homogeneous coefficient corresponding to $s=1$.
For the frequency ray use positive coefficients after subdivision
by $x\mapsto x/(2+x)$ and its reciprocal, with $x\ge0$ and positive
denominators cleared. A bounded interval starting at zero uses
$x/(1+x)$ after dilation, and a final unbounded interval uses the
reciprocal. The maximum subdivision depth is eleven. For $n\ge200$,
take the comparison matrix of $-H_{200}$ using the smaller endpoint
diffusivity of each species and the larger shift. Keep the diagonal
and replace each off-diagonal entry by minus its modulus. Its inverse
is entrywise nonnegative and multiplication by $|S|$ gives gains
less than two in every weight pair. Indeed, the comparison matrix
applied to the vector of absolute values of any solution of
$(\lambda I-H_n)y=f$ is bounded above by $|f|$ for
$\Re\lambda\ge0$. This also excludes right half-plane eigenvalues.

\emph{Exclusion on the shifted circle.}
A multiplier on $|\mu|=e^{-zT}$ yields a variational solution
$e^{(-z+ib)t}p(t)$ with periodic $p$. Set $f=2C(u,p)$. Smoothing on
the even spatial extension makes the Fourier sums absolutely
convergent. Mode by mode $p_{nm}=T_n(b+m\Omega)f_{nm}$. On $4\mid n$
work separately at each parity of $n/4+m$, which is preserved by
multiplication by the profile. If some allowed $n=4$ frequency has
modulus in $(0.99,1.07)$, then all $n=8$ frequencies in that parity
differ from it by odd multiples of $\Omega$. Their moduli are at
most $2.17$ or at least four, by the bounds on $\Omega$. Use the
first table row in this case and the second otherwise.

Weight the Fourier sum for $f$ by $P$ on $G$ and $tW$ on $H$.
The $X$ term sends either group into the other, while $Y$
preserves the group. In the last row there is a single group.
In every row
\[
 rP\le tW,\qquad rtW\le P,\qquad
 rtg_1<1,\qquad rg_2/t<1.
\]
For a column in $G$ the two output factors are $rtW$ for
$A X$ and $r^2P$ for $A^2Y$. The first dominates the second.
The nonnegative cosine product weights sum to one. Hence the
combined profile bound gives column gain at most $rtg_1$.
Similarly the gain on $H$ is at most $rg_2/t$. The resulting
strict contraction forces $f=0$ and then $p=0$, a contradiction.

\emph{Counting and signs.}
At $\tau=0$ the Routh counts and the homogeneous modal decomposition
give precisely two exterior dimensions on $4\mid n$ and none
elsewhere. The compact period maps vary continuously in operator norm
through onset, by positive-time parabolic smoothing and variation of
constants. More explicitly, diagonal heat propagators converge in
operator norm at each positive time as their positive diffusivities
converge, with a uniform bound at zero. After normalizing time by the
period, the bounded reaction multiplication operators converge
uniformly. Iterating Duhamel's formula and using the factorial
majorant on the time simplices gives the stated continuity.
Thus the count outside the moving circle, with algebraic
multiplicity, is constant.

On the first block Proposition~\ref{prop:stripe-arc-parity} gives
$M=\mathcal H^2$ with a simple phase eigenvalue of $\mathcal H$
for $\tau>0$. At onset $\mathcal H$ acts as the identity on the Hopf
plane. The half-period evolution and the sign on mode four both act
as minus the identity. Thus the second eigenvalue of $\mathcal H$
on the exterior space tends to one, and its square is below one
for small positive $\tau$ by supercritical Hopf stability.
Lemma~\ref{lem:shifted-count} with $r_*=e^{-0.0015T}$ now gives
the stated separation on the whole positive interval.
The return map on a transverse section has spectral radius below
one, so an iterate contracts locally and gives exponential orbital
stability on the fixed-mass leaf.
\end{proof}

\subsection{Stability throughout the continuation interval}
\label{sec:stripe-arc-stability}

The preceding estimate uses the small factor $a/A$ in each coupling.
To go further we retain the signs of the interactions among modes
close to resonance. On the block containing the phase direction we
restart the count just inside the unit circle and let the circle
move inward. On the other blocks we test the unit circle itself.
The next lemma permits two finite changes of coordinates without
requiring a bound on either inverse.

\begin{lemma}[Finite changes in a column test]\label{lem:arc-column-test}
Let $G$ be bounded on $\ell^1$ and let $U,V$ be square matrices on
a finite set of coordinates, extended by the identity. Choose positive
weights $w_i$ equal to one outside that set. If for some $\kappa<1$
every column $j$ satisfies
\[
 \sum_i w_i |(I_{\rm op}-UGV)_{ij}|\le\kappa w_j ,
\]
then $G$ is invertible.
\end{lemma}
\begin{proof}
The weighted sum norm is equivalent to the original norm. The
column bound gives a Neumann inverse for $UGV$. Hence $U$ is onto
and $V$ is injective. On their finite blocks these conditions imply
invertibility, so $G$ is invertible as well.
\end{proof}

\begin{theorem}[Stability along the entire stripe family]
\label{thm:stripe-arc-stability}
For every $0<\tau\le1/100$ the solution of
Theorem~\ref{thm:stripe-connection} is locally exponentially
orbitally stable on the full fixed-mass leaf on $(0,4\pi)$.
The phase multiplier is algebraically simple.
For $1/102400\le\tau\le1/100$ put
$r=\min(0.4\tau,0.001)$. On the block $4\mid n$ no multiplier
has modulus $e^{-rT}$, and at most two, counted with algebraic
multiplicity, have larger modulus.
\end{theorem}

\begin{proof}
Set $t=10\sqrt{\tau}$, a branch parameter distinct from physical
time, and let $T=2\pi/\Omega$ be the physical period. It suffices to take $1/32\le t\le1$ by
Theorem~\ref{thm:shifted-circle}. Use $r=\min(0.004t^2,0.001)$
for $4\mid n$ and set $r=0$ on the other two spatial blocks.
We exclude every multiplier on the respective circles, by checking
all real $0\le b\le17/32$ in the following system for the periodic
part $p$ of a Floquet solution of exponent $-r+ib$.
\begin{equation}\label{eq:arc-modal}
 \begin{aligned}
 A_{nm}p_{nm}&=S h_{nm},\qquad h=2C(u,p),\\
 A_{nm}&=(i(b+m\Omega)-r)I+(n/4)^2D-\gamma J
          +\mathbf1_{\{n=0\}}(I-U_0P_0).
 \end{aligned}
\end{equation}
Here $S,C,D$ have the meanings used in
Theorem~\ref{thm:shifted-circle} and $U_0P_0$ is the projection
onto $\operatorname{im}N$ used in Lemma~\ref{bridge:estimates}. The added projection leaves
the mass tangent unchanged and forces its complement to vanish
since $1-r+i(b+m\Omega)\ne0$. Conjugation and $\Omega<1.055$
give every possible argument. As before, absolute convergence
follows by smoothing. There are five invariant sets of indices,
in the following order.
\[
 \begin{array}{ll}
 4\mid n & n/4+m\text{ even or odd},\\
 n\equiv2\pmod4 & \text{all }m,\\
 n\text{ odd} & (n^2-1)/8+m\text{ even or odd}.
 \end{array}
\]
Indeed the shifts $(n,m)\mapsto(|n\pm4j|,m+k)$ from the profile
have $j+k$ even.

First suppose we have excluded nonzero solutions of
\eqref{eq:arc-modal} on all five sets. By continuity and compactness
as in Theorem~\ref{thm:shifted-circle}, each spatial block has
constant exterior count. At $t=1/32$ the new circle on $4\mid n$
lies outside the circle used there. Thus the count is one or two
on this block and zero elsewhere. In the two-dimensional case the
second eigenvalue of $\mathcal H$ initially belongs to $(0,1)$
by the proof of Theorem~\ref{thm:shifted-circle}.
Lemma~\ref{lem:shifted-count} with $r_*=e^{-rT}$ gives simplicity
of the phase multiplier and strict decay in every other direction.
The same return-map argument gives exponential orbital stability.

\paragraph{Four variables per mode.}
It remains to justify the exclusion. We give the comparisons
replayed by \path{code/stripe_arc_stability.py}. Write
$P=\diag(1,400,40,4)$. Outside a few low modes use
$x=Ph$ and $p=\mathcal T x$ with
$\mathcal T_{nm}=A_{nm}^{-1}SP^{-1}$. On
$1\le n\le6,\ |m|\le2$ exchange the second coordinate of $Ph$
for $p_{S_0}/1000$. At $(0,0)$ exchange the third instead.
To implement exchange $j$ in $A p=SP^{-1}x$, replace its first
matrix column by $-S_{\cdot j}/P_{jj}$ and forcing column $j$
by $-1000 A_{\cdot 1}$. The first solved coordinate is then
$(Ph)_j$ and $p_{S_0}=1000x_j$. These exchanges permit uniform
solves even close to a pole of the original inverse. Write
$p=\mathcal T x$ and $Ph=\mathcal D x$ for the resulting maps,
with $\mathcal D=I$ on unexchanged modes. We prove invertibility of
\[
 Gx=\mathcal D x-2P C(u,\mathcal T x)
\]
on the absolutely summable four-component sequences in each set.

\paragraph{Exterior inverse.}
Let $\mathcal R=\{n\le36,\ |m|\le26\}$. Use the reactant bounds
$B$ from Theorem~\ref{thm:shifted-circle}, now without the
near-onset amplitude factor. The uniform estimate follows from
Lemma~\ref{bridge:estimates} since $a\le2.55$ on the entire branch.
Off $\mathcal R$, either $n/4\ge9$ or
$|b+m\Omega|\ge27\cdot1.03-17/32>26$. There the inverse exists
and each column satisfies
\[
 \mathbf1^T 2P C(B,|\mathcal T_{\cdot j}|)<0.97.
\]
At $n=0$ the ambient inverse without the projection agrees on
tangent forcing. For wave number at least $699.75$ or absolute
frequency at least $60000$, diagonal inversion gives the bound
$0.7\cdot30000/(60000-0.001-31581)$, since $\min D_{ii}>0.13$,
$\|\gamma J\|_\infty<31581$ and $\mathbf1^T 2P C(B,\mathbf1)<0.7$.
For the remaining rectangles
$[9,699.75]\times[0,60000]$ and $[0,9]\times[26,60000]$,
use the integer inverse comparison of step 1 in the proof of
Lemma~\ref{bridge:estimates}, with right sides $S$ and no deletion.
There are 379 accepted rectangles. The code uses units of $1/400$
and shift $-0.001$ throughout, increasing each upper wave number
$k$ by $40/400$. This covers all real diagonal entries at
$0\le r\le0.001$, because the lower endpoint uses the largest
shift and $0.13((k+0.1)^2-k^2)>0.001$ at the upper endpoint.

\paragraph{Profile enclosure on a parameter rectangle.}
Use coordinates $t=t_c+\alpha d_t$, $b=b_c+\beta d_b$,
$|\alpha|,|\beta|\le1$, with no rectangle straddling a change of
formula for $r$. We store constant and first-order terms and a
componentwise absolute remainder. Products retain total degree
at most one, bounding all other products by their absolute sums.

Reconstruct the degree-28 polynomials for $X_c,Y_c$ at the
continuation center $z_c$ by step 2 of
Lemma~\ref{bridge:estimates}. Here $c$ on a profile denotes the
approximate branch at the varying parameter. In
$\xi=2t^2-1$ write $d_\xi=4t_cd_t$ and $h_\xi=2d_t^2$.
For any power polynomial $f$ use $f(\xi_c)$ and
$\alpha d_\xi f'(\xi_c)$ with error
\[
 h_\xi\|f'\|_{\rm coeff}
  +\tfrac12(d_\xi+h_\xi)^2\|f''\|_{\rm coeff}.
\]
This follows from $|\xi|\le1$. Use $a_c=t\sqrt{0.01R_c}$,
with quadratic remainder coefficient at most $2\cdot10^{-6}$
for the square root as a function of $R_c>600$.
The reconstruction error below $10^{-24}$ before multiplication
by $a_c$ or $a_c^2$ is included in a $10^{-20}$ allowance per
coefficient, since $a_c\le2.62$. Restore both time signs.

To include the exact branch, note that the fixed point in the
proof of Lemma~\ref{bridge:estimates} has input norm bounded by
$4.91\cdot10^{-14}/(1-0.897475)<\epsilon=4.9\cdot10^{-13}$.
Step 5 there bounds the component sizes of $z-z_c$ by
$\epsilon(25,14,153000000,370000)$, using the continuation weights
for the two rate sequences. Change $R_c$ first and put
$\delta=(R-R_c)/R_c$, so $|\delta|\le153000000\epsilon/600$.
The even part is multiplied by $1+\delta$. The odd part becomes
\[
 (1+\delta)^{3/2}a_c X_c
      -\delta\sqrt{1+\delta}\,a_c V_c
\]
because $X_c=V_c+a_c^2 T O_c$. The first factor differs from
one by at most $1.51|\delta|$ by differentiation, and the second
term costs at most $1.02|\delta|\bar a |V_c|$ with
$\bar a=2.62(t_c+d_t)$. Charge the component bound
$(1.51,0.01,0.2,0.3,0.2,0.3,0.7,0.5,0.5)$ from the deleted
solve separately at $(1,1)$ and $(1,-1)$.

Call the resulting profile $\widehat u$, and let $s_i^*$ bound
$\|\widehat u_i\|_1$ by summing the coefficient enclosures.
Change frequency next, at fixed amplitude and rates. Subtracting
the two linear equations gives the correction
$-im(\Omega-\Omega_c)L_{jm}(\Omega)\widehat u_{jm}$.
This holds also for the deleted solve since the prescribed first
coordinate is unchanged, and at the mean by tangency. Finally
change the two rates at the new frequency. With $X_i^*$ bounding
each column of $|T_{jm}|$ divided by its continuation weight,
and $Y^*$ bounding $|mL_{jm}|$ entrywise, the remaining error in
species coefficient sums is bounded by
\[
 e_i=\epsilon\left[
 (25\bar a^2+14\bar a^3)X_i^*
   +370000\cdot0.0101(t_c+d_t)^2(Y^*s^*)_i\right].
\]
The bounds use the integer comparisons of step 1 above, as
implemented in \path{code/finite_amplitude_channel_resolvent.py}.
The frequency enclosure for the symbols also includes
$2.01\cdot10^{-6}\tau$ for the continuation error.

\paragraph{Finite modal inverses.}
On $\mathcal R$ write the change of the original matrix from
its center as $\diag(\alpha d+i\beta d_b\mathbf1+e_d)$,
$|e_d|\le h$, using the preceding frequency enclosure and the
quadratic expressions in $t$. Let $A_*,F_*$ denote the center
matrix and forcing after any exchange. For a test inverse $Z$
take
\[
 H_*\ge|I-ZA_*|,\qquad
 W=H_*+|Z|\diag(|d|+d_b\mathbf1+h)Q,
\]
where $Q$ is the identity with its first diagonal entry zeroed
in the exchange case. Put $X=ZF_*$, restore the concentration
row to get $\mathcal T_0$, and propose first-order terms for
the solved variables
\[
 Y=-Z\diag(d)\mathcal T_0,\qquad Z_b=-i d_b Z\mathcal T_0.
\]
We verify a positive remainder matrix $E$ satisfying entrywise
\[
 E> H_*|X|+|Z|\diag(h)|\mathcal T_0|
             + W(|Y|+|Z_b|)+WE ,
\]
including arithmetic errors below. Indeed the change of the
equations acts on the restored concentrations, including the
prescribed coordinate through the change of forcing. Thus
substitution of $X+\alpha Y+\beta Z_b$ cancels the linear
forcing to the accuracy of $Z$. Each column of $E$ gives a
contracting norm for $W$ and bounds the correction by geometric
summation. Restoring the rows gives enclosures of both
$\mathcal T$ and $\mathcal D$.

\paragraph{The operator comparison.}
Choose a finite coordinate set $I$ in $\mathcal R$ including
all exchanges, two square test matrices $U,V$ on $I$ extended
by the identity, and positive column weights $w$ on $I$ extended
by one. We apply Lemma~\ref{lem:arc-column-test} to $G$ with
$\kappa=0.999$, writing $I_{\rm op}$ for the identity operator.
In the first sector the left modification combines the rows
associated with $(4,1)$ and $(4,-1)$ before taking absolute values,
keeping their interaction with the mean $(0,0)$. All tests are on
columns and do not assume accurate numerical inverses.

Specifically, each leaf proposes three cutoffs $(N,M,L)$. Take
all coordinates at $n\le N,\ |m|\le M$, adding any in
$\mathcal R$ for which the absolute column gain from
$2P C(s^*+e,\mathcal T^+)$ exceeds $0.915$, where
$\mathcal T^+$ sums moduli of the three terms and the remainder.
On the profile retain $j\le L,\ |k|\le\min(L,j+2)$.
Let $\eta$ be the sum of omitted profile bounds plus $e$.
For the retained terms form
$G_0+\alpha G_1+\beta G_2$ with absolute remainder $G_R$
by the product rule above. Cosine products use weights $1/2$
for the two shifts, combined when they coincide.
Let $O$ denote all output coordinates outside $I$.
For clarity write $U,V,w$ below for their restrictions to $I$.
Compute
\[
 \begin{aligned}
 J_*={}&|I_{\rm op}-U(G_0)_{II}V|
 +\sum_{d=1}^2|U(G_d)_{II}V|+|U|(G_R)_{II}|V|,\\
 q={}&\mathbf1^T\left(|(G_0)_{OI}V|
       +(|G_1|+|G_2|+G_R)_{OI}|V|\right),\\
 \ell_{\cdot i}={}&2P C(\eta,\mathcal T^+_{\cdot i}),\qquad i\in I.
 \end{aligned}
\]
For outputs outside $\mathcal R$ even the constant term in $q$
uses absolute products before summation. Set
$\bar w^T=w^T|U|$ on $I$, extended by one, and let $c_j$ be its
maximum on rate $j$ over all modes. The comparison on $I$ is
\[
 w^T J_*+q+c^T\ell|V|<0.999w^T.
\]
The term involving $\ell$ allows the omitted profile to send
each input to any output mode. For columns in $\mathcal R$
outside $I$, the identity cancels. Sum the retained absolute
products directly with weights $\bar w$ at the shifted outputs
and charge the omitted terms at $c$, requiring the result
below $0.999$.

For an input outside $\mathcal R$, the possible outputs inside
$\mathcal R$ from a displacement $(j,k)$ satisfy
$n+4j>36$ or $|m|+|k|>26$ in \emph{output} indices. Thus to
$s^*+e$ add the bound of each retained harmonic times the maximum
of $(\bar w-1)_+$ on these outputs, and add $\eta$ times its
unrestricted maximum. The resulting species vector is checked
below $(0.999/0.97)B$ on all reactants. The exterior comparison
therefore completes the norm test.

Appendix~\ref{app:arc-arithmetic} gives the subdivision and roundoff
bounds that ensure the inequalities hold on every closed rectangle.
\end{proof}

\subsection{Transverse stability along the entire continued stripe}
\label{sec:stripe-transverse-transfer}

The rectangular extension in Remark~\ref{rem:2d} treats waves
near onset on rectangles of aspect ratio at least $125$. A bound on
the response to the four association rates extends the transverse
conclusion to the whole arc and allows wider rectangles.

\begin{theorem}[Stability against transverse perturbations]\label{thm:stripe-transverse-transfer}
Take the wide-interval data and the family of Theorem~\ref{thm:stripe-connection}, with $0<\tau\le1/100$ and period
$T=2\pi/\Omega$. On $(0,4\pi)\times(0,\ell)$ use the same isotropic
diffusion coefficients, Neumann conditions and average masses.
Extend each stripe constantly in the second coordinate.
If $0<\ell\le\pi/8$, all nonzero Floquet multipliers on the subspace
of zero transverse average have modulus strictly less than $e^{-T/5}$
in physical time. Consequently every stripe on this branch is locally exponentially
orbitally stable at fixed masses on each such rectangle.
\end{theorem}

\begin{proof}
Write $u$ for the stripe minus the homogeneous equilibrium.
In the notation of Section~\ref{bridge:section}, put
$D=\gamma\mu_0\Diff(\sigma)$, let $J$ be the reaction Jacobian at
equilibrium and let $S$ contain $\gamma$ times the four association
columns of the stoichiometric matrix. Write $C$ for the symmetric
polarization of the four association rates. For a spatial wave number
$k$ and physical temporal frequency $\omega$ set
\[
 M(k,\omega)=k^2D-\gamma J+(-1/5+i\omega)I,\qquad
 P=(1,50,1,1)^T,\qquad g v=2P^TC(B,v),
\]
where $B=(7.30,0.0222,0,0.385,0,0.168,1.94,0,0)^T$.
The five nonzero entries bound the respective species' Fourier
coefficient sums for $u$ by Lemma~\ref{bridge:estimates}.
Only these species occur as reactants in $C$.

We first verify, simultaneously for
$0.69485\le\sigma\le0.70488$, $k\ge8$ and $\omega\in\R$,
\begin{equation}\label{eq:stripe-transverse-gain}
 M(k,\omega)\text{ invertible},\qquad
 g\,|M(k,\omega)^{-1}S| < (99/100)P^T
\end{equation}
entrywise. Complex conjugation reduces to $\omega\ge0$. The exact
model gives $\min D_{ii}>0.13$, $\|\gamma J\|_\infty<31581$,
$g\mathbf1<7/10$ and $|S_{ij}|\le30000$. For $k\ge700$ or
$\omega\ge60000$, diagonal inversion and geometric summation
give the column bound $(7/10)30000/(60000-1/5-31581)<0.95$.

For the compact rectangle the integer verifier
\path{code/stripe_transverse_transfer.py} uses the model and strict
majorant check of \path{code/finite_amplitude_channel_tail.py}.
Use coordinates $(400k,400\omega)$ starting with
$[3200,280000]\times[0,24000000]$. On each rectangle bound $k^2D$
by the endpoint extrema, rounded out to the common rational grid
for $\gamma J$ and the endpoint diffusivities. Denote the midpoint
symbol by $M_c$ and the complex diagonal radii by $r_j$, using
the Euclidean length of the two half-widths. Choose a dyadic test
matrix $Z$ by rounding an approximate inverse of $M_c$ to units
of $2^{-68}$. With entrywise absolute values form upper bounds
\[
 E\ge |I-ZM_c|+|Z|\diag(r),\qquad Y\ge|ZS|.
\]
Integer square roots rounded upwards suffice. A proposed positive
matrix $H$ on the same dyadic grid must satisfy
\[
 H>Y+EH,\qquad gH<(99/100)P^T .
\]
Only the proposals use floating point. Each column gives a weighted
maximum norm in which $E$ contracts. Thus $ZM$ is invertible and
$|M^{-1}S|\le (I-E)^{-1}Y\le H$. If the check fails on
$[n,k']\times[a,b]$, bisect at the integer midpoint in the first
coordinate when
$(k'-n)(a+b+200)\ge(b-a)(n+k')$ and otherwise in the second,
always choosing a splittable side. An unresolved unit cell fails
the certificate. On the reference run the $458$ accepted leaves
cover the entire rectangle. This proves \eqref{eq:stripe-transverse-gain}.

For each fixed $\sigma$, all eigenvalues of $\gamma J-k^2D$ have
real part less than $-1/5$ for large $k$ by diagonal dominance.
Continuity in $k$ and \eqref{eq:stripe-transverse-gain} extend this
to every $k\ge8$. Now consider the periodic variational homotopy
\[
 v_t=D\Delta v+\gamma Jv+2sSC(u,v),\qquad 0\le s\le1 .
\]
The transverse cosines are invariant because $u$ is independent of
the transverse variable. For transverse index $r\ge1$ and longitudinal
index $n\ge0$, the wave number
$k=\sqrt{(n/4)^2+(r\pi/\ell)^2}$ is at least eight.
If the period map had a multiplier of modulus $e^{-T/5}$ in this
sector, a nonzero solution would have the form
$e^{(-1/5+ib)t}p(t)$ for real $b$ and periodic $p$. Its Fourier
coefficients are absolutely summable by parabolic smoothing and
even extension. With $y=2sC(u,p)$, the mode equations give
\[
 p_{nm}=M(k,b+m\Omega)^{-1}S y_{nm}.
\]
In the norm $\|y\|_P=\sum_{n,m}P^T|y_{nm}|$, cosine multiplication
has total weight one and therefore
\[
 \|y\|_P\le s\sum_{n,m}g|p_{nm}|
          \le (99s/100)\|y\|_P .
\]
This forces $y=p=0$, a contradiction.
The period maps are compact and continuous in operator norm in $s$
by parabolic smoothing and variation of constants. They preserve the
zero-transverse-average space, on which a nonzero eigenvector must
have a nonzero projection to some $r\ge1$. At $s=0$ the spectrum
on this space is inside the stated circle. The absence of boundary
spectrum throughout the homotopy preserves this conclusion at $s=1$.

The complementary space consists exactly of the one-dimensional
perturbations, with their original mass constraints. Theorem~\ref{thm:stripe-arc-stability}
gives a simple phase multiplier and strict decay on the quotient
throughout the branch. The transverse estimate gives the same conclusion
on the full rectangle. For example, on the even extension in $H^2$
the quadratic reaction is smooth by the algebra property, and
smoothing identifies the nonzero spectrum with that just computed.
A local return map transverse to the orbit has spectral radius below
one, hence some iterate is a contraction. This gives the asserted
local exponential orbital stability.
\end{proof}

\section{Numerical illustration beyond onset}\label{sec:numerics}

The proof of Theorem~\ref{thm:hopf} is independent of time integration.
Two nonlinear calculations test whether the standing wave is visible
without imposing the $n\equiv0\pmod4$ symmetry of the critical harmonic.  Both use
\begin{equation}\label{eq:simsigma}
 \sigma=\sigma_H+10^{-4},
\end{equation}
which lies inside the rigorously certified single-mode interval \eqref{eq:postonsetwide}; in particular, every admissible mode other than $n=4$ is Hurwitz there.  It is also more than $0.0114$ below the lower enclosure for the next crossing $\sigma_5$.

The first calculation is a cosine--Galerkin projection on the \emph{full}
Neumann basis $\cos(nx/4)$, $n=0,\ldots,40$, with quadratic products evaluated on
a de-aliased $161$-point cosine grid.  A symmetry-restricted stripe was used only
as an initial seed, rescaled by the Hopf square-root law, after which visible
perturbations were inserted so that the measured critical projections obeyed
$A_3(0)=A_5(0)=0.0400\,A_4(0)$; the subsequent integration retains every mode.
Writing $A_n=|\widehat p^{*}U_n|$ for the projection of coefficient $U_n$ on a
normalized left critical eigenvector, the run ends at
$A_4(1800)=0.2552$ while the seeded competitors decay from
$A_3(0)=A_5(0)=1.05\times10^{-2}$ to late-window maxima
\begin{equation}\label{eq:competitordecay}
 \max_{t\ge900}A_3(t)=1.10\times10^{-5},
 \qquad
 \max_{t\ge900}A_5(t)=8.32\times10^{-7}.
\end{equation}
The illustrated standing wave is therefore not sustained by deleting its nearest
admissible competitors.  Although mode $n=5$ crosses at a lower $\sigma$ than
$n=3$, it decays faster at \eqref{eq:simsigma} --- scaled linear growth rates
$-0.01032$ against $-0.00763$ in the numerical calculation.
The order of the crossings alone does not determine decay rates
at the simulation parameter.

The second calculation discretizes the nine-species PDE directly in physical
space with a second-order Neumann finite-difference Laplacian on $N_x=129$ nodes
and the same BDF integrator, with no cosine projection.  A dense continuation
initialized from the end of the long relaxation run used relative tolerance
$2\times10^{-8}$ and absolute tolerance $2\times10^{-11}$; periods were extracted
by quadratic interpolation of successive maxima of the boundary $S_0$ trace.

The raw period difference is quantitatively explained by second-order
finite-difference dispersion.  With $h=\pi/32$ the discrete $k=1$ Neumann mode
has effective continuum parameter
$\nu_{\rm FD}=4h^{-2}\sin^2(h/2)=0.999197067539231$, and the local secant of
$\omega^2$ between the certified pairs $(\nu_c,\omega_c^2)$ and $(1,\omega_H^2)$
predicts $\Delta T_{\rm FD}^{\rm lin}\approx+0.0036939$ against an observed raw
increase of $0.0037306$, within about $1\%$.  The adjusted periods then differ by
$3.7\times10^{-5}$, the predicted finite-difference onset shift is
$7.3\times10^{-9}$ --- four orders below the simulation distance $10^{-4}$ ---
and the observed Galerkin shift of $-0.001265$ from $T_H$ is consistent
with nonlinear detuning at \eqref{eq:simsigma}. The finite run does not
establish convergence to a limiting period.

\begin{table}[H]
\centering
\small
\caption{Independent nonlinear diagnostics at $\sigma=\sigma_H+10^{-4}$.  The adjusted period subtracts the leading finite-difference $k=1$ dispersion shift $\Delta T_{\rm FD}^{\rm lin}\approx+0.0036939$ derived in the text; it is a diagnostic correction, not a rigorous error enclosure.}
\label{tab:numericalvalidation}
\begin{tabular}{@{}lcccc@{}}
\toprule
method & resolution & raw $T_{\rm num}$ & adjusted $T_{\rm num}$ & min. concentration\\
\midrule
full Neumann Galerkin & $0\le n\le40$ & $6.092535$ & $6.092535$ & $8.0441\times10^{-4}$\\
finite differences & $N_x=129$ & $6.096265$ & $6.092571$ & $8.0437\times10^{-4}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/oscillatory_stripes_full.png}
\caption{\textbf{Nonlinear standing stripes in the full Neumann basis.}
Cosine--Galerkin calculation with every mode $0\le n\le40$ at $\sigma=\sigma_H+10^{-4}$.  (A) Space--time plot of the relative $S_0$ deviation over times $30$--$60$ of a dense continuation initialized from the state reached after the $1800$-unit relaxation.  Alternating bands remain fixed while their amplitudes reverse.  (B) Four phases of one cycle.  The numerical trajectory illustrates the standing-wave profile. The continuation proof is independent of this integration.}
\label{fig:stripes}
\end{figure}

The same projection was also run at the equal-substrate point of
Theorem~\ref{thm:equalsub}, whose critical mode is $n=1$.  At
$\mu=0.353$, which is $5.04\%$ below $\widetilde\mu_H$, the scaled growth rates
are $+4.30\times10^{-5}$ for $n=1$ against $-6.53\times10^{-3}$ and
$-2.41\times10^{-2}$ for $n=2$ and $n=3$; the critical projection levels off at
$A_1=8.36\times10^{-2}$, with the persistent $n=2,3,4$ content
$3.2\times10^{-3}$, $4.3\times10^{-4}$ and $3.2\times10^{-5}$ forming the
expected slaved hierarchy.  The measured period is
$419.96$ against the onset value $2\pi/\widetilde\omega_H=403.89$, a nonlinear
shift of $+3.98\%$, and the smallest concentration reached is $0.0622$ against a
smallest equilibrium value of $0.0680$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/equal_substrate_stripes.png}
\caption{\textbf{Standing stripes at the equal-substrate point.}
Cosine--Galerkin calculation with every mode $0\le n\le20$ at $\mu=0.353$, one
part in twenty below the certified onset $\widetilde\mu_H$ of
Theorem~\ref{thm:equalsub}.  (A) Relative $S_0$ deviation over one period of the
saturated oscillation; the node stays fixed at $x=2\pi$ while the bands reverse
sign, which is the standing-wave signature.  (B) Four phases of one cycle.
(C) Mode amplitudes $A_n$ over the whole integration: mode $n=1$ saturates while
$n=2,3,4$ settle one, two and three orders below it as slaved harmonics, all
three being linearly stable at this $\mu$.  This computation does not certify
that the simulated state lies on the local branch.}
\label{fig:equalsubstripes}
\end{figure}

\section{Interpretation and limitations}\label{sec:bio}

\subsection{Chemical relaxation and spatial recurrence}

For every member of the open set in
Theorem~\ref{thm:global-relaxation-and-waves}, spatially uniform
data relax to equilibrium, even if a species is initially absent.
A perturbation with spatial structure can have quite different
dynamics at those same masses. The weighted terminal coordinate
$S_2+Q_2/(1+b)$ controls the homogeneous limit, while the
diffusivities are chosen using the relative phases of several
chemical responses. The orbital stability result is local. It
does not specify which distant initial conditions approach a wave.

In the analytical family \eqref{eq:rational-designed-diffusion} gives
\[
 \frac{d_{Q_1}}{d_F}=\frac{14526}{53},\qquad
 \frac{d_{Q_2}}{d_F}=\frac{1620}{53},\qquad
 \frac{d_{S_1}}{d_{S_0}}=\frac{30894231}{226589}.
\]
Thus neither phosphatase complex satisfies \eqref{eq:passivecaps}.
The chemical sink also relaxes slowly near the singular limit.
Let $g$ denote minus the largest real part of a homogeneous
eigenvalue on the mass leaf, and let $\omega$ be the Hopf frequency
in the same time units. The leakage derivative in the proof of
Theorem~\ref{thm:analytical-stripe-family} gives
\[
 \lim_{b\downarrow0}\lim_{\delta\downarrow0}\lim_{\eps\downarrow0}
 \frac{g}{b\omega}=\frac{51033}{54092}.
\]
Indeed, in slow time the other homogeneous eigenvalues stay away
from the imaginary axis or escape to the left in these successive
limits, while $\omega/\eps$ tends to one.

Slow chemical relaxation relative to the oscillation is avoidable.
For the two passive examples use reaction time and write
$p(z)=\det(zI-J)/z^3$. The following enclosures refer to the
upper mode-one Hopf edge in each example.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Point & $(l,u)$ enclosing $g$ & $g/\omega$ \\
\midrule
Balanced passive & $(0.00225533603,0.00225533604)$ & $(0.0584818,0.0584819)$\\
Equal substrate & $(0.02313418115,0.02313418116)$ & $(1.4870810,1.4870811)$\\
\bottomrule
\end{tabular}
\end{center}
In each row, exact substitution in $p(z-l)$ gives six positive
Hurwitz determinants, and $p(-u)<0$.
Hence every root of $p$ lies strictly to the left of $-l$.
Since $p(-l)>0$, there is also a real root in $(-u,-l)$.
Combining these bounds with \eqref{eq:constrainedomega} and the
squared frequency preceding \eqref{eq:equalspeed} gives the last
column. The calculation is in \path{code/chemical_relaxation.py}.

Theorem~\ref{thm:passive-global-sink} obtains global attraction
together with all four passive inequalities and a stable standing wave
at the equal-substrate point. The proof uses a different metric on
the homogeneous leaf. It also covers perturbations of the reaction
coordinates by relative errors up to $10^{-6}$, with masses determined
by each perturbed equilibrium. The wave conclusion uses the smaller
joint box of Proposition~\ref{prop:jointbox}.

The three exact examples quantify other aspects of this distinction.
At the wide-interval point, the nondimensional scales near onset are
\begin{equation}\label{eq:scales}
 \lambda_*=2\pi,
 \qquad T_*=2\pi/\Omega_H.
\end{equation}
The factor $\gamma=30000$ in \eqref{eq:pde} was chosen only to place $\Omega_H$ near one; it fixes the displayed time unit and is not a calibrated biochemical prediction.  Under $x=L_0\hat x$ and $t=T_0\hat t$, the dimensional scales would be $2\pi L_0$ and $T_0T_*$ only after $L_0$ and $T_0$ were fitted independently.

The constrained examples show that comparable catalytic currents, passive complex mobility and even equal substrate mobilities are consistent with the effect. The mechanism of tissue-scale ERK waves can involve receptor feedback, mechanics and intercellular communication \cite{AokiEtAl2017}.

\subsection{What the parameter points do not represent}

At the wide-interval point the second catalytic cycle is nearly dormant,
$\beta/\alpha\approx1.17\times10^{-5}$, and the effective mobilities at $\sigma_H$ obey
\begin{equation}\label{eq:mobilityinversion}
 \frac{d_{S_1F}}{d_F}\approx593.6,
 \qquad
 \frac{d_{S_1F}}{d_{S_1}}\approx5.82,
 \qquad
 \frac{d_{S_1}}{d_{S_0}}\approx103.4 .
\end{equation}
The first two ratios violate the passive bounds in \eqref{eq:passivecaps}.
The third gives a spread of two orders of magnitude among the
phosphoforms. The slowest reaction eigenvalue in absolute value on
the fixed-mass space is
$7.5\times10^{-8}$ of the reaction scale $\max_i|J_{ii}|$, that is $0.217\%$ of
the unscaled Hopf frequency.

At the point in Theorem~\ref{thm:constrained}, the ratio is
$\widehat\beta/\widehat\alpha\approx1.02415$. The point has strict passive caps
\eqref{eq:passivecaps} on all four complexes, and a homogeneous stability margin
of $8.2\times10^{-5}$ of its reaction scale. This ratio exceeds
the corresponding wide-interval ratio by three orders of magnitude.
The caps \eqref{eq:passivecaps} compare each complex with its free
partners. The free species themselves have widely varying mobilities,
\begin{equation}\label{eq:freespread}
 \frac{\widehat d_{S_1}}{\widehat d_{S_0}}\approx20.2,
 \qquad
 \frac{\widehat d_{S_1}}{\widehat d_{S_2}}\approx3.41,
 \qquad
 \frac{\widehat d_K}{\widehat d_{S_0}}\approx222.1,
 \qquad
 \frac{\widehat d_F}{\widehat d_{S_0}}\approx222.8 .
\end{equation}
The third point (Theorem~\ref{thm:equalsub}) has
$d_{S_0}=d_{S_1}=d_{S_2}$ with both free enzymes slower than the
substrate. Some complexes are orders of magnitude less mobile than
their free partners. Whether effective mobilities in a biochemical
realization satisfy these bounds remains open.

The reaction and transport neighborhoods in
Proposition~\ref{prop:constrainedbox} and the separate checks for
Theorem~\ref{thm:equalsub} control linear instability. Only the
smaller joint box of Proposition~\ref{prop:jointbox} also controls
the nonlinear sign under simultaneous perturbations.
The cross-diffusion example in Appendix~\ref{sec:cross-diffusion}
requires a different interpretation. Strong ellipticity alone does
not ensure invariance of the nonnegative concentration cone.
The proof gives positive stationary states near a positive
equilibrium. The model omits noise, advection, membrane exchange,
crowding and intercellular coupling.

The critical eigenvector clarifies the dynamical core of the wide-interval point.  Free
kinase $K$ and $S_0$ carry the largest fractional oscillations and are nearly
antiphase, while the normalized fractional amplitude of $S_2$ is only
\begin{equation}\label{eq:S2small}
 \frac{|q_{S_2}|/c^*_{S_2}}{|q_{S_0}|/c^*_{S_0}}\approx5.09\times10^{-4}.
\end{equation}
We therefore read the critical eigendirection as a substrate--kinase
sequestration oscillation embedded in the dual cycle.

\subsection{Which species oscillate when substrate mobilities coincide?}

The equal-substrate point has a different critical response.  With
$q_{S_0}=1$, define the dimensionless fractional-amplitude ratio
\[
 A_i=\frac{|q_i|/c_i^*}{|q_{S_0}|/c_{S_0}^*},\qquad
 \phi_i=\arg(q_i/q_{S_0}).
\]
Figure~\ref{fig:equal-mechanism} is generated from an interval enclosure of
the critical eigenvector at the exact rational point.  Here $S_2$ has the
largest fractional response and is nearly antiphase to $S_0$.  Free
phosphatase and $S_1F$ follow approximately the $S_0$ phase, whereas free
kinase has a very small fractional response.  Thus the weak $S_2$ signal of
the wide-interval example is not a property of the network topology.

The phase pattern is consistent with redistribution between phosphorylation
states coupled to enzyme binding and release.  It is a linear eigendirection,
not a causal elimination of the other species: a small fractional kinase
response does not prove that kinase dynamics can be removed.  For this
parameter point, $S_0$ and $S_2$ are informative complementary reporters near
onset.  Absolute concentrations, detector response, and finite-amplitude
behaviour still require separate analysis before an experimental prediction.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/equal_substrate_mechanism.png}
\caption{\textbf{The largest fractional response occurs in the doubly phosphorylated
substrate.} Critical Neumann-mode response at the upper Hopf edge of
Theorem~\ref{thm:equalsub}.  Panel A shows $A_i$, normalized by the fractional
$S_0$ response; the source intervals are narrower than the printed digits.
Panel B gives numerical phases in degrees relative to $S_0$, with the
convention $\Rea(qe^{i\omega t})$.  The JSON source and figure are generated
by \protect\path{equal_substrate_mechanism.py}.  This is an infinitesimal mode
comparison, not a nonlinear simulation or a calibrated reporter forecast.}
\label{fig:equal-mechanism}
\end{figure}

\subsection{Open questions}\label{sec:discussion}

How far beyond $\sigma_H+0.01$ does the stable branch of
Theorem~\ref{overview:finite} extend? At a fixed parameter on the
branch, what is the first transverse wave number, if any, at which
the stripe loses stability as the rectangle widens?

On the periodic domain the ordering of standing- and travelling-wave
stability differs between examples. Can one follow a change of
selection along a path of positive parameters? No certified path yet
joins all three examples or the regular and singular families.
Other open problems include quantifying the open set in
Theorem~\ref{overview:wave} and testing persistence in domains with
additional critical directions.

\section{Reproducibility}\label{sec:repro}\label{sec:reproducibility}

In the extracted archive, run \texttt{make} for the standard replay
or \texttt{make} followed by a target below to check one proof.
Appendix~\ref{app:replay} gives the local spectral and nonlinear
checks and separate commands for recomputing the stored phase covers.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Calculation & Target\\
\midrule
Design, cubic signs, finite member & \texttt{analytical-family-certificates}\\
Global convergence identities & \texttt{global-convergence-reduction-verify}\\
Passive sink and joint bounds & \texttt{equal-substrate-joint-certificates}\\
Trapping and endpoint stability & \texttt{finite-amplitude-trapping-verify}\\
Continuation and endpoint match & \texttt{finite-amplitude-bridge-verify}\\
Floquet and transverse bounds & \texttt{wave-stability-verify}\\
Regular current limit & \texttt{regular-beta-certificates}\\
Singular current limit & \texttt{singular-hopf-certificates}\\
\bottomrule
\end{tabular}
\end{center}

The replay checks identities and enclosures. For example, in
Section~\ref{sec:global-chemical-convergence} it verifies the reduced
field, uniqueness polynomial, boundary chart and transverse stability
identities. The passage from these estimates to convergence on the
whole mass leaf is analytical. Likewise the continuation proof uses
the contraction and endpoint bounds to identify the branches.
The numerical integrations in Section~\ref{sec:numerics} play no role
in these arguments.

\appendix

\section{Exact equilibrium, kinetic constants, and totals}\label{app:data}

\subsection{Wide-interval point and transport neighborhood}\label{sec:data}

The model inputs in \eqref{eq:hdata}--\eqref{eq:fluxdata} and
\eqref{eq:D1data}--\eqref{eq:mu0} are exact rational numbers.  Choose
\begin{align}
 h={}&(0.08237,25.51,0.1305,0.2481,0.6827,0.2599,0.03662,1237,1.828)^T,
 \label{eq:hdata}\\
 (p,q,r,s,\alpha,\beta)={}&(0.00758,0.00001243,0.000006836,0.02449,
 0.03128,0.0000003654),\label{eq:fluxdata}
\end{align}
and use \eqref{eq:fluxparam}.  The corresponding positive equilibrium is
$c^*=h^{-1}$ componentwise.  The flux ratios are
\begin{equation}\label{eq:fluximbalance}
 \frac{\beta}{\alpha}=\frac{1827}{156400000}\approx1.1681585678\times10^{-5},
 \qquad
 \frac{q+\beta}{p+\alpha}\approx3.29269\times10^{-4}.
\end{equation}
By \eqref{eq:cyclecurrents}, the first ratio directly compares the two
catalytic currents.  Section~\ref{sec:linearproof} quantifies the small
well-mixed stability margin at this point.  Let
\begin{equation}\label{eq:D1data}
 d^{(1)}=(0.00834,33.5,0.008364,45.81,13.85,0.4285,0.01409,0.4159,268.6)^T
\end{equation}
and
\begin{equation}\label{eq:mu0}
 \mu_0=0.00001456=\frac{91}{6{,}250{,}000}.
\end{equation}
Subsection~\ref{app:wide-rates} lists the associated rate constants and totals.

Define the rational interval
\begin{equation}\label{eq:sigmaint}
 \Sigma_H=
 \left[
 \frac{27{,}810{,}026}{40{,}022{,}365},
 \frac{29{,}277{,}119}{42{,}133{,}709}
 \right].
\end{equation}
Numerically,
\begin{equation}\label{eq:sigmanum}
 0.69486213520865146<\sigma_H<0.69486213520865206.
\end{equation}
The endpoints in \eqref{eq:sigmaint} are Farey neighbours.
Equation~\eqref{eq:sigmanum} rounds them outwards.  Their exact separation is
\begin{equation}\label{eq:sigmawidth}
 |\Sigma_H|=\frac{1}{1{,}686{,}290{,}680{,}401{,}785}
 \approx5.93018\times10^{-16}.
\end{equation}
Thus $\Sigma_H$ isolates the algebraic Hopf point.  For robust mode
exclusion we use the separate rational interval
\begin{equation}\label{eq:sigmarob}
 \Sigma_{\rm rob}=
 \left[\frac{1737}{2500},\frac{883}{1250}\right]
 =[0.6948,0.7064],
 \qquad \Sigma_H\subset\Sigma_{\rm rob}.
\end{equation}
Because $\Sigma_{\rm rob}\subset(0,1)$ and every entry of $d^{(1)}$ is positive, each
\[
 d_i(\sigma)=(1-\sigma)+\sigma d_i^{(1)}
\]
is strictly positive throughout $\Sigma_{\rm rob}$.

For a uniform transport bound, keep the reaction Jacobian fixed and
independently replace every entry $d_i^{(1)}$ and $\mu_0$ by positive
values satisfying
\begin{equation}\label{eq:transportbox}
 (1-10^{-4})\theta\le \widetilde\theta\le(1+10^{-4})\theta,
 \qquad \theta\in\{d_1^{(1)},\ldots,d_9^{(1)},\mu_0\}.
\end{equation}
Exact rational interval arithmetic proves that, for every point in this ten-dimensional box, the $k=1$ dispersion matrix has exactly one Hopf crossing in
\begin{equation}\label{eq:transportboxsigma}
 0.689862135208652<\widetilde\sigma_H<0.699862135208652.
\end{equation}
On four rational subboxes, $\Delta_1,\ldots,\Delta_7$ and $a_9$ remain
positive and $\partial_\sigma\Delta_8<0$.  The endpoint signs of
$\Delta_8$ are opposite.  This proves linear persistence at $k=1$.
For kinetic perturbations, the simple transverse crossing in
Theorem~\ref{thm:hopf}(ii)--(iii) and the spectral gap on the fixed-mass
Neumann space allow application of the implicit function theorem.  A
nearby simple Hopf crossing persists under all sufficiently small
perturbations of $(h,v)$ satisfying \eqref{eq:fluxparam}.  The radius
of this kinetic neighbourhood remains unspecified.

\subsection{Balanced passive point}\label{app:balanced-passive}

\begin{align}
 \widehat h={}&(0.133538,0.0821805,2.35364,4.75332,2.1975,\notag\\
 &\qquad 3.43294,8.36518,0.739554,0.174522)^T,\label{eq:constrainedh}\\
 (\widehat p,\widehat q,\widehat r,\widehat s,
 \widehat\alpha,\widehat\beta)={}&
 (0.00287307,0.137839,1.27523,0.00432604,1,1.02415),
 \label{eq:constrainedflux}\\
 \widehat d={}&(0.0494120,10.9754,0.00258895,1,0.0655277,\notag\\
 &\qquad 0.293118,11.0101,0.00238212,0.277094)^T.
 \label{eq:constraineddiffusion}
\end{align}
As before, these terminating decimals are exact rational numbers, $\widehat c^*=\widehat h^{-1}$, and the twelve positive rate constants are reconstructed by \eqref{eq:kfromflux}.

For Theorem~\ref{thm:constrained}, the two mode-$1$ Hopf values satisfy
\begin{align}
 0.004521903142880&<\widehat\mu_L<0.004521903142890,\label{eq:constrainedlowerbox}\\
 0.096765194397280&<\widehat\mu_H<0.096765194397290.\label{eq:constrainedmubox}
\end{align}
Writing $\widehat J=Df(\widehat c^*)$, the upper endpoint of
\eqref{eq:constrainedmubox} divided by $16$ gives the start of the
certified continuum ray
\begin{equation}\label{eq:constrainedray}
 \widehat J-\xi\diag(\widehat d)\ \hbox{is Hurwitz for every}\quad
 \xi\ge0.006047824649830625.
\end{equation}
At $\widehat\mu_H$, the frequency and crossing speed in unscaled time
($\gamma=1$) satisfy
\begin{align}
 0.0014872356031012&<\widehat\omega_H^2<0.0014872356031036,\label{eq:constrainedomega}\\
 -0.0297337470185&<
 \Rea\frac{d\lambda}{d\mu}(\widehat\mu_H)
 <-0.0297337470160.\label{eq:constrainedspeed}
\end{align}
With $\norm q_2=1$ and $p^Tq=1$, the Neumann and periodic coefficients
in the convention of Section~\ref{sec:normalform} obey
\begin{equation}\label{eq:constrainedl1}
 -0.04621153<\widehat\ell_1<-0.04619238<0,
\end{equation}
\begin{equation}\label{eq:constrainedO2}
 \begin{aligned}
 -0.002168717&<\Rea\widehat c_s<-0.002168394,\\
 -0.001395551&<\Rea\widehat c_c<-0.001394396.
 \end{aligned}
\end{equation}

\subsection{Equal-substrate point}\label{app:equal-substrate}

All entries are exact terminating decimals.  The equilibrium is
$\widetilde c^*=\widetilde h^{-1}$ and the rates are reconstructed by
\eqref{eq:kfromflux}.
\begin{align}
 \widetilde h={}&(1.09,0.0181,14.7,0.59,2.05,7.91,2,0.125,1.45)^T,
 \label{eq:equalh}\\
 (\widetilde p,\widetilde q,\widetilde r,\widetilde s,
  \widetilde\alpha,\widetilde\beta)={}&
 (0.0198,0.21,0.00323,0.00223,1,1.46),\label{eq:equalflux}\\
 \widetilde d={}&(1,0.295,0.0489,1,0.000415,1,0.616,0.0092,0.00361)^T.
 \label{eq:equald}
\end{align}

\begin{proof}[Proof of Theorem~\ref{thm:equalsub}]
The mobility inequalities and current ratio follow by substitution.
The exact calculation in \path{equal_substrate_certificate.py} verifies
the six Hurwitz inequalities for the homogeneous degree-six factor.
For $\widetilde J=Df(\widetilde c^*)$, form the characteristic polynomial
of $\widetilde J-\xi\diag(\widetilde d)$.  After removal of the factor
$\xi^3$, exact real-root isolation gives precisely two simple positive
zeros of $\Delta_8$, with
\begin{equation}\label{eq:equalband}
\begin{aligned}
0.0025980445483058422&<\xi_-<0.0025980445483058423,\\
0.0232326798529969790&<\xi_+<0.0232326798529969791.
\end{aligned}
\end{equation}
For $\xi>0$, $a_9$ and $\Delta_1,\ldots,\Delta_7$ are positive by
coefficient signs.  The sign of $\Delta_8$ is positive, negative and
positive in the three successive open intervals.  Thus the two edges
are simple Hopf points and the Routh count is zero, two and zero,
respectively.  On the closed band, \path{whole_band_nonreal_certificate.py}
verifies positivity of all nine characteristic coefficients, excluding
positive real roots.  At $\widetilde\mu_H=16\xi_+$, every $n\ge2$ has
$\xi=n^2\xi_+>\xi_+$ and is stable.

At this upper crossing the unscaled squared frequency satisfies
\[
 \widetilde\omega_H^2\in
 [0.0002420131510198707693,0.0002420131510198707695].
\]
Interval eigenvector solves with $q_{S_0}=1$ and $p^Tq=1$ yield
\begin{equation}\label{eq:equalspeed}
 \Rea\frac{d\lambda}{d\xi}(\xi_+)\in
 [-0.0387370173517466,-0.0387370173517465].
\end{equation}
In the same normalization, the formulas of Section~\ref{sec:normalform}
give
\begin{equation}\label{eq:equall1}
 \widetilde\ell_1\in
 [-0.288445186360117,-0.288445186360116]\subset(-\infty,0),
\end{equation}
\begin{equation}\label{eq:equalO2}
\begin{aligned}
\Rea\widetilde c_c&\in[-0.005819382281934,-0.005819382281933],\\
\Rea\widetilde c_s&\in[-0.003155169640561,-0.003155169640560].
\end{aligned}
\end{equation}
The fixed-mass Hopf reduction now gives the stable Neumann branch for
$\mu$ just below $\widetilde\mu_H$.  On the circle of length $8\pi$,
the sign of $\Rea(\widetilde c_s-\widetilde c_c)$ reverses the periodic
selection in \eqref{eq:O2ordering}.
\end{proof}

\subsection{Kinetic constants and totals of the wide-interval point}\label{app:wide-rates}

The equilibrium $c^*=h^{-1}$ is
\begin{equation}\label{eq:cstarappendix}
\begin{split}
 c^*\approx(&12.1403423576545,\;0.0392003136025088,\;7.66283524904215,\\
            &4.03063280935107,\;1.46477222791856,\;3.84763370527126,\\
            &27.3074822501365,\;0.000808407437348424,\;0.547045951859956)^T.
\end{split}
\end{equation}
The rate constants obtained from \eqref{eq:kfromflux} are shown in Table~\ref{tab:k}.

\begin{table}[htbp]
\centering
\caption{Mass-action rate constants at the certified parameter point.}
\label{tab:k}
\begin{tabular}{@{}rll@{}}
\toprule
$j$ & reaction role & $k_j$ \\
\midrule
1  & $S_0+K\to S_0K$ & $0.081654913082$\\
2  & $S_0K\to S_0+K$ & $0.00098919$\\
3  & $S_0K\to S_1+K$ & $0.00408204$\\
4  & $S_1+K\to S_1K$ & $0.0000809824832574$\\
5  & $S_1K\to S_1+K$ & $0.000008485961$\\
6  & $S_1K\to S_2+K$ & $0.00000024945858$\\
7  & $S_2+F\to S_2F$ & $0.0000000685395981532$\\
8  & $S_2F\to S_2+F$ & $0.008456132$\\
9  & $S_2F\to S_1+F$ & $0.0004519998$\\
10 & $S_1+F\to S_1F$ & $0.00050669398494$\\
11 & $S_1F\to S_1+F$ & $0.04476772$\\
12 & $S_1F\to S_0+F$ & $0.05717984$\\
\bottomrule
\end{tabular}
\end{table}

The conserved totals at $c^*$ are
\begin{equation}\label{eq:totalsappendix}
 M_K^*\approx9.16680779056321,
 \qquad M_F^*\approx27.8553366094338,
 \qquad M_S^*\approx29.6940707085348.
\end{equation}
At $\sigma_H$, the diagonal entries of $\Diff(\sigma_H)$ are approximately
\begin{equation}\label{eq:Dhappendix}
\begin{split}
(&0.3109330150,\;23.5830193943,\;0.3109496917,\;32.1367722787,\\
 &9.9289784374,\;0.6028862897,\;0.3149284723,\;0.5941310268,\;186.9451073818).
\end{split}
\end{equation}

A convenient phase choice for the critical eigenvector, normalized by $\max_i|q_i|=1$ and with $q_1>0$ real, is
\begin{equation}\label{eq:qappendix}
\begin{split}
q\approx(&1,
-0.00311780-0.00029717i,
0.02130993-0.05818327i,\\
&-0.02549867-0.05152373i,
-0.00718633-0.00008855i,\\
&-0.00010570+0.00012193i,
0.25671762+0.16744664i,\\
&0.000007589+0.000004949i,
0.00163714-0.00354440i)^T.
\end{split}
\end{equation}
This vector is provided only to interpret the leading stripe profile; the proof uses interval-enclosed eigenvectors.

\section{Polynomial certificate for the stationary no-go theorem}\label{app:nogo}

For completeness, define $y_i=1/\eta_i=c_i^*\delta_i$.  The sign polynomial in \eqref{eq:c6H} may be written as
\begin{align}
G(y)={}&y_1y_2y_7-y_1y_2y_8+y_1y_3y_7-y_1y_3y_8
      +2y_1y_5y_7+y_1y_5y_9 \notag\\
&+y_2y_3y_7-y_2y_3y_8+y_2y_4y_7+y_2y_4y_9
 +y_2y_5y_7+y_2y_5y_9 \notag\\
&+y_2y_6y_7+y_2y_6y_8+2y_2y_6y_9+y_2y_7y_8+y_2y_7y_9 \notag\\
&-y_3y_4y_8-y_3y_6y_7-y_3y_6y_8-y_3y_7y_8
 +y_4y_5y_7+y_4y_5y_9 \notag\\
&+y_5y_6y_9+y_5y_7y_9.
\label{eq:Gappendix}
\end{align}
The homogeneous polynomial $H$ is
\begin{equation}\label{eq:HfromG}
 H(\eta)=\left(\prod_{i=1}^9\eta_i\right)
 G(\eta_1^{-1},\ldots,\eta_9^{-1}).
\end{equation}
The certificate proves that $c_1,c_2,c_3,c_4$ in \eqref{eq:degree6} contain respectively 12, 55, 126, and 154 monomials, all with positive coefficients, and factors $c_6$ as in \eqref{eq:c6H}.  The coefficient $c_5$ is decomposed exactly as
\begin{align}
c_5={}&\mathcal A\mathcal B\mathcal C\mathcal D\,\alpha C_\beta
+\mathcal A\mathcal B\mathcal C\mathcal D\,\beta C_\alpha
+\mathcal A\mathcal B\mathcal C\,\alpha\beta C_{\mathcal D}\notag\\
&+\mathcal A\mathcal B\mathcal D\,\alpha\beta C_{\mathcal C}
+\mathcal A\mathcal C\mathcal D\,\alpha\beta C_{\mathcal B}
+\mathcal B\mathcal C\mathcal D\,\alpha\beta C_{\mathcal A}.
\label{eq:c5blocks}
\end{align}
Here $C_\alpha,C_\beta,C_{\mathcal B},C_{\mathcal D}$ are coefficientwise positive.  The two mixed-sign blocks are
\begin{align}
C_{\mathcal A}&=\eta_4\eta_6\eta_9
 (\eta_2\eta_8-\eta_5\eta_7+\eta_5\eta_8),\label{eq:CAappendix}\\
C_{\mathcal C}&=\eta_1\eta_4\eta_5
 (\eta_3\eta_7+\eta_3\eta_9-\eta_2\eta_9).\label{eq:CCappendix}
\end{align}
The exact identities
\begin{align}
(\eta_1+\eta_2+\eta_3)(C_\alpha+C_{\mathcal A})&=H+R_{\mathcal A},\label{eq:RAappendix}\\
(\eta_6+\eta_7+\eta_8)(C_\beta+C_{\mathcal C})&=H+R_{\mathcal C},\label{eq:RCappendix}
\end{align}
have remainders $R_{\mathcal A}$ and $R_{\mathcal C}$ with 75 strictly positive monomials each.  Since $\mathcal A>\alpha$ and $\mathcal C>\beta$, these identities imply \eqref{eq:c5implication}.  The complete positive-block expansions are wholly symbolic: \path{stationary_no_go_certificate.py} constructs all six blocks, asserts \eqref{eq:c5blocks} and \eqref{eq:RAappendix}--\eqref{eq:RCappendix} as polynomial identities, and checks every coefficient sign exactly.

\section{Normal-form convention}\label{app:normalform}

For Theorem~\ref{thm:hopf}, the unscaled crossing speed and the angular
frequency in PDE time satisfy
\begin{align}
 2.0952673152552\times10^{-5}
 &<\Rea\lambda'(\sigma_H)
 <2.0952673152611\times10^{-5},\label{eq:crossing-speed-enclosure}\\
 1.0310784517600777&<\Omega_H<1.0310784517600865.
 \label{eq:freqinterval}
\end{align}
The bilinear normalization $p^Tq=1$ in \eqref{eq:eigenvectors} is
equivalent to the Hermitian pairing with adjoint vector $\bar p$.
The interval code fixes one component of each eigenvector, solves
two nonsingular $8\times8$ systems, and divides the left vector by its
pairing with the right one.  At the Hopf root the matrix has rank eight,
so nonsingularity of the chosen minors guarantees that each omitted row
follows from the other eight.  Replacing $q$ by $bq$ and $p$ by $p/b$
multiplies $p^TG_{21}$ by $|b|^2>0$.  The reported interval cubics use
$q_K=1$ at the wide-interval point, $\norm q_2=1$ at the balanced
passive point, and $q_{S_0}=1$ at the equal-substrate point.

The inverse $J_{\cS}^{-1}$ in \eqref{eq:G21} is computed by the bordered system
\begin{equation}\label{eq:bordered}
 \begin{pmatrix}J&Z\\Z^T&0\end{pmatrix}
 \begin{pmatrix}x\\\lambda\end{pmatrix}
 =\begin{pmatrix}B(q,\bar q)\\0\end{pmatrix},
\end{equation}
where the columns of $Z$ form a basis of $\ker N^T$.
Multiplying the first row by $Z^T$ gives $Z^TZ\lambda=0$ and hence
$\lambda=0$.  The second row puts $x$ in $\cS$, where $J$ is invertible
by homogeneous stability.

\section{Proof of joint local persistence}\label{app:jointbox}

Write $\theta=(h,p,q,r,s,\alpha,\beta,d)$ and let $\Theta$ be the
24-coordinate box in Proposition~\ref{prop:jointbox}.  The flux
parameterization preserves $Nv=0$ identically; all entries stay positive.
For each $\theta$, set $M=J(\theta)-\xi\Diff(\theta)-i\omega I$.
Replace its $S_0$, $K$, and $F$ rows by the total-substrate, total-kinase,
and total-phosphatase rows, respectively.  This is an invertible, constant
row operation $Q$.  Since $Z^TJ=0$, the replacement rows are exactly
$-\xi Z^T\Diff-i\omega Z^T$, which avoids interval cancellation of the
conservation laws.  Partition
\[
 QM=\begin{pmatrix}a&b\\c&B\end{pmatrix},\qquad
 q=\binom{1}{-B^{-1}c},\qquad
 F_\theta(\xi,\omega)=\binom{\Rea(a-bB^{-1}c)}{\Ima(a-bB^{-1}c)}.
\]
The eight-dimensional block $B$ is invertible throughout the boxes below.
Thus $F_\theta=0$ is equivalent to the normalized Hopf eigenpair equation.

Use the exact decimal centre and radii
\[
 \begin{gathered}
 x_0=(0.023232679852996979,\ 0.015556771866804),\\
 r=(10^{-8},\ 5\cdot10^{-9}),\qquad X=x_0+[-r,r].
 \end{gathered}
\]
For a fixed rational approximate inverse $C$ of the two-dimensional
Jacobian, outward-rounded arithmetic proves, uniformly in $\theta\in\Theta$,
\begin{align*}
 \left\|\diag(r)^{-1}(I-C D_xF_\theta(X))\diag(r)\right\|_\infty
       &<1/1000,\\
 \max_i\frac{|(CF_\theta(x_0))_i|+
       \sum_j|(I-CD_xF_\theta(X))_{ij}|r_j}{r_i}&<3/5.
\end{align*}
The residual uses the mean-value enclosure in the 24 original coordinates,
so shared fluxes are differentiated before interval evaluation.  The map
$x\mapsto x-CF_\theta(x)$ is therefore a strict contraction from $X$ into
its interior for every $\theta$.  This proves existence, uniqueness in $X$,
and smooth parameter dependence of the Hopf root.

Every interval solve is validated by a rational preconditioner $R$ satisfying
$\|I-RA\|_\infty<1$.  For homogeneous stability we use a basis of
$\ker Z^T$ and verify six stable similarity disks.  At mode one, seven
disks lie strictly in the left half-plane; the two remaining disks are
disjoint from all others and contain the conjugate Hopf pair.  For modes
$2\le n<18$ all disks lie strictly in the left half-plane.  Positive
rational weights $w_i$ give the tail inequality
\[
 J_{ii}+\sum_{j\ne i}|J_{ij}|\frac{w_j}{w_i}
       -18^2\xi d_i<0\quad(i=1,\ldots,9),
\]
uniformly on $\Theta\times X$; it persists for every $n\ge18$.
Similarity bases and weights are numerical proposals whose defining rational
values are then checked with interval arithmetic; eigenvalue samples are not
proof premises.

Finally, interval left and right eigenvectors with $p^Tq=1$ give
$\Rea(-p^T\Diff q)<0$.  Evaluating \eqref{eq:G21} on the same joint box,
with mean and homogeneous second-harmonic solves restricted to $\ker Z^T$,
gives $\ell_1<-1/10$.  The fixed-mass parabolic Hopf argument in
Section~\ref{sec:normalform} applies at every parameter point.  The complete
uniform bounds and all finite modes are recorded in
\path{data/equal_substrate_joint_certificate.json}; the independent exact
pointwise Routh proof remains the certificate of Theorem~\ref{thm:equalsub}.
The verifier checks the displayed thresholds, the source hashes, and the
complete frozen record without rewriting it.

\section{Sharpness of the diagonal diffusion hypothesis}\label{sec:cross-diffusion}

Cross-diffusion can create a detached stationary band even when the
mobility is symmetric positive definite and the three total densities
diffuse independently.  The general construction of
Villar-Sep\'ulveda et~al.~\cite[Theorem~1]{VillarSepulvedaChampneysKrause2025} starts from a
stable nonscalar reaction matrix and allows a diagonalizable diffusion
matrix.  Here the full Jacobian has three conservation zeros, and we
require Euclidean symmetry of the diffusion matrix in the original
species coordinates.

\begin{theorem}[Stationary onset under symmetric cross-diffusion]
\label{thm:cross-diffusion}
In \eqref{eq:convexJ}--\eqref{eq:kfromflux} take
\[
 h=(8,1,1,1,1,8,1,1,1)^T,\qquad p=q=r=s=\alpha=\beta=1.
\]
With species ordered as in \eqref{eq:speciesorder}, set
\[
 w=(1,-1,1,0,0,-1,1,-1,0)^T,\qquad
 \Diff_\theta=I-\tfrac{\theta}{2}ww^T,\qquad
 0\le\theta\le 33/100 .
\]
The well-mixed equilibrium is linearly asymptotically stable on its mass
leaf.  For $c_t=f(c)+\Diff_\theta c_{xx}$ there is a first critical
contrast $0<\theta_*<33/100$.  The dispersion matrix $J-\mu\Diff_\theta$
is Hurwitz for every $\mu=k^2>0$ when $\theta<\theta_*$.  At $\theta_*$
the only neutral wave strength is $\mu_*\in(25,26)$, where a simple real
eigenvalue crosses zero as $\theta$ increases, with stable remaining
spectrum.  For $\theta_*<\theta\le33/100$ there are two simple stationary
cutoffs.  The spectrum is Hurwitz outside the cutoffs, with exactly one
unstable eigenvalue, real and simple, between them.  At $\theta=33/100$
the cutoffs lie in $(9,10)$ and $(250,270)$.
\end{theorem}

\begin{proof}
Since $w^Tw=6$, the diffusivity in direction $w$ is $1-3\theta\ge1/100$,
and every orthogonal direction has unit diffusivity.  Direct substitution
gives $Z^Tw=0$ for the conservation matrix of Section~\ref{sec:normalform},
so $Z^T\Diff_\theta=Z^T$.  The three totals satisfy scalar heat equations
with unit diffusivity and conserved integrals under no flux.  Equivalently,
the quotient by $\ker Z^T$ contributes the factor $(z+\mu)^3$ to the
characteristic polynomial.

The reaction data are invariant under \eqref{eq:sigma} and $w$ is
antisymmetric.  To split $\ker Z^T$ into the two invariant sectors, for
$e=\pm1$ write
\[
 L_e(a,b,c)=
 (a,-b-c,b,-(1+e)(a+b+c),c,ea,-e(b+c),eb,ec)^T .
\]
Each map is injective with image in $\ker Z^T$, and the two images span
this six-dimensional space.  Substituting into \eqref{eq:convexJ} gives
$JL_\pm=L_\pm B_\pm$ with
\[
 B_+=\begin{pmatrix}-16&3&3\\16&-4&-2\\-4&-6&-8\end{pmatrix},
 \qquad
 B_-=\begin{pmatrix}-16&3&1\\16&-4&-2\\0&-2&-4\end{pmatrix}.
\]
Diffusion is the identity on the symmetric sector.  In the other sector
$w=L_-(1,1,0)$ and $w^TL_-(a,b,c)=2(a+2b+c)$, so the diffusion matrix
in these coordinates is $I-\theta u\ell^T$ with
$u=(1,1,0)^T$, $\ell=(1,2,1)^T$.  Define
\begin{align*}
 P(t)&=\det(tI-B_-)=t^3+24t^2+92t+32,\\
 Q(t)&=\ell^T\operatorname{adj}(tI-B_-)u=3t^2+81t+214 .
\end{align*}
The rank-one determinant identity and the determinant of $tI-B_+$ give,
with $t=z+\mu$,
\begin{equation}\label{eq:cross-diffusion-factor}
 \det(zI-J+\mu\Diff_\theta)=
 t^3(t^3+28t^2+176t+248)\bigl[P(t)-\theta\mu Q(t)\bigr].
\end{equation}
Both reaction cubics are Hurwitz by the cubic Routh--Hurwitz criterion.
This proves homogeneous stability on the mass leaf, and the factors
outside the brackets are stable for every $\mu>0$.

Write the bracket as $z^3+a_1z^2+a_2z+a_3$.  Uniformly in the stated
contrast range,
\begin{align*}
 a_1&=24+(3-3\theta)\mu\ge24+2\mu,\\
 a_2&=92+(48-81\theta)\mu+(3-6\theta)\mu^2\ge92+21\mu+\mu^2,\\
 a_3&=P(\mu)-\theta\mu Q(\mu)\le P(\mu).
\end{align*}
The product of the two lower bounds exceeds $P(\mu)$ coefficientwise.
Hence $a_1a_2-a_3>0$, and $a_3>0$ is equivalent to stability.  At
$a_3=0$ the zero root is simple and the other roots are stable.
For $a_3<0$ the Routh column has one sign change, giving a single
right-half-plane root counted with multiplicity, necessarily real.

It remains to minimize $R(\mu)=P(\mu)/[\mu Q(\mu)]$ on $\mu>0$.  Its
derivative satisfies
\[
 [\mu Q(\mu)]^2 R'(\mu)
 =9\mu^4-124\mu^3-2604\mu^2-5184\mu-6848 .
\]
The signs at $25$ and $26$ are respectively negative and positive, and
Descartes' rule gives exactly one positive root counted with multiplicity.
Thus $R$ has a unique nondegenerate minimum $\theta_*=R(\mu_*)>0$.
Its limits at zero and infinity are $+\infty$ and $1/3$.  At
$\theta=33/100$,
\[
 100a_3=\mu^3-273\mu^2+2138\mu+3200
\]
has signs $+,-,-,+$ at $9,10,250,270$, respectively.  This proves both
the upper bound on $\theta_*$ and the two endpoint brackets.  The strict
signs of $R'$ on either side of $\mu_*$ give the asserted two transverse
cutoffs for each $\theta>\theta_*$ in the range.  At every neutral point
the simple eigenvalue satisfies $\partial_\theta z=\mu Q(\mu)/a_2>0$,
which gives the direction of onset.
\end{proof}

The program \path{code/cross_diffusion_certificate.py} checks
\eqref{eq:cross-diffusion-factor} directly in nine species and verifies
the Hurwitz signs, minimum and cutoff brackets.

\subsection{Stable stationary patterns at the cross-diffusion onset}

\begin{theorem}[Supercritical stationary branches]\label{thm:cross-stable}
Use the data of Theorem~\ref{thm:cross-diffusion} on $(0,\pi)$ with
\[
 c_t=f(c)+\delta\Diff_\theta c_{xx},\qquad
 c_x(0,t)=c_x(\pi,t)=0,\qquad
 \int_0^\pi Z^T(c-c^*)\,dx=0 .
\]
Consider either of the following paths through a critical point
$(\delta,\theta)=(m,\theta_0)$.
\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=2.4em]
\item Take $m=\mu_*$ and $\theta_0=\theta_*$.  Fix $\delta=m$ and
increase $\theta=\theta_0+\tau$.
\item Fix $\theta=\theta_0\in(\theta_*,33/100]$, let $m$ be its upper
stationary cutoff, and decrease $\delta=m-\tau$.
\end{enumerate}
In both cases the homogeneous state is locally stable for small
$\tau<0$.  For every sufficiently small $\tau>0$ two reflected, positive,
nonconstant stationary solutions bifurcate from $c^*$.  Both are locally
exponentially stable in $H^1$ on the full fixed-mass leaf.
\end{theorem}

\begin{proof}
Neumann mode $n$ has wave strength $\mu=n^2\delta$.  At $\tau=0$ only
mode one is critical, since $m\ge\mu_*>25$ and every $n\ge2$ lies
strictly above the neutral set.  The simple eigenvalue has derivative
with respect to $\tau$ equal to $mQ(m)/a_2$ in (i) and
$mQ(m)R'(m)/a_2$ in (ii), both positive by
\eqref{eq:cross-diffusion-factor}.  Denote this derivative by $\kappa$.
Orthogonal diagonalization of $\Diff_\theta$ gives the same sectorial
Neumann framework as in Section~\ref{sec:normalform}, with a uniform
high-mode gap near the critical point.  The homogeneous mass restriction
leaves a strictly stable complement to the one-dimensional center.

The pointwise mass deviations satisfy independent heat equations.
Hence the subspace $Z^T(c-c^*)=0$ pointwise is invariant and contains
the center eigenspace.  We can compute the reduced equation in that
subspace, retaining the stable mass modes in the full stability argument.
Use the maps $L_\pm$ above.  Right and left nullvectors in the
antisymmetric coordinates are
\begin{align*}
 q&=\operatorname{adj}(mI-B_-)u
   =(m^2+11m+22,\ m^2+36m+128,\ -2m-64)^T,\\
 p^T&=\ell^T\operatorname{adj}(mI-B_-)
   =(m^2+40m+108,\ 2m^2+41m+106,\ m^2+17m-18).
\end{align*}
Indeed $P(m)=\theta_0mQ(m)$, and $p^Tq>0$ since
$p_2>p_3>0$ and $g:=q_2+q_3=(m+2)(m+32)>q_1>0$.

Use unnormalized cosines.  For the first cosine coefficient $v_1^-$
in the antisymmetric coordinates put $a=p^Tv_1^-/(p^Tq)$, so the leading
perturbation is $a L_-q\cos x$.  The four association
rate constants are $16,2,16,2$ in reaction order.  Substitution gives
quadratic forcing $16q_1gL_+(1,-1,0)\cos^2x$ at order $a^2$.
Since $\cos^2x=(1+\cos 2x)/2$, the coefficient of $a^2$ on the
center manifold at $\tau=0$ is
\begin{align*}
 &8q_1g L_+\bigl(y(0)+y(4m)\cos 2x\bigr),\\
 y(t)&=(tI-B_+)^{-1}(1,-1,0)^T
 =\frac{1}{t^3+28t^2+176t+248}
 \begin{pmatrix}(t+2)(t+7)\\-t^2-8t-4\\2t-4\end{pmatrix}.
\end{align*}
For a symmetric response $y=(A,B,C)^T$, the mixed quadratic term
between $L_+y$ and $L_-q$ has antisymmetric coordinates
\[
 H(y)=(h_\times,-h_\times,4g(A+B+C))^T,\qquad
 h_\times=16\bigl[gA+q_1(B+C)\bigr].
\]
Thus for $t\ge0$,
\begin{align*}
 p^TH(y(t))={}&\frac{4(m-1)(t+2)}{\det(tI-B_+)}
 \Bigl[3(m+18)g\\
 &\hspace{6em}{}-4(m+2)\bigl\{3g+(t+4)(g-q_1)\bigr\}\Bigr]<0 .
\end{align*}
The bracket is bounded above by $(30-9m)g$.  Projecting onto $\cos x$
and using $\cos x\cos 2x=(\cos x+\cos 3x)/2$ gives the cubic coefficient
\[
 G=\frac{8q_1g}{p^Tq}\,p^T\bigl[H(y(0))+\tfrac12 H(y(4m))\bigr]<0 .
\]
An $H^1$ norm cutoff preserves reflection $x\mapsto\pi-x$, so the
center-manifold graph transform can be performed on reflection-invariant
graphs.  Reflection reverses $a$, making the reduced field odd.
In the scalar equation
\[
 \dot a=a\bigl[\kappa\tau+Ga^2+
 O(\tau^2+|\tau|a^2+a^4)\bigr],
\]
the reflected equilibria satisfy $a^2=-\kappa\tau/G+O(\tau^2)$
and have linearization $2Ga^2+O(a^4)<0$.  The stable complement gives
exponential stability on the integrated-mass leaf by parabolic
center-manifold reduction \cite{Henry1981}.  The embedding
$H^1(0,\pi)\hookrightarrow C^0([0,\pi])$ gives positivity by closeness
to $c^*$.
\end{proof}

\section{Persistence of onset as one catalytic current vanishes}
\label{sec:regular-chart}

This family varies one catalytic current while leaving the other reaction
coordinates fixed.  The main issue is uniformity as that current vanishes:
an additional conservation law appears at the endpoint.  We state the
continuum and fixed-domain results separately, then prove them by covering
the long-wave corner, a compact wave-number band, and the high-wave tail.

\subsection{Parameter data}

Use the exact wide-interval inputs~\eqref{eq:hdata},
\eqref{eq:fluxdata}, \eqref{eq:D1data} and \eqref{eq:mu0}. Write
$(q_*,r_*,\beta_*)$ for the reference values of $(q,r,\beta)$
in~\eqref{eq:fluxdata} and $D(\sigma)=\Diff(\sigma)$ as
in~\eqref{eq:diffpath}.

The PDE is $c_t=f_\eta(c)+\mu_0D(\sigma)c_{xx}$ with the domains and
mass conventions of Section~\ref{sec:common-model}. At unit
current fraction the chemical parameters and diffusion matrix
coincide with those of the wide-interval point. Here the same
wave number $k=1$ has Neumann index one on $(0,\pi)$ and time is
measured in reaction units.
At $\eta=0$, the two
second-cycle catalytic rates vanish and the additional mass
$\int(S_2+S_2F)\,dx$ is fixed as well; this endpoint has nonnegative
reaction rates and positive concentrations.
Fix the other data with $q_{\!f}=q_*$ and
$r=r_*$.  Let
\begin{equation}\label{eq:eta-chart}
 \beta=\eta\beta_*,\qquad 0\le\eta\le1,
 \qquad \beta_*=3.654\times10^{-7},
\end{equation}
and write $\zeta=k^2$.  The dispersion family is
\begin{equation}\label{eq:regular-A}
 A_{\rm reg}(\zeta,\sigma,\eta)
 =J(\eta)-\mu_0\zeta D(\sigma).
\end{equation}
The parameter $\eta$ changes only the weak second-cycle catalytic current.

\subsection{Continuum onset and local branches}

\begin{theorem}[Persistence of the first continuum instability]
\label{thm:regular-family}
For every $\eta\in[0,1]$, there is a unique pair in the corresponding
$\sigma$ corridor stated below,
$(\zeta_c(\eta),\sigma_c(\eta))$ satisfying
\[
 0.98<\zeta_c(\eta)<1.02,
\]
and
\[
 \Delta_8=0,\qquad \partial_\zeta\Delta_8=0.
\]
Both functions are analytic along the closed parameter interval.  For
$0\le\eta\le1/2$,
\[
 0.693416+0.001440\eta<\sigma_c(\eta)
 <0.693419+0.001450\eta,
\]
and for $1/2\le\eta\le1$,
\[
 0.693419+0.001441\eta<\sigma_c(\eta)<0.693421+0.001444\eta.
\]
For every $\eta\in[0,1]$, $\zeta>0$ and $0\le\sigma<\sigma_c(\eta)$,
\begin{equation}\label{eq:regular-stability-bound}
 \max\Rea\spec A_{\rm reg}(\zeta,\sigma,\eta)
 \le -\mu_0\zeta\left(1-\frac{\sigma}{\sigma_c(\eta)}\right)<0.
\end{equation}
At $\sigma=\sigma_c(\eta)$ the only continuum neutral spectrum at
positive wave number is one simple Hopf pair at
$\zeta_c(\eta)$.  Consequently
$k_c(\eta)=\sqrt{\zeta_c(\eta)}>\sqrt{0.98}>0$ throughout the family.
At $\eta=0$, the homogeneous chemistry has a fourth conservation law; its
stability statement is therefore understood on the four-mass leaf.
\end{theorem}

\begin{corollary}[Stratified regular-chart discrete nonlinear family]
\label{cor:regular-discrete}
For every $0<\eta\le1$ on $(0,\pi)$ with Neumann boundary conditions, use
$0\le\sigma\le0.69416$ for $\eta\le1/2$ and
$0\le\sigma\le0.69487$ for $\eta\ge1/2$.  The corresponding strip
contains exactly one simple mode-$1$ Hopf point and
\[
 0.69343078931900126<\sigma_H(\eta)<0.69486213682122444.
\]
The homogeneous spectrum is stable on its fixed-mass class, every mode
$n\ge2$ is Hurwitz on the corresponding strip, and within it mode $1$ is
Hurwitz below $\sigma_H(\eta)$ with transverse unstable orientation
above it.  Thus mode $1$ is the unique first discrete mode as
$\sigma$ increases from equal diffusion at $\sigma=0$.
The crossing has positive orientation, the standing branch is supercritical
and locally orbitally stable, and on the periodic domain the standing branches
are orbitally stable modulo symmetry whereas the travelling branches are
unstable.  At $\eta=0$ the same conclusions hold on the genuine four-mass
leaf.  The zero-current result is a separate stratum; continuity of the cubic
coefficients across the change in conserved-mass dimension is not asserted.
\end{corollary}

Theorem~\ref{thm:regular-family} and Corollary~\ref{cor:regular-discrete}
start at the same equal-diffusion point.  The continuum minimizer
$k_c(\eta)$ need not equal the first positive admissible wave number $1$.
In particular, $\sigma_c(\eta)\le\sigma_H(\eta)$, with equality only if
$k_c(\eta)=1$.

\subsection{Proof of the global continuum statement}

Let
\[
 H(\zeta,\sigma,\eta)=\Delta_8(\zeta,\sigma,\eta).
\]
The central proof domain is
\[
0.98\le\zeta\le1.02,\qquad
\frac12\le\eta\le1,\qquad
0.6940\le\sigma\le S_U(\eta),
\]
where
\[
S_U(\eta)=0.693421+0.001444\eta.
\]
Exact tensor-product Bernstein coefficients prove throughout this domain
\begin{equation}\label{eq:central-signs}
 \Delta_1,\ldots,\Delta_7,a_9>0,\qquad
 H_\sigma<0,\qquad H_{\zeta\zeta}>0.
\end{equation}

The endpoint-slope signs are required only near onset.  Define
\[
S_L(\eta)=0.693419+0.001441\eta.
\]
On $S_L(\eta)\le\sigma\le S_U(\eta)$, the certificate gives
\begin{align}
H_\zeta(0.98,\sigma,\eta)&<0,
&H_\zeta(1.02,\sigma,\eta)&>0,\label{eq:slope-faces}\\
H(\zeta,S_L(\eta),\eta)&>0,
&H(0.98495+0.01473\eta,S_U(\eta),\eta)&<0.
\label{eq:value-faces}
\end{align}
Strict convexity gives a unique minimizer $\zeta_m(\sigma,\eta)$.
At that minimizer,
\[
\frac{d}{d\sigma}H(\zeta_m(\sigma,\eta),\sigma,\eta)=H_\sigma<0.
\]
The two value faces in \eqref{eq:value-faces} therefore force exactly one
zero $\sigma_c(\eta)$.  The Jacobian of $(H,H_\zeta)$ with respect to
$(\zeta,\sigma)$ has determinant $-H_\sigma H_{\zeta\zeta}>0$, proving analytic
dependence on $\eta$.

Below $S_L$, monotonicity in $\sigma$ transfers the positive lower-face sign
to the entire broad central wedge.  This two-wedge decomposition is logically
important: slope signs that are unnecessary far below onset are not true on
the whole broad box.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/robustness_global_continuum_proof_partition.png}
\caption{The global wave-number partition.  The central strip is closed by
strict convexity and parameter monotonicity; reciprocal compactification turns
the unbounded right region into a finite Bernstein box.  Colors denote proof
methods, not sampled spectrum.}
\label{fig:regular-partition}
\end{figure}

Outside the central strip, four exact regions cover every remaining
$\zeta>0$: a long-wave interval after removing structural powers of $\zeta$, a
left compact rectangle, a reciprocal right rectangle under $y=1/\zeta$, and a
far tail controlled by a rational weighted logarithmic norm.  Representative
strict margins are
\[
 -H_\sigma>1.4605712\times10^{-71},\qquad
 H_{\zeta\zeta}>1.3717328\times10^{-72},
\]
with a high-wave weighted row bound below
$-1.9356763\times10^{-4}$.  The small magnitudes reflect unscaled determinant
normalization, not weak logical inequalities.

\paragraph{Projective completion at $\eta=0$.}
The preceding certificate is regular for $\eta\ge1/2$.  At the joint corner
$(\zeta,\eta)=(0,0)$, write each of the nine Routh conditions as $P_j$ and put
\[
 v=(0,0,0,0,0,0,1,3,3),\qquad
 m=(0,0,0,0,0,1,2,3,1).
\]
Exact Newton-boundary analysis gives the polynomial identities
\[
 P_j(\zeta,\sigma,\zeta t)=\zeta^{v_j+m_j}R_j(\zeta,t,\sigma),
 \qquad
 P_j(\eta t,\sigma,\eta)
 =\eta^{v_j+m_j}t^{v_j}B_j(\eta,t,\sigma).
\]
Every tensor-Bernstein coefficient of all eighteen quotient polynomials is
positive for radial variable and $t$ in $[0,1/2]\times[0,1]$ and
$0.6933\le\sigma\le0.694865$.  These two blow-up charts cover every approach
ratio to the degenerate long-wave corner.

For $0\le\eta\le1/2$, the remaining compact boxes pass with
\[
 S_L=0.693416+0.001440\eta,\quad
 S_U=0.693419+0.001450\eta,\quad
 \zeta_W=0.984900+0.014830\eta.
\]
The same convex-minimizer argument proves the unique onset in this corridor.
At $\eta=1/2$ the upper-half bracket $(S_L,S_U)$ lies strictly inside
the lower-half bracket.  Uniqueness in the latter identifies the two
solutions, and the nonsingular implicit system identifies their analytic
extensions at the join.
At $\zeta=15625/16$, a rational weighted logarithmic norm is below
$-2.1587\times10^{-4}$ and decreases for larger $\zeta$.  Together the
projective, compact, and tail regions establish the claimed spectrum at
$\sigma_c(\eta)$ for every $\zeta>0$, including at $\eta=0$.

\paragraph{From equal diffusion to the continuum threshold.}
Fix $\eta\in[0,1]$ and set $\theta=\sigma/\sigma_c(\eta)\in[0,1)$.
The affine law \eqref{eq:diffpath} gives
\[
 A_{\rm reg}(\zeta,\sigma,\eta)
 =A_{\rm reg}(\theta\zeta,\sigma_c(\eta),\eta)
   -\mu_0\zeta(1-\theta)I .
\]
The first matrix on the right has nonpositive spectral abscissa at
every positive squared wave number.  By continuity the same holds at
$\theta\zeta=0$, where the matrix is $J(\eta)$ and the conservation
zeros are retained.  The scalar term shifts every eigenvalue by the
same negative amount for $\zeta>0$, proving \eqref{eq:regular-stability-bound}
even at the four-mass endpoint.  The bound tends to zero as $\zeta\downarrow0$.

\paragraph{Fixed-domain stratified family.}
The discrete certificates use $0.6933\le\sigma\le0.69416$ for
$0\le\eta\le1/2$ and $0.6940\le\sigma\le0.69487$ for $1/2\le\eta\le1$.
Each lower endpoint lies strictly below $\sigma_c(\eta)$ on its half.
Thus \eqref{eq:regular-stability-bound} covers the preceding interval for
every $\zeta=n^2$, $n\ge1$.  This step uses the full continuum estimate
because $\theta n^2$ need not be an admissible squared wave number.
At $\zeta=1$, exact parametric interval-Newton calculations enclose the graph
in Corollary~\ref{cor:regular-discrete}.  On each discrete certificate
strip the lower Hurwitz determinants and $a_9$ are positive, while
$\partial_\sigma\Delta_8<0$ and $\Delta_8$ is positive on the lower
$\sigma$ face.  This proves uniqueness of the crossing and stability
below it within the strip.  On the lower strip, projective
homogeneous Routh factors handle the extra zero eigenvalue at $\eta=0$; exact
tests close modes $2\le n\le30$, and a weighted row bound below
$-1.552004504\times10^{-4}$ closes $n\ge31$.  The earlier upper-strip proof
supplies the overlapping second half.  A cancellation-aware homogeneous solve
removes the apparent $O(\beta^{-1})$ cubic singularity.  One thousand and
twenty-four correlated Taylor slabs of exact width $1/1024$ then propagate one
shared parameter through the Hopf graph, frequency, eigenvectors, and all four
normal-form resolvents.  For every positive current their global outward
enclosures are
\[
\begin{aligned}
\Rea(c_s+c_c)&\in[-0.016123548,-0.008769016],\\
\Rea(c_s-c_c)&\in[-0.009928052,-0.002573656],
\end{aligned}
\]
in a fixed-component normalization with a common positive spatial factor
suppressed.  These strict signs prove the nonlinear conclusions of
Corollary~\ref{cor:regular-discrete}; they are enclosures of the complete
analytic graph, not pointwise diagnostics.  Independent jet implementations
reproduce the half-family signs.

At $\eta=0$ the three-mass leakage-selected mean solve and the genuine
four-mass-leaf solve differ by the newly available neutral direction.  Both
augmented systems are exactly nonsingular.  A separate real-pair interval
calculation on the fixed four-mass leaf proves positive crossing and, after a
rigorously enclosed conversion from its real-kernel gauge to the same
fixed-component $q[1]=1$ normalization used by the family code,
\[
\Rea(c_s+c_c)<-0.0105151621,\qquad
\Rea(c_s-c_c)<-0.0062508524.
\]
Thus the qualitative branch selection holds
at the endpoint although coefficient continuity across the stratification is
not claimed.  The asymmetry coefficient agrees identically because its
homogeneous mean pathway cancels.

The calculation also has a purely real algebraic form.  Put
$\nu=\omega^2=a_9\Delta_6/\Delta_7$ and choose a real $x$ satisfying
$(A_1^2+\nu I)x=0$, so $q=A_1x+i\omega x$, where $A_1$ is the
critical mode-one matrix.  Then
\[
B(q,\bar q)=B(A_1x,A_1x)+\nu B(x,x),
\]
while every temporal inverse reduces to a real solve with
$A_m^2+4\nu I$.  Choose a real
$s\in\ker((A_1^T)^2+\nu I)$ and put $p_0=A_1^Ts+i\omega s$; simplicity makes the
adjoint normalization denominator strictly positive:
\[
4\nu\{\nu(s^Tx)^2+(s^TA_1x)^2\}.
\]
Consequently the real cubic signs are rational functions of
$(\sigma,\eta,\nu)$ along the algebraic Hopf graph.  This identity is useful
conceptually: interval Taylor arithmetic certifies their global signs, but no
square root or intrinsically complex inverse is part of the sign problem.

\section{The homogeneous response at zero current}
\label{sec:broken-conservation}

Lemma~\ref{lem:rank-one-leakage} gives the homogeneous response
$h_+$ selected by a vanishing positive current and the response $h_0$
on the endpoint leaf. Here $X$ is the three-mass tangent space and
the extra law $\ell$ restricts the endpoint mean to $\ker\ell$.
Equation~\eqref{eq:mean-jump} describes the difference between the
two solves. We now determine its effect on wave selection. These
identities give no uniform amplitude radius as the current vanishes.

\begin{proposition}[$O(2)$ equal mean-path shift]
\label{prop:o2-mean-shift}
Consider a simple periodic $O(2)$--Hopf pair with travelling-wave amplitudes
$A$ and $B$, normalized so that
\[
 \dot A=A\{\gamma+i\omega+c_s|A|^2+c_c|B|^2\}+O(5),
 \quad
 \dot B=B\{\gamma+i\omega+c_s|B|^2+c_c|A|^2\}+O(5).
\]
Assume the only leaf-dependent part of the cubic calculation is the
homogeneous quadratic mean $h$, and write its feedback into either critical
mode as the same real-linear functional $\mathcal M\colon X\to\C$.
(Reflection gives the
same mean forcing for $|A|^2$ and $|B|^2$.)  If superscripts $+$ and $0$
denote respectively the leakage-selected and genuine endpoint-leaf solves,
then, with $\delta=\mathcal M(h_0-h_+)$,
\begin{equation}
 \label{eq:o2-equal-shift}
 c_s^0-c_s^+=c_c^0-c_c^+=\delta,
 \qquad
 (c_s-c_c)^0=(c_s-c_c)^+,
 \qquad
 (c_s+c_c)^0=(c_s+c_c)^++2\delta.
\end{equation}
\end{proposition}

\begin{proof}
The homogeneous field is forced by the $O(2)$ invariant
$|A|^2+|B|^2$.  Its feedback is therefore
$\mathcal M(h)A(|A|^2+|B|^2)$ in the $A$ equation and the reflected expression
in the $B$ equation.  Changing the mean section adds the same number to the
self- and cross-couplings, which is exactly \eqref{eq:o2-equal-shift}.
\end{proof}

This proposition is conditional only in the stated, checkable sense: all
other zero-frequency or second-harmonic pathways must be leaf-independent.
For the network above, the real-pair formulas verify that condition and the
asymmetry $c_s-c_c$ agrees identically across the two endpoint solves.

\begin{proposition}[Several laws broken at independent rates]
\label{rem:rank-s-leakage}
Let $Q^T\colon X\to\R^s$ collect the extra laws and let the columns of
$V\colon\R^s\to X$ span $\ker L_0$, normalized by $Q^TV=I_s$.  If
\[
 \operatorname{ran}L_0=X_0:=\ker Q^T,\qquad
 Q^TL(\boldsymbol\eps)=\Lambda(\boldsymbol\eps)M(\boldsymbol\eps)^T,
 \qquad Q^Tb(\boldsymbol\eps)=\Lambda(\boldsymbol\eps)d(\boldsymbol\eps),
\]
where $\Lambda(\boldsymbol\eps)=\diag(\eps_1,\ldots,\eps_s)$, all four
families are real analytic near $\boldsymbol\eps=0$,
$L(0)=L_0$, and $M_0^TV$ is invertible, then the unique solution of
$L(\boldsymbol\eps)h=b(\boldsymbol\eps)$ for sufficiently small
nonzero coordinates $\eps_j$ extends analytically to a full neighbourhood
of the origin.  Its value $h_+$ and the unique endpoint-leaf solution
$h_0$ satisfying $L_0h_0=b_0$, $Q^Th_0=0$, obey
\begin{equation}
 \label{eq:rank-s-jump}
 h_+-h_0=V(M_0^TV)^{-1}\{d_0-M_0^Th_0\}.
\end{equation}
In particular the limit along $\eps_j=\eps^{r_j}$, $\eps\downarrow0$,
is independent of the positive exponents $r_j$; for integer exponents
the continued solution is analytic in $\eps$.
\end{proposition}

\begin{proof}
Put $P=I-VQ^T$ and
$\mathcal T(\boldsymbol\eps)h=(PL(\boldsymbol\eps)h,
M(\boldsymbol\eps)^Th)\in X_0\oplus\R^s$.
At zero the first component has kernel $\operatorname{im}V$ and the
second is invertible on that kernel, so $\mathcal T(0)$ is an isomorphism.
Analytic inversion gives
$h=\mathcal T(\boldsymbol\eps)^{-1}(Pb(\boldsymbol\eps),
d(\boldsymbol\eps))$.  When every $\eps_j\ne0$, cancellation of the
individual rows of $\Lambda$ proves equivalence with the original equation.
At zero the forcing lies in $X_0$ and $L_0(h_+-h_0)=0$;
the remaining selector equation gives \eqref{eq:rank-s-jump}.
On a coordinate hyperplane this formula specifies the analytic continuation;
uniqueness for the original, possibly singular equation is not asserted.
\end{proof}

\begin{corollary}[First derivative of the selected mean]
\label{cor:leakage-first-jet}
In the preceding proposition, restrict to any analytic one-parameter path
through the origin, and denote its Taylor coefficients by
$L_\eps=L_0+\eps L_1+O(\eps^2)$ and likewise for $b$, $M^T$, and $d$.
Let $L_0^\dagger$ be the inverse of $L_0|_{X_0}$ extended by zero on
$\operatorname{im}V$.  Then
\[
\begin{split}
 h_\eps&=h_++\eps h_1+O(\eps^2),\\
 w_1&=L_0^\dagger P(b_1-L_1h_+),\\
 h_1&=w_1+V(M_0^TV)^{-1}
       (d_1-M_1^Th_+-M_0^Tw_1).
\end{split}
\]
\end{corollary}

\begin{proof}
Differentiate the augmented equations to obtain
$L_0h_1=P(b_1-L_1h_+)$ and
$M_0^Th_1=d_1-M_1^Th_+$.  The first gives $h_1=w_1+Vc$;
the second uniquely determines $c$ as displayed.
\end{proof}

Proposition~\ref{prop:o2-mean-shift} applies to this selected mean under
its same mean-path and leaf-independence hypotheses.  The linear
desingularization alone supplies no assertion about cubic coefficients.

The leakage eigenvalue is only $O(\eps)$.  Thus these finite-dimensional
identities do not give a parameter-independent Hopf neighbourhood or a
uniform nonlinear remainder as the extra conservation law is restored.

\paragraph{Related work.}
The ingredients surrounding this mechanism are established: mass-conserved
Hopf/zero-mode interaction is treated by
Sakamoto~\cite{Sakamoto2013};
Hopf bifurcation coupled to slow real modes by
Ipsen et~al.~\cite{IpsenHynneSorensen2000}; weakly broken mass conservation in pattern dynamics by
Brauns et~al.~\cite{BraunsHalatekFrey2020}; approximate and broken conservation laws by
Desoeuvres et~al.~\cite{DesoeuvresEtAl2024} and Polettini and Esposito~\cite{PolettiniEsposito2014}; and
bifurcation from equilibrium manifolds by
Liebscher~\cite{Liebscher2015}.  Here the explicit selector \eqref{eq:mean-jump}
and the invariant $O(2)$ asymmetry identity \eqref{eq:o2-equal-shift}
explain the two distinct mean solves in this network.

\section{Uniform estimates for small positive currents}
\label{sec:singular-chart}

Here the weak currents and diffusion shrink together.  The slow reduction
identifies the two candidate Hopf edges; uniform polynomial signs then
transfer the spectral classification to an explicit interval of positive
reaction scales.  Appendix~\ref{sec:nonlinear-slab} supplies the nonlinear
estimates needed for the same interval.

\subsection{Parameter data and the center-ray theorem}

Fix $h,p_{\!f},s,\alpha$ from \eqref{eq:hdata}--\eqref{eq:fluxdata}, put
\[
 (\widehat q,\widehat r,\widehat\beta)
       =(q_*,r_*,\beta_*)/\mu_0,
\]
and use the rational mobility vector
\begin{equation}\label{eq:Dstar}
D_* =\diag(0.83605,11.7719,0.8654,168.336,7.26148,
37.2883,2.10183,14.9979,462.626).
\end{equation}
Set
\begin{equation}\label{eq:singular-chart}
q_{\!f}=\eps\theta_q\widehat q,\qquad
r=\eps\theta_r\widehat r,\qquad
\beta=\eps\theta_\beta\widehat\beta,\qquad
\mu=\eps\rho.
\end{equation}
The center ray has $\theta_q=\theta_r=\theta_\beta=1$.  The composition box is
\begin{equation}\label{eq:theta-box}
 \Theta=[0.999999,1.000001]^3.
\end{equation}
Unlike $\eta$ in \eqref{eq:eta-chart}, $\eps$ is a common scale for three
currents and diffusion.  It must not be identified with $\beta/q_{\!f}$ in the
regular chart.

\begin{theorem}[Explicit nonlinear center-ray slab]
\label{thm:center-slab}
On the center ray of \eqref{eq:singular-chart}, for every real
$0<\eps\le10^{-10}$:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=0.3em]
\item the full nine-species continuum dispersion relation has exactly two
simple positive Hopf edges $\rho_-(\eps)<\rho_+(\eps)$;
\item the homogeneous equilibrium is stable on its stoichiometric class and,
on $(0,\pi)$ with Neumann boundary conditions, mode $n=1$ is the unique
neutral mode at the upper edge while every $n\ge2$ is Hurwitz;
\item the upper bifurcation is supercritical and its standing branch is
locally orbitally stable on the fixed-mass manifold;
\item on the corresponding periodic problem, standing branches are stable and
travelling branches are unstable.
\end{enumerate}
\end{theorem}

The two edges satisfy the uniform inclusions
\begin{equation}\label{eq:center-edges}
0.3155477745209<\rho_-<0.315550124221,
\qquad
1.641260316352<\rho_+<1.641408393512.
\end{equation}

\subsection{Reduction and spectral proof}

At $\eps=0$, the fast Jacobian $J_0$ has rank three and a semisimple
six-dimensional kernel.  Let $R$ identify this kernel and let $P$ be the
dual projection.  The first slow matrix is
\begin{equation}\label{eq:slow-M}
 M(\rho,\theta)=P\{J_1(\theta)-\rho D_*\}R.
\end{equation}
On the center ray, the reduced characteristic polynomial has degree six.
After removal of structural positive factors, all lower Hurwitz conditions
are coefficientwise positive and the final determinant has exactly two
positive roots.  A Schur complement around the fixed fast block lifts both
simple pairs to the full nine-dimensional family.

For finite $\eps$, write
\[
A(\eps,\rho)=J_0+\eps(J_1-\rho D_*).
\]
The exact structural factors of the degree-nine Routh data are
\[
\begin{array}{c|ccccccccc}
 &\Delta_1&\Delta_2&\Delta_3&\Delta_4&\Delta_5&\Delta_6&\Delta_7&\Delta_8&a_9\\
\hline
\eps\text{-power}&0&0&0&1&3&6&10&15&6\\
\rho\text{-power}&0&0&0&0&0&0&1&3&3.
\end{array}
\]
After division by these powers,
\begin{equation}\label{eq:delta8-F}
 \Delta_8=\eps^{15}\rho^3F(\eps,\rho).
\end{equation}
All reduced lower Hurwitz polynomials are positive.  Descartes' rule and exact
Bernstein signs give precisely the two roots in
\eqref{eq:center-edges}; the homogeneous degree-six factor is Hurwitz on the
mass class.  Since $4\rho_+>\rho_+$ lies above the unstable band, every
Neumann mode $n\ge2$ is stable at the upper edge.

\section{Using cancellation to bound the nonlinear coefficients}
\label{sec:nonlinear-slab}

The exact fast-equilibrium graph is curved.  If $u\in\R^6$ is a slow
coordinate, its physical embedding has the form
\[
x=Ru+\frac12H(u,u)+\frac16T(u,u,u)+\cdots.
\]
The tensors $H$ and $T$ contribute mode-dependent quadratic and cubic terms
even though the original diffusion operator is linear.  Omitting them gives
the wrong normal-form coefficients.

The limiting PDE is quasilinear. Let $\Psi(u)=c^*+Ru+O(|u|^2)$ be the analytic
fast-equilibrium graph with $P(\Psi(u)-c^*)=u$.  It exists by the implicit
function theorem on the invertible fast complement.  Write
$f_{\eps,\theta}=f_0+\eps f_1(\cdot,\theta)$.  In slow time the
reduced equation is
\[
 u_t=P f_1(\Psi(u),\theta)
       +\rho\,\partial_x\bigl(PD_*D\Psi(u)u_x\bigr).
\]
Its principal matrix at zero is $\rho PD_*R$.
The exact tail certificate below proves $-PD_*R$ Hurwitz. Hence the
principal matrix has spectrum in the open right half-plane locally.
The coefficients are analytic, and the Neumann condition $u_x=0$ is
equivalent to zero conormal flux there. This gives normal ellipticity
as in Simonett~\cite[equations (1.8)--(1.9)]{Simonett1994}.
For a circle, fold the equation onto a half-interval using the sum
and difference of $u(x)$ and $u(-x)$. At both ends the difference
vanishes and the sum component has zero conormal flux in the
transformed system. At zero the principal part consists of two
copies of the same matrix, one with each boundary condition.
The complementing condition therefore holds and persists locally
\cite[equations (1.5)--(1.7)]{Simonett1994}.

Apply Simonett~\cite[Theorem~1.1]{Simonett1994} before fixing the masses,
including the three homogeneous zeros in the center space. The mass
integrals are linear in $u$ since their covectors annihilate the fast
reaction range. Their restriction to the homogeneous kernel has
rank three, since the homogeneous linearization on the fixed-mass
tangent is invertible. Thus the attracting center graph intersects
the prescribed mass leaf transversely in an invariant graph.
Its dimension is two on the Neumann interval and four on the circle.
On the circle one can choose the cutoff in the graph construction
invariant under translations and reflections, so uniqueness of the
fixed point gives an equivariant graph. The certified crossing and
cubic signs now apply to the finite-dimensional Hopf equations on
these graphs. This argument concerns local solutions of the limiting
PDE and gives no uniform finite-amplitude convergence to that limit.

Let $c_s$ and $c_c$ be the self and cross coefficients in the periodic
$O(2)$ amplitude equations.  The $6+3$ slow/fast block representation proves
pathway by pathway that
\begin{equation}\label{eq:cubic-factor}
 c_s(\eps)=\eps\widehat c_s(\eps),
 \qquad c_c(\eps)=\eps\widehat c_c(\eps).
\end{equation}
The essential cancellation is $PB_0^{(2)}=0$ at the outer scalar projection.
It removes the apparent $O(\eps^{-1})$ poles from the mean and resonant
resolvents before interval evaluation.

The certificate follows the correlated Hopf graph rather than enclosing
$\eps$, $\rho$, and $\omega$ independently.  On each slab it uses interval
Newton for $\rho_+(\eps)$, the exact Hurwitz identity
\eqref{eq:omegahurwitz} for the scaled frequency, and midpoint-
preconditioned Taylor correction solves for both eigenvectors and four
resolvents.  A near-zero box and seventeen exactly contiguous slabs cover the
entire interval $0<\eps\le10^{-10}$.

The combined normalized enclosures are
\begin{equation}\label{eq:slab-signs}
\begin{aligned}
-0.792858&<\Rea\widehat c_s<-0.778815,\\
 \phantom{-}0.002110&<\Rea\widehat c_c<\phantom{-}0.017768,\\
-0.790748&<\Rea(\widehat c_s+\widehat c_c)<-0.761048,\\
-0.810625&<\Rea(\widehat c_s-\widehat c_c)<-0.780926,\\
-0.054492&<\ell_1^{\rm st}<-0.052444.
\end{aligned}
\end{equation}
The first sum controls radial supercriticality, the difference controls
standing-wave asymmetry, and the last sign gives the standing first Lyapunov
coefficient.  These strict inequalities prove Theorem~\ref{thm:center-slab}.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/robustness_singular_hopf_analytical_closure.png}
\caption{At the center singular ray, one Neumann mode reaches the upper edge
while all nonlinear decisions are separated from zero.  The uniform slab
proof replaces the displayed endpoint intervals by correlated enclosures over
the full finite scale range.}
\label{fig:singular-closure-follow}
\end{figure}

\section{Varying three weak currents independently}
\label{sec:three-ray}

Independent changes in the three weak currents test whether branch selection
survives changes of composition.  The same scale interval applies to
the homogeneous mass leaf, the entire continuum of positive wave
strengths, and the local bifurcation at the upper edge.

\begin{theorem}[Uniform spectral and cubic bounds for three varying currents]
\label{thm:theta-family}
For every $\theta=(\theta_q,\theta_r,\theta_\beta)\in\Theta$, the limiting
six-dimensional slow PDE has a locally unique simple upper mode-$1$ Hopf
graph.  Its homogeneous spectrum is stable on the fixed-mass space, every
Neumann mode $n\ge2$ is Hurwitz, and the upper-edge crossing is uniformly
transverse.  If
\[
 A(\theta)=\Rea c_s(\theta),\qquad B(\theta)=\Rea c_c(\theta),
\]
then
\begin{equation}\label{eq:domination}
 A(\theta)+|B(\theta)|<-0.076119418<0.
\end{equation}
Hence the limiting standing branch is supercritical and stable, whereas the
travelling branches are unstable.  For every $\theta\in\Theta$ and every
$0<\eps\le10^{-17}$ the full nine-species dispersion relation has precisely
two simple transverse positive Hopf edges in the coordinate $\rho=\mu/\eps$,
\[
  3/10<\rho_-<2/5,\qquad 8/5<\rho_+<17/10 .
\]
Its spectrum is Hurwitz on both exterior positive intervals.  The open band
contains precisely one conjugate pair in the open right half-plane and
all other eigenvalues have strictly negative real parts.
At the upper edge the homogeneous fixed-mass mode and all Neumann modes
$n\ge2$ are stable.  The bifurcating standing waves are locally orbitally
asymptotically stable on the fixed-mass Neumann interval.  On the periodic
circle standing waves are stable modulo translations and travelling waves
are unstable.
\end{theorem}

A correlated four-variable Taylor-model certificate controls the nonlinear
coefficients at the upper edge.  For every $\theta\in\Theta$ and
$0<\eps\le10^{-17}$, the mode-$1$ Hopf graph is simple and
\[
 \Rea(c_s/\eps)\in[-0.786135,-0.785518],\qquad
 \Rea(c_c/\eps)\in[0.009608,0.010274],
\]
with both $\Rea((c_s\pm c_c)/\eps)<-0.775244$ and
$\ell_1\in[-0.053509,-0.053419]$.  Thus the mode-$1$ graph and all local
normal-form signs have an explicit radius on the full
three-ray box.  At the center $\theta=(1,1,1)$,
Theorem~\ref{thm:center-slab} supplies the stronger complete value $10^{-10}$.

\subsection{Uniform spectral and nonlinear estimates}

For $\theta\in\Theta$, a parametric interval-Newton calculation constructs
the upper Hopf graph with
\[
1.6414067520<\rho_+(\theta)<1.6414100351,
\qquad
7.2561699178<\Omega_+(\theta)<7.2561844309.
\]
The homogeneous reduced characteristic polynomial is $z^3Q_3(z)$ with
$Q_3$ uniformly Hurwitz on the mass class.  At the upper edge, mode $1$ has
one simple neutral pair and all its remaining roots are stable.

For the higher modes, substitute $\rho=6+u$ into
$\Delta_1,\ldots,\Delta_5,a_6$.  Every one of the 47 coefficients in powers
of $u$ is positive on $\Theta$; the smallest lower-to-center coefficient ratio
is $0.999995586110$.  Moreover,
\[
4\rho_+(\theta)-6>0.565627008.
\]
Thus every $n\ge2$ lies in the coefficientwise-positive Hurwitz ray.  The
identity $\Delta_6=a_6\Delta_5$ completes the degree-six Routh test without a
separate infinite enumeration.

The periodic amplitude equations have radial cubic signs governed by
\[
A+B,\qquad A-B,\qquad A=\Rea c_s,\quad B=\Rea c_c.
\]
Both are negative exactly when
\begin{equation}\label{eq:abs-criterion}
 A+|B|<0.
\end{equation}
This condition is invariant under admissible eigenvector rescaling.  It also
implies $A<0$, so the travelling branches exist on the supercritical side,
while their transverse eigenvalue is unstable. The coarse interval
enclosure for $B$ in the limiting calculation contains zero.
This gives no evidence of a sign change. The same calculation
already proves the strict margin in \eqref{eq:domination}, and the
sharper Taylor estimate above even gives $\Rea(c_c/\eps)>0$ for
$0<\eps\le10^{-17}$.

The pointwise slow reduction controls bounded mode indices.
For indices that can diverge as $\eps\downarrow0$ we use the
uniform resolvent estimate of Lemma~\ref{lem:outer-resolvent}.

All hypotheses are checked exactly for the present $J_0,D_*$ by
\path{code/singular_hopf_tail_certificate.py}.  The fast cubic and the
degree-six characteristic polynomial of $-PD_*R$ are Hurwitz.  For
$J_0-\mu D_*$, every coefficient remaining in each of its nine Hurwitz
determinants is strictly positive.  The powers of $\mu$ removed are
$(0,0,0,1,3,6,10,15,21)$; the remaining coefficient counts are
$(2,4,7,10,13,16,19,22,25)$.  These finite polynomial checks cover every
positive outer-scale wave strength, not only a bounded slow-scale interval.

Apply Lemma~\ref{lem:outer-resolvent} with $E(\theta)=J_1(\theta)$ and
choose $R_*>\max\{6,CM\}$.  It excludes all effective slow wave strengths
$\rho>R_*$ for every positive $\eps$.  On the compact remainder
$6\le\rho\le R_*$, the uniformly Hurwitz slow family already proved above
and the stable fast block give a common small-$\eps$ bound by analytic
block reduction.  The same reduction at the homogeneous mass class and at
the bounded critical Hopf graph closes mode $0$ and mode $1$; conservation
removes the three exact homogeneous zeros.  The certified gap
$4\rho_+(\theta)>6$ persists on the lifted graph.  Thus every $n\ge2$
is covered, including sequences with $n\to\infty$ as $\eps\to0$.
This compactness argument explains why a common positive all-mode radius
exists.  The following direct calculation gives the stated radius and
also classifies the intervening continuum band.

\paragraph{Full-system continuum band.}
Form the monic characteristic polynomial of
$J_0+\eps J_1(\theta)-\mu D_*$ over the rationals, with the three weak
currents kept as independent variables until after expansion.
In each coefficient of $\mu^j$, group terms by their power of $\eps$.
A monomial of total degree $d$ in $\theta$ differs from its value at
$(1,1,1)$ by at most $(1+10^{-6})^d-1$.  Thus each group has an exact
rational interval enclosure.  Store an enclosure as $\eps^v[L,U]$.
In products the exponents add.  In sums factor the smaller exponent
before enclosing the remaining power on $[0,10^{-17}]$.  Applying
these operations to the leading Hurwitz minors preserves the positive
powers of $\eps$ even when the common scale approaches zero.

The replay in \path{code/singular_hopf_three_ray_all_mode_certificate.py}
verifies positive coefficients for all nonzero powers of $\mu$ and all
present constant terms in $a_1,\ldots,a_9$ and $\Delta_1,\ldots,\Delta_7$.
In $\Delta_8$ the powers present are $3$ through $36$.  The coefficients
of $\mu^8$ and $\mu^9$ are negative and all others are positive.
At $\mu=\eps\rho$, division by $\eps^{15}$ gives strict signs
$+,-,-,+$ at $\rho=3/10,2/5,8/5,17/10$, respectively.  Descartes'
rule counts multiplicities, so these two sign changes isolate simple roots
and exhaust the positive axis.  In the band the Routh column has two sign
changes.  Positivity of the characteristic coefficients excludes a positive
real root, leaving a single unstable conjugate pair.  Outside the band
$\Delta_9=a_9\Delta_8>0$ completes the Hurwitz test.

At either endpoint stability on the adjacent exterior interval gives an
imaginary-axis root and $a_9>0$ excludes zero.  Dividing out its quadratic
$z^2+\omega^2$ preserves the first seven Hurwitz minors by triangular
column operations, proving that the complementary degree-seven factor
is Hurwitz.  The pair is therefore simple.  Its real part crosses
transversely: locally the penultimate minor vanishes when this real
part vanishes, for every choice of the complementary factor and the
frequency.  It is divisible by the real part in these factor coordinates,
and its zero in $\mu$ is simple.  At $\mu=0$ the exact characteristic
polynomial factors as $z^3$ times a Hurwitz degree-six polynomial on
the prescribed mass leaf.  At the upper edge all $n\ge2$ have
$n^2\rho_+>\rho_+$.  This covers all spatial modes for each positive
$\eps$ in the stated interval.

For the explicit mode-$1$ radius, a shared first-order Taylor model propagates
the three ray coordinates and $\eps$ through the Hopf graph, right and adjoint
eigenvectors, and all four resolvents.  The graph corrections satisfy
\[
 |y_\rho|<1.81\times10^{-11},\qquad
 |y_\zeta|<6.53\times10^{-11},
\]
strictly inside their interval-Newton trial box.  This correlation-preserving
calculation yields the cubic intervals stated after
Theorem~\ref{thm:theta-family}.  Its enclosed graph lies in
$8/5<\rho<17/10$, so uniqueness identifies it with the upper edge of the
full-system band.  The cubic and spectral certificates thus apply to the
same bifurcation throughout the box.

\section{Certificate replay and computational conventions}\label{app:replay}

The archive's \path{Makefile} lists the programs and
inputs for each target. Use \texttt{make spectra} for stationary
exclusion, symmetry, local onset and the discrete mode bounds,
\texttt{make global-continuum} for the continuum minimum and
\texttt{make constraints} for the constrained examples.
The target \texttt{make independent} reconstructs the mass-action
model, repeats the primary nonlinear signs with directed rounding
and verifies the stationary control below.
The target \texttt{make cross-diffusion-verify} also runs
\path{test_cross_diffusion.py}, which reconstructs the quadratic forcing in
the original species coordinates and checks the cubic sign in
Theorem~\ref{thm:cross-stable}.

Every exact terminating decimal is constructed from a character string, for example \path{Rational("0.08237")}; no certificate calls \path{Rational(0.08237)} on a binary float.  The script headers state this convention.  The independent model audit does not reuse the assembled Jacobian: it writes the twelve mass-action monomials and nine reaction-field components directly, proves $f(c^*)=0$, and verifies that the direct symbolic derivative equals $N\diag(v)Y^T\diag(h)$.

The ratio inequality $k_3k_9/(k_6k_{12})<d_3d_8/(d_5d_9)$ is one of the
hypotheses of Conradi et~al.~\cite[Proposition~3.10]{ConradiMinchevaUecker2026}.
At our wide-interval Hopf point the two sides are approximately $129.35$
and $9.95\times10^{-5}$, respectively, so this test fails.
For a positive control, \path{external_positive_control.py} uses the fixed
parameters in their equations~(4.2a)--(4.2d) with our choice $k_3=1$ and
$\xi=(1,1,2)$.  The ratio inequality becomes $1/2<4$.  The script verifies
well-mixed stability and independently checks that the leading term of
$\det(J-\mu\Diff)$ at zero is a positive multiple of $\mu^3$.
At $\mu=10^{-3}$, Descartes' rule gives exactly one positive real eigenvalue.

The archive specifies the Python environment in \path{pyproject.toml}
and \path{uv.lock}. The transcript runner sets \path{PYTHONHASHSEED=0}
for reproducible symbolic-expression ordering.

We follow the standard machinery of interval analysis throughout \cite{MooreKearfottCloud2009}; for a computer-assisted treatment of Hopf bifurcations and periodic branches in dissipative PDEs by a different route, see Arioli~\cite{Arioli2022}.  The primary nonlinear signs are enclosed once with \texttt{mpmath.iv} at 50 decimal digits and once with a separately implemented 100-digit \texttt{Decimal} interval arithmetic using explicit directed rounding, rectangular complex intervals, interval Gaussian elimination, and rational Machin-series bounds for $\pi$.  The latter proves independently that
\begin{align}
2.09526731523535\times10^{-5}
&<\Rea\lambda'(\sigma_H)<2.09526731528093\times10^{-5},\label{eq:indcross}\\
-14.60965380580&<\ell_1<-14.53415939416.\label{eq:indl1}
\end{align}
The primary intervals are strictly contained in these independent intervals.  No theorem depends on an unenclosed floating-point sign; point calculations and plots are diagnostics only.

\subsection{Finite-amplitude inputs and verification}\label{app:finite-inputs}

\paragraph{Trapping and stability.}
The three Fourier polynomials of Section~\ref{term:section} are stored
in the following files. For $U^0,U^1$ use the binary entries as
dyadics and set the coefficients with odd $j+m$ to zero.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Profile & Coefficients\\
\midrule
$U^0$ & \path{data/finite_amplitude_bordered_fourier_center.npz}\\
$U^1$ & \path{data/finite_amplitude_exact_orbit_radii_candidate.npz}\\
$U$ & \path{data/finite_amplitude_trapping_center.npz}\\
\bottomrule
\end{tabular}
\end{center}
For $\eta$ use the binary64 value of \path{tangent_stabilization_eta}
in \path{data/finite_amplitude_floquet_far_tail_cross_metric_certificate.json}.
The target \texttt{make finite-amplitude-trapping-verify} checks the
archived phase covers and their inputs, the omitted shells, the
coupling to the infinite tails, the changes of profile and coefficients,
the residual, the change of time, the inward inequality and the
smoothing estimates. To recompute the phase covers from the stored
matrices use
\begin{verbatim}
make finite-amplitude-floquet-replay
make finite-amplitude-floquet-far-interface-replay
\end{verbatim}
The record \path{data/finite_amplitude_trapping_certificate.json}
identifies the inputs of the final comparison.

\paragraph{Continuation.}
Use rows $i=0,\ldots,10$ of the array \texttt{z} in
\path{data/finite_amplitude_channel_scout.npz} for $z_i$ and the
nine rows of \texttt{interior} in
\path{data/finite_amplitude_channel_predictor.npz} for $b_k$.
Read the exact dyadic values and extend the rates by zero outside
$j,|m|\le20$. The target \texttt{make finite-amplitude-bridge-verify}
checks Lemma~\ref{bridge:estimates} and the endpoint comparison.
The following module names omit the common prefix and extension,
so that \texttt{tail} denotes \path{code/finite_amplitude_channel_tail.py}.
Its list \texttt{LIFT\_RANGES} specifies the retained rate indices.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Estimate & Modules\\
\midrule
1. Inverses and omitted inputs & \texttt{tail}, \texttt{resolvent}\\
2. Residual & \texttt{path}\\
3. Variation across boxes & \texttt{variation}, \texttt{radii}\\
4. Nodal derivative bounds & \texttt{columns}\\
5. Interpolation & \texttt{lift}, \texttt{bridge}\\
Identification of the trapped orbit & \texttt{endpoint}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Exact products in step 2.}
For the rate products expand spatial cosines into Laurent modes,
clear $2U_\star$ and separate the parities on each Fourier axis.
Halving the index spacing within each parity gives product lengths
$39,41,40$ for odd--odd, even--even and mixed factors, and $57$
in the power variable. Thus length 64 in each dimension suffices.
The replay uses distinct verified primes $p\equiv1\bmod64$ and
roots of exact order 64, whose sixteenth powers represent $i$.
Time reversal supplies the conjugate, separating real and imaginary
parts. Transform dot products are nonnegative integers below
$64p^2<2^{53}$, hence exact in binary64. The absolute input sum is
at most $20U_\star$, so a product of moduli above $800U_\star^2$ determines
all signed product coefficients. Restore cosine weights and divide
by $4U_\star^2$.

\paragraph{Rounding and transform errors in step 4.}
The node computations use disks from the inverse comparisons with
refined rational Hopf intervals. When converting a disk to binary64,
round its radius upwards, add $2^{-50}$ times the larger absolute
center component and round up again. With nearest IEEE binary64
arithmetic and $u(x)=|\Rea x|+|\Ima x|$, the sums and products of
disks $(x,b),(y,c)$ use radii
\[
 b+c+10^{-15}(u(x)+u(y)),\qquad
 (u(x)+b)c+b u(y)+3\cdot10^{-15}u(x)u(y).
\]
These cover the two additions and the four products with two sums,
respectively. Positive bounds are inflated by $1+10^{-10}$ with
floor $10^{-260}$ added for underflow. At most $20000$ operations
per path between inflations give relative accumulation below
$3\cdot10^{-12}$ since unit roundoff is $2^{-53}$. Modulus bounds
are checked by squaring with $10^{-13}$ slack.

For the radix-two transforms put $\delta=t^{64}+1$ for the first
tabulated rotation $t$. Exact dyadic tests give $|\delta|<10^{-14}$,
$|t^k|\le2$ and discrepancy below $10^{-14}$ from entry $k$ for
$0\le k<64$. The root $t(1-\delta)^{-1/64}$ using the branch near
one has order 128. Its powers differ from $t^k$ by at most
$2|\delta|/(1-|\delta|)^2$ by integration. Each butterfly therefore
costs at most $5\cdot10^{-14}$ times the input modulus sum including
roundoff. Disjoint input supports in each stage yield the relative
factor $(1+5\cdot10^{-14})^{14}-1<10^{-12}$ on the original
coefficient sum per output, before inverse normalization, in
addition to propagated radii and the floor.

\subsection{The unshifted Fourier test}\label{app:unit-test}
We record the finite reduction for the period map of
Section~\ref{sec:stripe-arc-multipliers}. Here $A(t)$ is the
variational generator and $T=2\pi/\Omega$.

\begin{proposition}[Uniform finite test for unit multipliers]
\label{prop:stripe-arc-finite-test}
For each $|b|\le\Omega/2$ seek a variational solution
$e^{ibt}p(t)$ with $p$ periodic. In the exact Fourier equations all
indices with $n\ge450$ or $|m|\ge1700$ can be eliminated together
by a Neumann series with norm ratio below $0.95$, uniformly along the
arc. The remaining finite Schur complement has a nonzero kernel
exactly when $e^{ibT}$ is a multiplier on the mass tangent.
\end{proposition}

\begin{proof}
Use the physical linearization $\gamma J$
at the homogeneous equilibrium. Set $c_i=-\gamma J_{ii}$ and
$D_i=\gamma\mu_0d_i(\sigma)$. Write
\[
 A(t)=D\partial_{xx}-\diag(c)+K(t).
\]
Let $S_{\rm r}$ consist of the four association columns of $\gamma N$
and let $C$ be the polarized rate map used in the continuation proof.
In this paragraph $B$ denotes its profile bound
$(7.30,0.0222,0,0.385,0,0.168,1.94,0,0)^T$.
Only the entries with positive bounds enter $C$.
The specieswise Fourier $\ell^1$ norms of $Kp$ are majorized by
the matrix
\[
 L=|\gamma J+\diag(c)|+2|S_{\rm r}|C(B,\cdot)
\]
acting on the corresponding norms of $p$. This follows from
$\|u_i\|_1\le B_i$ on the five reactants and the cosine product rule.
For
$w=(100,3,101,24,2,2,48,1,7)^T$ direct rational substitution gives
\[
 ((Lw)_i/w_i)_i <
 (1634,28021,1564,1073,18,128,680,1,1985)^T .
\]
These nine comparisons use the equilibrium flux times the two inverse
equilibrium concentrations for each association constant.
Also $c_1>96$, $c_2>29749$, $c_3>152$, $c_9>3058$,
$D_i>0.13$ and $\Omega\ge1.03$.

Write $\Pi$ for the retained rectangle and $Q=I-\Pi$. On $Q$ the diagonal
symbol
\[
 Z_{inm}=c_i+D_i(n/4)^2+i(b+m\Omega)
\]
has modulus at least $c_i$ and, according to which cutoff applies,
at least $c_i+0.13(450/4)^2$ or $1.03(1700-1/2)$.
In the norm $\max_i\|p_i\|_1/w_i$ these comparisons yield
$\|Z_Q^{-1}QKQ\|<0.95$. Consequently the exact finite operator is
\[
 \Pi (Z-K)\Pi -\Pi KQ(I-Z_Q^{-1}QKQ)^{-1} Z_Q^{-1}QK\Pi .
\]
The mean coefficient at $(0,0)$ is restricted to the mass tangent
on both sides. For $n=0$ and $m\ne0$, the mass equations force
zero mass variation since $b+m\Omega\ne0$, so full coordinates
were legitimate there. The inverse diagonal gains the weight
$1+n^2+|m|$ at infinity. Bootstrapping the Fourier equations with
the smooth profile yields classical solutions, and every Floquet
eigenfunction is smooth by positive-time smoothing.
\end{proof}

\subsection{Coverage and arithmetic for the moving circle}
\label{app:arc-arithmetic}

We use the notation and ordering of the five Fourier sectors in
the proof of Theorem~\ref{thm:stripe-arc-stability}.
The five sets use $261,9,26,71,6$ closed rectangles, respectively.
The checker reads binary subdivision trees starting at
$[1/32,1]\times[0,17/32]$, split first at $t=1/2$ and additionally
at $t=7/8$ on the first set. Every midpoint and half-width is
verified by dyadic endpoint recovery. Every leaf passes the
strict comparisons. In particular this computation uses no
interpolation between successful stability tests.

The finite checks use the binary64 arithmetic model of the terminal
and continuation proofs. Here are details of the allowances.
For unit roundoff $u_*=2^{-53}$ a complex dot product of length
$k\le800$ costs at most $32ku_*$ times the sum of absolute
products, by expanding real and imaginary parts and bounding
each rounding chain by $(1+u_*)^{4k+4}-1$ with the component
sums bounded by twice the modulus products. This allows arbitrary
summation order and fused multiply-add. The binary entries of
test inverses, preconditioners and weights themselves are taken
as given. The checker compares the input constants with rational
data and the onset isolators. The polynomial evaluation allowance
$10^{-12}\|f\|_{\rm coeff}+10^{-30}$ covers conversion and
Horner evaluation through degree 28, including the first variation
($|d_\xi|\le 3/4$ on the two initial half-intervals).
Indeed evaluating $\xi_c$ via $200\tau_c-1$ costs at most $10u_*$
in absolute error. Its effect on the two terms together costs at
most $(28+28\cdot27\cdot3/4)10u_*$ times the coefficient sum.
Conversion, scaling and Horner evaluation contribute at most
$70u_*(1+28\cdot3/4)$ times that sum.
The square root and frequency have additional absolute allowances
$10^{-11}$ and $10^{-13}$ respectively.

The center matrices and right sides use $10^{-13}(1+|\cdot|)$
entrywise. Diagonal variation includes $10^{-12}(1+|\Delta|)$
where $\Delta=(n/4)^2\partial_\sigma D$. Products of length
nine for $H_*,X,Y,Z_b$ have $10^{-13}$ times absolute-product
allowances, including the identity in the inverse defect.
The remainder comparison adds $10^{-23}$ and requires a factor
$1+10^{-7}$ over its computed right side. In forming $G_d$ the
checker adds $10^{-11}$ times the absolute products to $G_R$,
covering the rate constants and the accumulation of coinciding
shifts. For each fixed input and output in $\mathcal R$ there
are at most two such shifts. Outputs beyond this rectangle
are charged individually. The signed products with $V$ and
then $U$ each receive $10^{-10}$ times absolute products,
with an additional $10^{-13}$ on the subtracted identity.
All remaining upper sums and products of nonnegative quantities
can be inflated together by $1+10^{-6}$ before the final test
against one. Indeed even counting $10^7$ successive roundings
along a path in these sums gives a smaller factor, since each
sum uses at most $4\cdot37\cdot53$ entries and fewer than a
hundred successive reductions are needed once the proposals
are fixed. In computing excess weights use
$1+(\bar w-1)_+=\max(1,\bar w)$, so the same relative allowance
applies. These bounds leave the norm strictly below one.

\clearpage
\section*{Declarations}

\subsection*{Use of artificial intelligence}
During preparation of this work, the author used Fable (Claude Code),
Astra (OpenAI Codex) and Deep Review (Google) to assist with mathematical
exploration, proof development, manuscript revision and verification code.
The author reviewed and edited the content as needed and takes full
responsibility for the publication.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
The reserved Zenodo DOI for this paper is
\href{https://doi.org/10.5281/zenodo.25840957}{\nolinkurl{10.5281/zenodo.25840957}}.
The archive \path{verification.tar.gz} contains this paper's
verification programs, frozen Fourier arrays, interval records,
checksums and Python environment files. In the extracted directory
containing \path{SHA256SUMS}, run \texttt{make} to check the hashes
and replay the proofs. For individual checks use the targets in
Section~\ref{sec:reproducibility}. Appendix~\ref{app:finite-inputs}
gives separate commands for recomputing the stored phase covers.

\bibliographystyle{plainurl}
\bibliography{references}

\end{document}